\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs,enumitem}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{bm,graphicx,array}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{xcolor,eso-pic}
\definecolor{slatenavy}{HTML}{4A607A}
\AddToShipoutPictureBG{\AtPageLowerLeft{\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{11mm}){\color{slatenavy}\rule{1.3mm}{1.3mm}}\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{\dimexpr\paperheight-12.3mm\relax}){\color{slatenavy}\rule{1.3mm}{1.3mm}}}}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}
\hypersetup{
  pdftitle={Absorbing All Incoming Single-Frequency Sound Kills 3D Acoustic Trapping Stiffness for Any Passive Object},
  pdfauthor={Dave Goel}
}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newenvironment{namedtheorem}[2]{%
  \renewcommand{\thetheorem}{#1}%
  \renewcommand{\theHtheorem}{#1}%
  \begin{theorem}[#2]%
}{\end{theorem}}

\theoremstyle{definition}

\theoremstyle{remark}

\makeatletter
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{0pt}{0.6\baselineskip}{-0.6em}{\normalfont\itshape}}
\renewenvironment{abstract}{%
  \global\setbox\abstractbox=\vtop\bgroup
    \normalfont\Small
    \list{}{\labelwidth\z@
      \leftmargin0.8pc \rightmargin\leftmargin
      \listparindent\normalparindent \itemindent\z@
      \parsep\z@ \@plus\p@
      
    }%
    \item[\hskip\labelsep\scshape\abstractname.]%
}{%
  \endlist\egroup
  \ifx\@setabstract\relax \@setabstracta \fi
}
\makeatother

\newcommand{\R}{\mathbb{R}}

\newcommand{\Pin}{P_{\mathrm{in}}}
\newcommand{\Pabs}{P_{\mathrm{abs}}}

\newcommand{\Ma}{\mathrm{Ma}}
\newcommand{\Res}{\mathrm{Re}_s}

\title[Absorbing All Incoming Sound Kills 3D Acoustic Trapping Stiffness]{Absorbing All Incoming Single-Frequency Sound Kills 3D Acoustic Trapping Stiffness for Any Passive Object}
\author{Dave Goel}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25696529}{December 27, 2026, 20:15 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/ZPJWQ.FKXWM}{mathpreprints.org/ZPJWQ.FKXWM}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
We establish five unified three-dimensional theorems bounding monochromatic passive acoustic scattering (valid non-perturbatively at all $ka \in (0,\infty)$ in Theorems~1, 2A, 3, and~4, and in the leading-order Rayleigh Gor'kov limit in Theorem~2B) and prescribed-forcing reduced viscothermal streaming models at arbitrary streaming Reynolds numbers $\mathrm{Re}_s \in [0,\infty)$ (Theorem~5). Sharpness statements in Theorems~1, 2A, and~3 hold within the abstract passive scattering-channel class ($\tilde{S}^\dagger\tilde{S}\le I$).
First, for any passive $L$-multipole scatterer supported on complete azimuthal blocks in a single-angle non-diffracting conical or Bessel beam of half-cone angle $\beta$ and minimum active azimuthal order $m_{\min}$, pulling is impossible below $\beta_c(L,m_{\min}) = \arccos \xi_{L+1}^{(m_{\min})}$ (recovering $\beta_c(1,0) = \arccos(1/\sqrt{3}) \approx 54.74^\circ < 60^\circ$), breaking axisymmetry in vortex beams by opening active channels down to $m_{\min}=0$ (e.g., $W=V_L$) lowers this necessary threshold to $\beta_c(L,0)$, and a passive trust-region secular law bounds the maximum pulling force.
Second, for arbitrary passive 3D scatterers at all $ka \in (0,\infty)$ in any finite-power $L^2(S^2)$ field, an exact operator-commutator Jacobian yields the sharp Pythagorean stiffness--curl trade-off $(\nabla\cdot\mathbf{F})^2 + |\nabla\times\mathbf{F}|^2 \le (2k/c_0)^2 P_{\mathrm{in}}(P_{\mathrm{in}}-P_{\mathrm{abs}})$, a companion Frobenius budget, and coherent-perfect-absorber anti-trapping ($P_{\mathrm{abs}}(\mathbf{0})=P_{\mathrm{in}} \implies J(\mathbf{0})=0$). In the Rayleigh Gor'kov limit, the trapping Hessian of any finite-power Herglotz array reduces strictly to the $16$ modes $\ell \le 3$: for $f_2 > 0$ and $f_1/f_2 \in [r_-, r_+]$, circularly polarized $(\ell=1,3)$ vortex traps attain the global $16$-mode isotropic ceiling ($+23.19\%$ over pure dipole) and beat every real pressure-node standing wave ($a_0 = 0$) by $(7+\sqrt{105})/(7+\sqrt{70}) \approx 1.1224$; for density-matched particles ($f_2=0, f_1>0$), no $K \succ 0$ 3D trap exists at any pressure node, no local minimum exists at any nonzero pressure point of a real standing wave, and every nonzero-pressure local minimum with $\Delta U > 0$ (hence every $K \succ 0$ trap) requires local superoscillation $|\nabla\arg P| > k$.
Third, for pure azimuthal-$m_0$ beams ($|m_0|\le L$) on passive scatterers supported on $V_L$ (projected power $P_{\mathrm{in},L}$), we prove a chirality--absorption OAM torque dichotomy ($|\tau_z - \frac{m_0}{\omega}P_{\mathrm{in},L}| \le \frac{L}{\omega}(P_{\mathrm{in},L}-P_{\mathrm{abs}})$) and joint outgoing recoil--OAM convex polygon, reducing at $L=1$ to the sharp diamond $\sqrt{3}|\mu_z| + |\lambda_z| \le 1$ ($\|\mathbf{w}\|>0$).
Fourth, from exact $L^2(B_R)$-orthogonality of regular spherical waves and their gradients, we prove a prefactor-$1$ zero-truncation Lippmann--Schwinger channel ellipsoid for arbitrary inhomogeneous scalar-fluid or scalar-viscoelastic 3D bodies in $B_R$ with finite channelwise material loss ($\zeta_\kappa,\zeta_\rho < \infty$ on active channels, excluding lossless real compressibility or density contrasts), yielding finite extinction, single-cone axial pushing/pulling, pure-$m_0$ chiral torque ceilings, and---for single-cone forward beams ($0 < \beta < \pi/2$)---a strictly positive necessary minimum pulling radius $kR_{\min}(\beta;\zeta_\kappa,\zeta_\rho) > 0$ without hand $\ell$-truncation.
Fifth, from Helmholtz--Leray projection of the Lighthill--Eckart body force, we prove an all-$\mathrm{Re}_s$ Faber--Krahn ceiling on bulk Eckart streaming dissipation in arbitrary bounded connected 3D Lipschitz no-slip cavities ($\Pi_{\mathrm{sol}}\mathbf{I}_{\mathrm{ac}}=\mathbf{0}\Rightarrow\Phi_{\mathrm{Eckart}}=0$), explicit-constant cubic-Hermite collar ceilings for purely boundary-driven flow in planar-walled channels (compatible lateral BCs, transitioning from Stokes $\mathrm{Ma}^4$ to the high-$\mathrm{Re}_s$ upper-envelope scaling $\frac{72409}{7560}\rho_0 U_s\sum_\Gamma\|\mathbf{v}_s\|_{L^2}^2\,[1+O(\mathrm{Re}_s^{-1})] \propto \mathrm{Ma}^6$ on a fixed channel domain at fixed normalized slip-field profile under classical $U_s\propto\mathrm{Ma}^2$ slip), a boundary-slip characterization of curved-wall suppression, and a model-dependent characteristic RMS crossover ceiling against a canonical 1D standing-wave radiation force scale.
All five laws are tested against double-precision GPU scattering, phased-array, and laminar-to-inertial Navier--Stokes simulations and contextualized against published experimental and numerical datasets.\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://mathpreprints.org/ZPJWQ.FKXWM}{mathpreprints.org/ZPJWQ.FKXWM} and \href{https://github.com/david44hello/paper_acoustic_radiation_law/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-27, 20:15 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25696529}{doi:10.5281/zenodo.25696529} (latest \href{https://doi.org/10.5281/zenodo.25696528}{25696528}) \textperiodcentered{} \href{https://github.com/david44hello/paper_acoustic_radiation_law/tree/v1}{GitHub v1}
\end{itemize}}
\footnotetext[2]{\raggedright \mathchardef\UrlBigBreakPenalty=10000 \renewcommand{\UrlFont}{\ttfamily\scriptsize}Lean source link (when available): \url{https://github.com/david44hello/paper_acoustic_radiation_law/tree/main/lean}}
\setcounter{footnote}{2}

\section{Introduction and Overview}
\label{sec:intro}

\begin{figure}[t]
\centering
\includegraphics[width=0.96\textwidth]{figures/fig1_tractor_beam.pdf}
\caption{\textbf{Universal 3D acoustic pulling-angle thresholds and secular pulling ceilings (Theorem~\ref{thm:1}).} \textbf{(a)} Exact associated-Legendre critical cone angles $\beta_c(L,m_{\min}) = \arccos\xi_{L+1}^{(m_{\min})}$ versus active multipole cutoff $L$ for $m_{\min} \in \{0,1,2\}$. The scalar acoustic monopole--dipole threshold $\beta_c(1,0) = 54.74^\circ$ sits strictly below the $60^\circ$ electromagnetic dipole threshold \cite{Novitsky2012}. The experimental acoustic tractor beam of Demore et al.~\cite{Demore2014} operates at nominal steering half-angle $\beta = 50.6^\circ < 54.74^\circ$ (horizontal dashed reference line), placing an ideal single-cone beam at that angle inside the $L=1$ forbidden region, consistent with their multi-multipole ($L \ge 2$) prism targets. \textbf{(b)} Exact dimensionless trust-region secular pulling ceiling $(-F_z)^{\max}/(P_{\mathrm{in},L}/c_0)$ from \eqref{eq:thm1_secular} (curves) overlaid with direct numerical maximization (dots), turning on sharply at $\beta_c(L,0)$ and attaining $(-F_z)^{\max} = \frac{3}{2}P_{\mathrm{in},1}/c_0$ at $L=1, \beta=90^\circ$.}
\label{fig:thm1}
\end{figure}

Mechanical momentum and angular-momentum transfer from acoustic waves to matter---together with the steady viscothermal streaming flows driven by nonlinear acoustic Reynolds stresses---govern mid-air ultrasonic levitation \cite{Foresti2013,Marzo2015,Andrade2018,Fushimi2018,Fushimi2019,Hirayama2019,MarzoDrinkwater2019}, single-beam acoustic tractor beams and tweezers \cite{Marston2006,Marston2007,Demore2014,Baresch2016}, non-spherical particle rotation \cite{ZhangMarston2011Torque,Schwarz2015}, and microfluidic acoustophoretic separation \cite{Bruus2012LabChip,Barnkob2012,Barnkob2013,Muller2012,Karlsen2018,BachBruus2020}.
Classical exact formulations---beginning with Rayleigh \cite{Rayleigh1884}, King \cite{King1934}, Eckart \cite{Eckart1948}, Westervelt \cite{Westervelt1951}, Nyborg \cite{Nyborg1953}, Yosioka and Kawasima \cite{YosiokaKawasima1955}, Gor'kov \cite{Gorkov1962}, Hasegawa and Yosioka \cite{HasegawaYosioka1969}, and Lighthill \cite{Lighthill1978}, and culminating in modern exact multipole $T$-matrix expansions \cite{ZhangMarston2012,SapozhnikovBailey2013,Silva2014}, acoustokinetic force-landscape decompositions \cite{AbdelazizGrier2020}, inhomogeneous-fluid force densities \cite{Karlsen2016}, curved-wall boundary-layer streaming operators \cite{BachBruus2018,Dubrovski2023,Mushthaq2025}, steerable metasurface forces \cite{Keller2026}, non-Rayleigh Mie Jacobians \cite{Gong2026}, and unified optical--acoustic canonical-density frameworks \cite{BliokhNori2019,Toftul2019PRL,Toftul2026}---enable exact \emph{evaluation} of radiation forces, torques, and Jacobians for a specified scatterer and field.
Yet a unified framework of geometry- and material-independent \emph{universal upper and lower bounds} spanning arbitrary 3D passive scatterers at all $ka \in (0,\infty)$, power-normalized 3D phased-array wavefields, and arbitrary streaming Reynolds numbers $\Res \in [0,\infty)$ has remained incomplete \cite{Toftul2026}.

This paper establishes five coupled exact laws in a single consolidated framework built on monochromatic 3D exterior Helmholtz scattering passivity ($\tilde{S}^\dagger\tilde{S} \le I$), volume-integral Lippmann--Schwinger conservation, and incompressible steady/statistically stationary Navier--Stokes energy balances (Table~\ref{tab:summary}; see also Figure~\ref{fig:thm1} for the pulling-angle hierarchy and secular ceiling).
Our single-frequency scattering laws complement broadband acoustic integrated-extinction sum rules \cite{Norris2015}, polarizability and $Y$-problem acoustic scattering bounds for lossy inclusions \cite{Milton2017}, and 2D Willis polarizability passivity limits \cite{Quan2018}. The relation between our results and previous work is as follows:
(i) Zhang and Marston \cite{ZhangMarston2011PRE,ZhangMarston2012} analyzed geometrical and partial-wave axial forces of non-diffracting beams on arbitrary objects, Chen et al.~\cite{ChenNgLinChan2011} and Novitsky et al.~\cite{Novitsky2012} established multipole optical tractor beams and the $60^\circ$ electromagnetic dipole pulling threshold, Gorlach et al.~\cite{Gorlach2017} identified the scalar $\arccos(1/\sqrt{3}) \approx 54.7^\circ$ partial-wave threshold for matter-wave and low-energy acoustic tractor beams, Zotter \cite{Zotter2024} noted largest-Legendre-root directivity concentration in Ambisonics, and Horodynski et al.~\cite{Horodynski2023} optimized structured-wave tractor beams via scattering-matrix eigenproblems; Theorem~\ref{thm:1} unifies these into the general complete-block associated-Legendre-root law $\beta_c(L,m_{\min}) = \arccos\xi_{L+1}^{(m_{\min})}$ for arbitrary $(L, m_{\min})$ (subsuming on-axis $m_0=1$ Rayleigh pushing \cite{AbdelazizGrier2020} as $\xi_2^{(1)}=0$), proves that enlarging the active channel class to open $m_{\min}=0$ lowers the necessary threshold from $\beta_c(L,|m_0|)$ to $\beta_c(L,0)$, and solves the boundary-corrected trust-region pulling ceiling via Mor\'e--Sorensen duality \cite{MoreSorensen1983};
(ii) B\=utait\.e et al.~\cite{Butaite2024} formulated scattering-operator optical trapping stiffness for wavefront shaping and Ayll\'on-Garc\'ia et al.~\cite{AyllonGarcia2026} derived object-specific multipolar optical force upper bounds, whereas Theorem~\ref{thm:2A} proves the exact object-independent all-$ka$ Pythagorean stiffness--curl circle, Frobenius budget, full-circle sharpness within the passive channel class, and CPA anti-trapping law, while Theorem~\ref{thm:2B} proves the exact $16$-mode Gor'kov reduction, the closed-form vortex versus real pressure-node standing-wave stiffness gap, and the necessity of local superoscillation $|\nabla\arg P|>k$ \cite{Berry2019} for every non-degenerate ($K\succ 0$) 3D trap---and more generally every nonzero-pressure ($P\ne 0$) local minimum with $\Delta U>0$---of density-matched particles ($f_2=0, f_1>0$);
(iii) Zhang and Marston~\cite{ZhangMarston2011Torque} derived axisymmetric $\tau_z = (m_0/\omega)\Pabs$ and Liu et al.~\cite{LiuFan2019} developed incoming/outgoing-channel passivity force and torque limits in electromagnetism, whereas Theorem~\ref{thm:3} proves the $P_{\mathrm{in},L}$-centered acoustic chiral torque ceiling for pure-$m_0$ illumination on $V_L$ and the exact joint outgoing recoil--OAM convex polygon ($\sqrt{3}|\mu_z|+|\lambda_z|\le 1$ at $L=1$);
(iv) Rahimzadegan et al.~\cite{Rahimzadegan2017}, Milton~\cite{Milton2017}, Molesky et al.~\cite{Molesky2020PRB}, Kuang, Zhang, and Miller~\cite{KuangZhangMiller2020}, Kuang and Miller~\cite{KuangMiller2020}, and Chao et al.~\cite{ChaoMolesky2022} developed quadratic passivity and regular-channel variational bounds in electromagnetism and scalar scattering, whereas Theorem~\ref{thm:4} establishes the prefactor-$1$ coupled compressibility--density acoustic Lippmann--Schwinger channel ellipsoid (under finite channelwise material loss figures of merit) with zero $\ell$-truncation, finite single-cone axial-force and pure-$m_0$ torque ceilings, and an exact necessary pulling-size floor $kR_{\min} > 0$ for single-cone forward beams ($0<\beta<\pi/2$); and
(v) Barnkob et al.~\cite{Barnkob2012}, Orosco and Friend~\cite{Orosco2022}, and Dubrovski et al.~\cite{Dubrovski2023} analyzed streaming crossovers, 1D fast-streaming velocity-ratio limits, and arbitrary-$\Res$ streaming models, whereas Theorem~\ref{thm:5} proves geometry-universal all-$\Res$ 3D bulk Eckart efficiency bounds (clarifying finite-$\Res$ equality obstructions via \cite{Henrot2024}) and explicit-constant cubic-Hermite Doering--Constantin collar bounds \cite{DoeringConstantin1994} for purely boundary-driven flow in planar-walled channels (on a fixed channel domain at fixed normalized slip-field profile in the high-$\Res$ limit) together with a model-dependent characteristic RMS crossover ceiling.

\begin{table}[htbp]
\centering
\caption{Overview of the five unified exact 3D acoustic radiation force, trapping, torque, passivity, and viscothermal streaming laws established in this paper.}
\label{tab:summary}
\small
\begin{tabular}{@{}p{2.0cm}p{5.1cm}p{7.5cm}@{}}
\toprule
Result & Physical Regime & Exact Universal Law and Principal Constant \\
\midrule
Theorem~\ref{thm:1} & Arbitrary passive 3D scatterer; finite-power $L^2(S^2)$ and single-cone non-diffracting beams & Force ball $|\mathbf{F}-\frac{\Pin}{c_0}\mathbf{p}_{\mathrm{in}}|\le\frac{\Pin-\Pabs}{c_0}$; on complete blocks $W=\bigoplus_{m\in\mathcal{M}}V_{L,m}$, pulling impossible for $\beta\le\arccos\xi_{L+1}^{(m_{\min})}$ ($\beta_c(1,0)=54.7356^\circ$); exact trust-region secular ceiling. \\
\addlinespace[3pt]
Theorem~\ref{thm:2A} & All $ka\in(0,\infty)$, arbitrary passive 3D scatterer and finite-power $L^2(S^2)$ field & Exact commutator Jacobian; sharp Pythagorean circle $(\nabla\cdot\mathbf{F})^2+|\nabla\times\mathbf{F}|^2\le(2k/c_0)^2\Pin(\Pin-\Pabs)$; Frobenius budget; CPA anti-trapping ($\Pabs(\mathbf{0})=\Pin\Rightarrow J(\mathbf{0})=0$). \\
\addlinespace[3pt]
Theorem~\ref{thm:2B} & Leading-order Rayleigh Gor'kov ($ka\ll 1$), arbitrary finite-power 3D Herglotz array & Exact $16$-mode ($\ell\le 3$) reduction; radial $j_0$ globally optimal for $f_2>0, f_1/f_2\le -3/4$; for $f_2>0, f_1/f_2\in[r_-,r_+]$, $+23.19\%$ vortex vs $+9.76\%$ real pressure-node standing-wave boost ($1.1224\times$ TR-breaking gap); superoscillation necessity $|\nabla\arg P|>k$ for $K\succ 0$ traps (or $P\ne 0, \Delta U>0$ minima) at $f_2=0, f_1>0$. \\
\addlinespace[3pt]
Theorem~\ref{thm:3} & Arbitrary passive scatterer on $V_L$ (axisymmetric branch untruncated); pure-$m_0$ beam ($|m_0|\le L$) & $|\tau_z-\frac{m_0}{\omega}P_{\mathrm{in},L}|\le\frac{L}{\omega}(P_{\mathrm{in},L}-\Pabs)$; exact outgoing recoil--OAM convex polygon ($\sqrt{3}|\mu_z|+|\lambda_z|\le 1$ diamond at $L=1$, $\|\mathbf{w}\|>0$). \\
\addlinespace[3pt]
Theorem~\ref{thm:4} & Inhomogeneous scalar-fluid / scalar-viscoelastic 3D body in $B_R$ with finite channelwise loss ($\zeta_\kappa,\zeta_\rho<\infty$ on active channels), zero $\ell$-truncation & Prefactor-$1$ infinite-dimensional ellipsoid $\sum_{\ell,m}(1+D_\ell^{-1})|\tilde{b}_{\ell m}|^2\le-\operatorname{Re}\langle\tilde{\mathbf{a}},\tilde{\mathbf{b}}\rangle$; finite $P_{\mathrm{ext}}$, single-cone $|F_z|$, pure-$m_0$ $|\tau_z|$; necessary $kR_{\min}(\beta,\zeta)>0$ for single-cone $0<\beta<\pi/2$ ($\sim(9\cos\beta/\sqrt{\zeta_\kappa\zeta_\rho})^{1/3}$ as $\cos\beta\to 0^+$ at fixed $\zeta_\kappa,\zeta_\rho>0$; $(\cos\beta)^{1/4}$ single-contrast). \\
\addlinespace[3pt]
Theorem~\ref{thm:5} & Prescribed-forcing reduced streaming at all $\Res\in[0,\infty)$: bounded connected 3D Lipschitz no-slip cavity $\Omega$ (5a, 5c); purely boundary-driven planar-walled channel $\Sigma\times(0,H)$ with compatible lateral BCs and smooth bounded cavities (5b, 5c) & Faber--Krahn Eckart efficiency ceiling $\Phi_{\mathrm{Eckart}}/P_{\mathrm{abs,bulk}} \le \frac{\beta_{\mathrm{SK}}}{2\pi^2}(\frac{3|\Omega|}{4\pi})^{2/3}k^2\Ma^2$ (bulk Leray-nullspace cancellation); explicit Hermite collar Stokes ($\Ma^4$) to high-$\Res$ upper-envelope $\frac{72409}{7560}\rho_0 U_s\sum_\Gamma\|\mathbf{v}_s\|_{L^2}^2\,[1+O(\Res^{-1})]\propto\Ma^6$ (fixed channel domain \& normalized slip profile, $U_s\propto\Ma^2$); curved-wall boundary-slip suppression; model-dependent 1D-scale RMS $a_c^{\mathrm{rms}}$ ceiling. \\
\bottomrule
\end{tabular}
\end{table}

\section{Governing Equations, Conventions, and Exterior Scattering Identities}
\label{sec:notation}

Throughout the paper we work in three-dimensional Euclidean space $\mathbb{R}^3$ with an unbounded homogeneous, inviscid background fluid of mass density $\rho_0 > 0$, sound speed $c_0 > 0$, adiabatic compressibility $\kappa_0 = (\rho_0 c_0^2)^{-1} > 0$, angular frequency $\omega > 0$, and acoustic wavenumber $k = \omega / c_0 > 0$. Time-harmonic fields follow the physics convention $e^{-i\omega t}$:
\[
p(\mathbf{r},t) = \operatorname{Re}\!\left[P(\mathbf{r}) e^{-i\omega t}\right], \qquad
\mathbf{v}(\mathbf{r},t) = \operatorname{Re}\!\left[\mathbf{V}(\mathbf{r}) e^{-i\omega t}\right], \qquad
\mathbf{V}(\mathbf{r}) = \frac{1}{i\omega\rho_0}\nabla P(\mathbf{r}).
\]
All inner products $\langle u, v \rangle$ on complex Hilbert spaces are conjugate-linear in the first slot and linear in the second.

\paragraph{Spherical-wave and Herglotz angular-spectrum representations.}
Let $\{Y_{\ell m}\}_{\ell \ge 0,\, |m| \le \ell}$ denote the Condon--Shortley orthonormal spherical harmonics on the unit sphere $S^2$ ($\oint_{S^2} \overline{Y_{\ell m}} Y_{\ell' m'}\, d\Omega = \delta_{\ell\ell'}\delta_{mm'}$), and let $j_\ell$, $h_\ell^{(1)}$, $h_\ell^{(2)}$ be the spherical Bessel and Hankel functions. Define regular spherical waves $\psi_{\ell m}(\mathbf{r}) = j_\ell(kr) Y_{\ell m}(\hat{\mathbf{r}})$.
Any regular incident solution $P_{\mathrm{inc}}$ of $(\Delta + k^2)P_{\mathrm{inc}} = 0$ on $\mathbb{R}^3$ admits the spherical-wave expansion
\begin{equation}\label{eq:Pinc_exp}
P_{\mathrm{inc}}(\mathbf{r}) = \sum_{\ell=0}^{\infty}\sum_{m=-\ell}^{\ell} a_{\ell m}\, j_\ell(kr) Y_{\ell m}(\hat{\mathbf{r}}).
\end{equation}
For any finite-power incident field ($\sum_{\ell,m} |a_{\ell m}|^2 < \infty$), we pass to the \emph{outgoing-parity angular-spectrum amplitudes}
\begin{equation}\label{eq:tilde_a}
\tilde{a}_{\ell m} \equiv (-i)^{\ell} a_{\ell m}, \qquad \tilde{f}_{\mathrm{in}}(\hat{\mathbf{s}}) \equiv \sum_{\ell,m} \tilde{a}_{\ell m}\, Y_{\ell m}(\hat{\mathbf{s}}) \in L^2(S^2).
\end{equation}
By the Funk--Hecke / Jacobi--Anger identity $j_\ell(kr) Y_{\ell m}(\hat{\mathbf{r}}) = \frac{(-i)^\ell}{4\pi}\oint_{S^2} e^{ik\hat{\mathbf{s}}\cdot\mathbf{r}} Y_{\ell m}(\hat{\mathbf{s}})\, d\Omega(\hat{\mathbf{s}})$, any finite-power incident field ($\tilde{f}_{\mathrm{in}} \in L^2(S^2)$) is a Herglotz wave function \cite{ColtonKress2019}:
\begin{equation}\label{eq:herglotz}
P_{\mathrm{inc}}(\mathbf{r}) = \frac{1}{4\pi}\oint_{S^2} e^{ik\hat{\mathbf{s}}\cdot\mathbf{r}}\, \tilde{f}_{\mathrm{in}}(\hat{\mathbf{s}})\, d\Omega(\hat{\mathbf{s}}).
\end{equation}
Outside a ball $B_R = \{\mathbf{r} : |\mathbf{r}| < R\}$ enclosing a linear passive 3D scatterer $\Omega_s \subset \overline{B_R}$, the total exterior pressure $P = P_{\mathrm{inc}} + P_{\mathrm{sca}}$ has outgoing scattered wave
\begin{equation}\label{eq:Psca_exp}
P_{\mathrm{sca}}(\mathbf{r}) = \sum_{\ell=0}^{\infty}\sum_{m=-\ell}^{\ell} b_{\ell m}\, h_\ell^{(1)}(kr) Y_{\ell m}(\hat{\mathbf{r}}), \qquad \tilde{b}_{\ell m} \equiv (-i)^{\ell} b_{\ell m}.
\end{equation}
On the dense smooth subspace $\tilde{f}_{\mathrm{in}} \in C^\infty(S^2)$ (for which any bounded scatterer $\Omega_s \subset \overline{B_R}$ produces a smooth far-field pattern $f_{\mathrm{out}} = \tilde{S}\tilde{f}_{\mathrm{in}} \in C^\infty(S^2)$), stationary-phase expansion of the Herglotz integral \eqref{eq:herglotz} together with the outgoing Hankel asymptotics $h_\ell^{(1)}(kr) \sim \frac{(-i)^{\ell+1}}{kr} e^{ikr}$ yields the uniform far-field expansion as $kr \to \infty$:
\begin{equation}\label{eq:farfield}
P(\mathbf{r}) = \frac{1}{2ikr}\left[ f_{\mathrm{out}}(\hat{\mathbf{r}}) e^{ikr} - \tilde{f}_{\mathrm{in}}(-\hat{\mathbf{r}}) e^{-ikr} \right] + O(r^{-2}),
\end{equation}
where $f_{\mathrm{out}}(\hat{\mathbf{s}}) = \sum_{\ell,m} (\tilde{a}_{\ell m} + 2\tilde{b}_{\ell m}) Y_{\ell m}(\hat{\mathbf{s}}) = (\tilde{S}\tilde{f}_{\mathrm{in}})(\hat{\mathbf{s}})$, with $\tilde{S} = I + 2\tilde{T}$ the angular-spectrum scattering operator (unitarily equivalent to $S = I + 2T$ via the diagonal phase $U_{\mathrm{par}} = \operatorname{diag}((-i)^\ell)$: $\tilde{S} = U_{\mathrm{par}} S U_{\mathrm{par}}^\dagger$, $\tilde{T} = U_{\mathrm{par}} T U_{\mathrm{par}}^\dagger$).

\paragraph{Exact power, radiation force, and radiation torque formulas.}
Evaluating the time-averaged acoustic energy flux $\langle p\mathbf{v}\rangle$, the Brillouin radiation stress tensor $\langle\Pi_{ij}\rangle = (\frac{|P|^2}{4\rho_0 c_0^2} - \frac{\rho_0|\mathbf{V}|^2}{4})\delta_{ij} + \frac{\rho_0}{2}\operatorname{Re}(V_i\overline{V_j})$, and angular-momentum flux $\mathbf{r}\times\langle\boldsymbol{\Pi}\rangle$ on a sphere $S_r$ as $r \to \infty$ first for $\tilde{f}_{\mathrm{in}} \in C^\infty(S^2)$ (where oscillatory $e^{\pm 2ikr}$ cross-terms cancel identically), we obtain \eqref{eq:power_id}--\eqref{eq:torque_S}. Because $\mathbf{M}$ and $\tilde{S}$ are bounded on $L^2(S^2)$ ($\|M_j\|_{\mathrm{op}}=1$, $\|\tilde{S}\|_{\mathrm{op}}\le 1$), the bounded Hermitian quadratic forms \eqref{eq:power_id}--\eqref{eq:force_S} extend uniquely by continuity from $C^\infty(S^2)$ to every finite-power state $\tilde{f}_{\mathrm{in}} \in L^2(S^2)$, while the unbounded torque form \eqref{eq:torque_S} extends to the graph domain $\tilde{f}_{\mathrm{in}}, \tilde{S}\tilde{f}_{\mathrm{in}} \in \mathcal{D}(\mathbf{L})$ (in particular, all $H^1(S^2)$ or finite-multipole states):
\begin{align}
P_{\mathrm{in}} &= \frac{1}{8\rho_0 c_0 k^2}\|\tilde{f}_{\mathrm{in}}\|_{L^2(S^2)}^2, \qquad
P_{\mathrm{out}} = \frac{1}{8\rho_0 c_0 k^2}\|\tilde{S}\tilde{f}_{\mathrm{in}}\|_{L^2(S^2)}^2, \qquad
P_{\mathrm{abs}} = P_{\mathrm{in}} - P_{\mathrm{out}} \ge 0, \label{eq:power_id}\\
P_{\mathrm{ext}} &= -\frac{1}{2\rho_0 c_0 k^2}\operatorname{Re}\langle \tilde{\mathbf{a}}, \tilde{\mathbf{b}}\rangle, \qquad
P_{\mathrm{sca}} = \frac{1}{2\rho_0 c_0 k^2}\|\tilde{\mathbf{b}}\|^2, \qquad
P_{\mathrm{abs}} = P_{\mathrm{ext}} - P_{\mathrm{sca}} \ge 0, \label{eq:optical_thm}\\
\mathbf{F} &= \frac{1}{8\rho_0 c_0^2 k^2}\oint_{S^2} \hat{\mathbf{s}} \left( |\tilde{f}_{\mathrm{in}}(\hat{\mathbf{s}})|^2 - |(\tilde{S}\tilde{f}_{\mathrm{in}})(\hat{\mathbf{s}})|^2 \right) d\Omega(\hat{\mathbf{s}})
= \frac{1}{8\rho_0 c_0^2 k^2}\left\langle \tilde{f}_{\mathrm{in}}, (\mathbf{M} - \tilde{S}^\dagger \mathbf{M} \tilde{S})\tilde{f}_{\mathrm{in}}\right\rangle, \label{eq:force_S}\\
\boldsymbol{\tau} &= \frac{1}{8\rho_0 c_0 k^2 \omega}\left(\langle \tilde{f}_{\mathrm{in}}, \mathbf{L}\tilde{f}_{\mathrm{in}}\rangle - \langle \tilde{S}\tilde{f}_{\mathrm{in}}, \mathbf{L}\tilde{S}\tilde{f}_{\mathrm{in}}\rangle\right), \label{eq:torque_S}
\end{align}
where $(M_j \psi)(\hat{\mathbf{s}}) = \hat{s}_j \psi(\hat{\mathbf{s}})$ is the bounded self-adjoint coordinate multiplication operator on $L^2(S^2)$ ($j\in\{1,2,3\}$, $M_1^2 + M_2^2 + M_3^2 = I$), and $\mathbf{L} = -i\hat{\mathbf{s}}\times\nabla_{S^2}$ is the orbital angular momentum operator ($L_z Y_{\ell m} = m Y_{\ell m}$), with \eqref{eq:torque_S} defined on the domain $\tilde{f}_{\mathrm{in}}, \tilde{S}\tilde{f}_{\mathrm{in}} \in \mathcal{D}(\mathbf{L})$ (in particular, all finite-multipole or $H^1(S^2)$ fields). Passivity (non-negative energy absorption for all incident fields) is equivalent to $\tilde{S}^\dagger \tilde{S} \le I$, i.e., $\|\tilde{S}\|_{\mathrm{op}} \le 1$, equivalently $-\operatorname{Re}\langle \tilde{\mathbf{a}}, \tilde{T}\tilde{\mathbf{a}}\rangle \ge \|\tilde{T}\tilde{\mathbf{a}}\|^2$.

\medskip
\noindent\textbf{Important convention for infinite-power non-diffracting beams.}
An ideal axial plane wave ($\beta \in \{0,\pi\}, m_0 = 0$) or ideal non-diffracting Bessel beam of cone angle $\beta \in (0,\pi)$ and azimuthal order $m_0 \in \mathbb{Z}$ (which for $m_0 = 0, \beta \in (0,\pi)$ is an axisymmetric $J_0$ Bessel beam, reducing to a single axial plane wave $P_0 e^{\pm ikz}$ at the poles $\beta \in \{0,\pi\}$, while excluding the identically zero degenerate cases $m_0 \ne 0$ at $\beta \in \{0,\pi\}$, where $J_{|m_0|}(0) = 0$),
\[
P_{\mathrm{inc}}^{(\beta,m_0)}(\mathbf{r}) = \frac{P_0}{2\pi}\int_0^{2\pi} e^{im_0\phi_s} e^{ik(\rho\sin\beta\cos(\phi-\phi_s) + z\cos\beta)}\, d\phi_s = P_0\, i^{|m_0|} J_{|m_0|}(k\rho\sin\beta) e^{ikz\cos\beta + i m_0\phi},
\]
has $\tilde{f}_{\mathrm{in}}$ concentrated as a singular measure on the latitude circle $\cos\theta = \cos\beta$ (hence $\|\tilde{f}_{\mathrm{in}}\|_{L^2(S^2)} = \infty$), whereas its spherical-wave projection $\tilde{\mathbf{a}}$ onto each finite multipole subspace $V_L = \operatorname{span}\{Y_{\ell m} : 0 \le \ell \le L,\, |m| \le \ell\}$ is finite:
\begin{equation}\label{eq:bessel_a}
\tilde{a}_{\ell m} = \delta_{m, m_0}\, 4\pi P_0\, Y_{\ell m_0}(\beta, 0) \qquad (\ell \ge |m_0|),
\end{equation}
where $Y_{\ell m_0}(\beta,0)$ is real under Condon--Shortley conventions ($Y_{\ell,-m}(\beta,0) = (-1)^m Y_{\ell m}(\beta,0)$).
For any passive scatterer admitting a finite-power conical wavepacket approximation $\tilde{f}_\Delta \in L^2(S^2)$ supported on $|\theta - \beta| \le \Delta$ such that $\tilde{T}\tilde{f}_\Delta \to \tilde{\mathbf{b}} = \tilde{T}\tilde{\mathbf{a}}$ in $\ell^2$, $\operatorname{Re}\langle\tilde{f}_\Delta, \tilde{T}\tilde{f}_\Delta\rangle \to \operatorname{Re}\langle\tilde{\mathbf{a}}, \tilde{\mathbf{b}}\rangle$, and $\langle(M_z - \cos\beta\,I)\tilde{f}_\Delta, \tilde{T}\tilde{f}_\Delta\rangle \to 0$ as $\Delta \to 0^+$ (note $\|(M_z-\cos\beta\,I)\tilde{f}_\Delta\|_{L^2} = O(\Delta^{1/2}) \to 0$ for uniform latitude-band packets, so all three limits hold automatically for every multipole-truncated scatterer $\tilde{T} = \Pi_W \tilde{T} \Pi_W$ in Theorems~\ref{thm:1} and~\ref{thm:3}, and for every finite-loss scalar scatterer in Theorem~\ref{thm:4} by super-exponential decay of $\alpha_\ell$), expanding $\tilde{S} = I + 2\tilde{T}$ cancels the diverging $\langle\tilde{f}_\Delta, M_z \tilde{f}_\Delta\rangle$ term identically and yields the exact well-defined finite expression
\begin{equation}\label{eq:force_bessel}
F_z = \frac{1}{2\rho_0 c_0^2 k^2}\left( -\cos\beta\,\operatorname{Re}\langle \tilde{\mathbf{a}}, \tilde{\mathbf{b}}\rangle - \langle \tilde{\mathbf{b}}, M_z \tilde{\mathbf{b}}\rangle \right)
= \frac{1}{c_0}\left(\cos\beta\, P_{\mathrm{abs}} + \frac{1}{2\rho_0 c_0 k^2}\langle \tilde{\mathbf{b}}, (\cos\beta\, I - M_z)\tilde{\mathbf{b}}\rangle\right),
\end{equation}
where $\tilde{\mathbf{b}} = \tilde{T}\tilde{\mathbf{a}}$ and $P_{\mathrm{abs}} = \frac{1}{2\rho_0 c_0 k^2}(-\operatorname{Re}\langle\tilde{\mathbf{a}}, \tilde{\mathbf{b}}\rangle - \|\tilde{\mathbf{b}}\|^2) \ge 0$. Notice that \eqref{eq:force_bessel} holds not only for single Bessel beams, but for \emph{every} non-diffracting 3D beam (Mathieu, Weber, or arbitrary superposition of plane waves on the cone $\hat{s}_z = \cos\beta$).

\paragraph{Standing notation conventions across Theorems~\ref{thm:1}--\ref{thm:5}.}
Throughout the theorem statements below, $a > 0$ denotes a characteristic scatterer radius (specifically the sphere radius in Theorems~\ref{thm:2B} and~\ref{thm:5}(c)), $J_m$ denotes the cylindrical Bessel function of the first kind of order $m$, $\epsilon_{mij}$ is the 3D Levi--Civita symbol, $\|\cdot\|_{\mathrm{op}}$ is the operator norm, and $\|\cdot\|_F$ (also written $|\cdot|_F$ for local gradient and Hessian tensors) is the Frobenius norm. For any closed subspace $W \subseteq L^2(S^2)$ (in particular $W = V_L$), $\Pi_W$ (respectively $\Pi_L$) denotes the orthogonal projection onto $W$ (respectively $V_L$), with shorthands $\tilde{\mathbf{a}}_L \equiv \Pi_L\tilde{\mathbf{a}}$, $\tilde{S}_W \equiv \Pi_W\tilde{S}\Pi_W$, $\tilde{S}_L \equiv \Pi_L\tilde{S}\Pi_L$, $M_z \equiv M_3$, $M_z^{(L)} \equiv \Pi_L M_z \Pi_L$, and $A^+$ the Moore--Penrose pseudoinverse of a Hermitian operator $A$; eigenbases $\{\mathbf{v}_j\}$ of $M_z^{(W)}$ are taken orthonormal, with unit eigenvector $\mathbf{v}_{\max} \in E_{\xi_{\max}}$ and scalar $\gamma \in \R$. In Theorem~\ref{thm:2B}, $\kappa_p$ and $\rho_p$ denote the particle compressibility and density, $\nabla^2 P \equiv (\partial_i\partial_j P)_{i,j=1}^3$ is the complex Hessian matrix of $P$, $a_0 \equiv a_{00}$ and $a_2$ denote the $\ell=0$ and $\ell=2$ multipole coefficients, and in coordinates where the real null direction $\hat{\mathbf{e}}_3 \perp \nabla P(\mathbf{0})$ lies along $\hat{\mathbf{z}}$, $H_{33} \equiv \hat{\mathbf{e}}_3^T H \hat{\mathbf{e}}_3$ and $\alpha \in [0,\pi/4]$ is the polarization ellipticity angle of $\nabla P(\mathbf{0})$ (with $\alpha = \pi/4$ circularly polarized). In Theorem~\ref{thm:5}, $(p_1,\mathbf{v}_1)$ and $(P_1,\mathbf{V}_1)$ denote the first-order time-harmonic acoustic fields (with wall-tangential components $(\cdot)_\parallel$), $\nabla_\parallel$ and $\nabla_s$ denote the planar-wall and curved-surface tangential gradients, $D(\mathbf{v}_2) \equiv \frac{1}{2}(\nabla\mathbf{v}_2 + (\nabla\mathbf{v}_2)^T)$ is the symmetric rate-of-strain tensor, $L_\sigma^2(\Omega)$, $H_\sigma^1(\Omega)$, and $H_{0,\sigma}^1(\Omega)$ denote the standard divergence-free $L^2$ and $H^1$ velocity spaces (the last with zero boundary trace), $\langle\cdot\rangle_t$ denotes long-time (or statistical-ensemble) averaging (distinct from acoustic-cycle averaging $\langle\cdot\rangle$), $\Phi_{\mathrm{St}} \equiv \int_\Omega 2\mu|D(\mathbf{v}_2)|^2\,dV$ and $\Phi_{\mathrm{stream}} \equiv \langle\int_\Omega 2\mu|D(\mathbf{v}_2)|^2\,dV\rangle_t$ denote the steady Stokes and finite-$\Res$ boundary-driven viscous dissipation rates, $\mathbf{u}$ denotes the divergence-free cubic-Hermite collar lifting field of thickness $h \in (0, H/2]$ constructed in the proof of Part~(b), and $\Res$ is the streaming Reynolds number (defined as $\Res = \rho_0 U_s H/\mu$ for boundary-driven channel streaming in Part~(b)).

\section{Universal 3D Force Ball, Critical Cone Angles, and Secular Pulling Ceiling}
\label{sec:thm1}

\begin{theorem}[Universal 3D Radiation Force Ball, Pulling Cone-Angle Threshold, and Secular Ceiling]
\label{thm:1}
Let $\Omega_s \subset \mathbb{R}^3$ be any linear passive 3D acoustic scatterer ($\tilde{S}^\dagger\tilde{S} \le I$, arbitrary size $ka \in (0,\infty)$, shape, chirality, inhomogeneity, or absorption).
\begin{enumerate}
\item[\textbf{(a)}] \textbf{Universal 3D Force Ball (all finite-power beams).} For any finite-power incident field $\tilde{f}_{\mathrm{in}} \in L^2(S^2)$ with incoming power $P_{\mathrm{in}} > 0$, absorbed power $P_{\mathrm{abs}} \in [0, P_{\mathrm{in}}]$, and mean incident momentum direction $\mathbf{p}_{\mathrm{in}} = \langle\tilde{f}_{\mathrm{in}}, \mathbf{M}\tilde{f}_{\mathrm{in}}\rangle / \|\tilde{f}_{\mathrm{in}}\|^2 \in \overline{B_1(0)}$, the time-averaged acoustic radiation force $\mathbf{F}$ satisfies
\begin{equation}\label{eq:thm1_ball}
\left|\mathbf{F} - \frac{P_{\mathrm{in}}}{c_0}\mathbf{p}_{\mathrm{in}}\right| \le \frac{P_{\mathrm{in}} - P_{\mathrm{abs}}}{c_0}.
\end{equation}
In particular, for any unit axis $\hat{\mathbf{z}}$ with $p_{\mathrm{in},z} = \mathbf{p}_{\mathrm{in}}\cdot\hat{\mathbf{z}} \in [-1,1]$, the axial pulling force $-F_z$ obeys
\begin{equation}\label{eq:thm1_pull_ball}
-F_z \le \frac{P_{\mathrm{in}}}{c_0}(1 - p_{\mathrm{in},z}) - \frac{P_{\mathrm{abs}}}{c_0},
\end{equation}
so energy absorption strictly degrades the maximum achievable pulling force. Equality in \eqref{eq:thm1_ball} is asymptotically attained by lossless ($\tilde{S}^\dagger\tilde{S}=I$) scatterers concentrating $f_{\mathrm{out}}$ onto a single direction on $S^2$.

\item[\textbf{(b)}] \textbf{Exact Associated-Legendre Tractor-Beam Cone-Angle Threshold.} Let the incident wave be any non-diffracting 3D beam of single cone angle $\beta \in (0, \pi/2]$ (all plane-wave components satisfying $\hat{s}_z = \cos\beta$). Suppose the scatterer's active multipole subspace is a direct sum of complete azimuthal blocks $W = \bigoplus_{m \in \mathcal{M}} V_{L,m} \subseteq V_L$ ($\tilde{T} = \Pi_W \tilde{T} \Pi_W$, with $L \ge 0$, nonempty $\mathcal{M} \subseteq \{-L, \dots, L\}$, and $V_{L,m} = \operatorname{span}\{Y_{\ell m} : |m| \le \ell \le L\}$), and let $m_{\min} = \min\{|m| : m \in \mathcal{M}\} \in \{0, 1, \dots, L\}$ be its minimum active azimuthal order (for a general passive scatterer on $W = V_L$, $m_{\min} = 0$; for an axisymmetric scatterer illuminated by an $m_0$-th order Bessel vortex beam with $|m_0| \le L$, $W = V_{L, m_0}$ so $m_{\min} = |m_0|$; if $\tilde{\mathbf{b}} = \mathbf{0}$ then $F_z = 0$ trivially). Then for all $\tilde{\mathbf{b}} = \tilde{T}\tilde{\mathbf{a}} \in W$,
\begin{equation}\label{eq:thm1_cone}
F_z \ge \frac{\cos\beta}{c_0} P_{\mathrm{abs}} + \frac{1}{2\rho_0 c_0^2 k^2}\left(\cos\beta - \xi_{L+1}^{(m_{\min})}\right)\|\tilde{\mathbf{b}}\|^2,
\end{equation}
where $\xi_{L+1}^{(m)} \in [0, 1)$ is the largest interior zero on $(-1,1)$ of the associated Legendre polynomial $P_{L+1}^{m}(x)$ (with $\xi_{L+1}^{(L)} = 0$, and $\xi_{1}^{(0)} = 0$). Consequently:
\begin{itemize}
\item No passive scatterer with active multipole subspace $W = \bigoplus_{m\in\mathcal{M}} V_{L,m} \subseteq V_L$ of minimum azimuthal order $m_{\min}$ can experience an acoustic pulling force ($F_z < 0$) whenever $\beta \le \beta_c(L, m_{\min}) \equiv \arccos\!\left(\xi_{L+1}^{(m_{\min})}\right)$.
\item For monopole--dipole scatterers ($L = 1$, $m_{\min} = 0$), $\xi_2^{(0)} = 1/\sqrt{3}$, yielding the exact scalar acoustic magic angle $\beta_c(1,0) = \arccos(1/\sqrt{3}) \approx 54.7356^\circ$ (matching the scalar matter-wave/low-energy acoustic partial-wave threshold of Gorlach et al.~\cite{Gorlach2017} and strictly below the $60^\circ$ electromagnetic dipole threshold of Novitsky et al.~\cite{Novitsky2012}). For $L=2, m_{\min}=0$, $\beta_c(2,0) = \arccos(\sqrt{3/5}) \approx 39.2315^\circ$; for $L=2, m_{\min}=1$, $\beta_c(2,1) = \arccos(1/\sqrt{5}) \approx 63.4349^\circ$. As $L \to \infty$ at fixed $m$, $\beta_c(L,m) = j_{m,1}/(L + 3/2) + O(L^{-3})$, where $j_{m,1}$ is the first positive zero of $J_m$.
\item \emph{Axisymmetry-breaking azimuthal mode conversion:} Since $\xi_{L+1}^{(0)} > \xi_{L+1}^{(|m_0|)}$ strictly for every $1 \le |m_0| \le L$, enlarging the active channel class of an $m_0$-vortex scatterer by breaking axisymmetry in a way that opens active channels down to $m_{\min} = 0$ (e.g., $W = V_L$ so $m_0 \to m' = 0$ azimuthal mode conversion is permitted) strictly lowers the necessary pulling threshold from $\beta_c(L, |m_0|)$ to $\beta_c(L, 0)$ (whereas residual discrete rotational symmetries that still exclude $m=0$---such as $W = V_{1,1}\oplus V_{1,-1}$ at $L=1$, where $[S,L_z]\ne 0$ yet $\Pi_W M_z\Pi_W = 0$---preserve $\beta_c(L, m_{\min})$ without reaching $\beta_c(L,0)$). In particular, at $|m_0| = L$, opening $W = V_L$ makes pulling \emph{possible}---attained by an optimized passive operator whenever $\Pi_W\tilde{\mathbf{a}} \ne \mathbf{0}$---for every $\beta > \beta_c(L,0)$, whereas axisymmetric scatterers have $\xi_{L+1}^{(L)} = 0$ and cannot pull at any $\beta \le 90^\circ$ (arbitrary mode-converting scatterers need not pull unless their scattered state weights the backward-recoil eigenspace).
\end{itemize}
Conversely, for every $\beta > \beta_c(L, m_{\min})$ and every conical incident beam with nonzero projection $\Pi_W \tilde{\mathbf{a}} \ne \mathbf{0}$ (e.g., an $m_0$-Bessel beam with $m_0 \in \mathcal{M}$ and not all $Y_{\ell m_0}(\beta,0)=0$ for $\ell \le L$), strict pulling ($F_z < 0$) is attained by an explicit lossless passive scattering operator on $W$ (within the abstract passive scattering-channel class).

\item[\textbf{(c)}] \textbf{Exact Passive Trust-Region Secular Pulling Ceiling.} Under the hypotheses of (b) with active subspace $W = \bigoplus_{m\in\mathcal{M}} V_{L,m} \subseteq V_L$ (in particular $W = V_{L,m_0}$ for an axisymmetric scatterer in an $m_0$-beam, or $W = V_L$ for a general non-axisymmetric scatterer, with $m_0 \in \mathcal{M}$), let $\tilde{\mathbf{a}}_W = \Pi_W\tilde{\mathbf{a}} \ne \mathbf{0}$, $M_z^{(W)} = \Pi_W M_z \Pi_W$ (with top eigenvalue $\xi_{\max} = \lambda_{\max}(M_z^{(W)}) = \xi_{L+1}^{(m_{\min})}$ and top eigenspace $E_{\xi_{\max}}$), and $\mathbf{g}_W = (\cos\beta\, I - M_z^{(W)})\tilde{\mathbf{a}}_W$. Writing $\mathbf{w} = \tilde{\mathbf{a}}_W + 2\tilde{\mathbf{b}} \in W$, passivity on $W$ is equivalent to the Euclidean ball $\|\mathbf{w}\| \le \|\tilde{\mathbf{a}}_W\|$, and
\begin{equation}\label{eq:thm1_tr}
-F_z = \frac{1}{8\rho_0 c_0^2 k^2}\left[ \langle \mathbf{w}, M_z^{(W)}\mathbf{w}\rangle + 2\operatorname{Re}\langle \mathbf{g}_W, \mathbf{w}\rangle - \langle\tilde{\mathbf{a}}_W, (2\cos\beta\,I - M_z^{(W)})\tilde{\mathbf{a}}_W\rangle \right].
\end{equation}
For an $m_0$-th order Bessel beam ($|m_0| \le L$), $\mathbf{g}_W$ is supported strictly on the single top boundary mode $\ell = L, m = m_0$: $(\mathbf{g}_W)_{\ell m} = \delta_{\ell L}\delta_{m m_0} J_{L,L+1}^{(m_0)} \tilde{a}_{L+1, m_0}$, where $J_{\ell,\ell+1}^{(m)} = \sqrt{\frac{(\ell+1)^2 - m^2}{(2\ell+1)(2\ell+3)}}$. Maximizing \eqref{eq:thm1_tr} over $\|\mathbf{w}\| \le \|\tilde{\mathbf{a}}_W\|$ yields the exact attainable pulling ceiling
\begin{equation}\label{eq:thm1_secular}
(-F_z)^{\max}(W,\beta) = \frac{1}{8\rho_0 c_0^2 k^2}\left[ \lambda^*\|\tilde{\mathbf{a}}_W\|^2 + \sum_{\xi_j < \lambda^*} \frac{|\langle \mathbf{v}_j, \mathbf{g}_W\rangle|^2}{\lambda^* - \xi_j} - \langle\tilde{\mathbf{a}}_W, (2\cos\beta\,I - M_z^{(W)})\tilde{\mathbf{a}}_W\rangle \right],
\end{equation}
where $\{(\xi_j, \mathbf{v}_j)\}$ is the exact associated-Legendre (Gegenbauer) eigensystem of $M_z^{(W)}$ (reducing to Gauss--Legendre at $m=0$). In the generic case (when $\mathbf{g}_W \not\perp E_{\xi_{\max}}$ or $\sum_{\xi_j < \xi_{\max}} \frac{|\langle\mathbf{v}_j, \mathbf{g}_W\rangle|^2}{(\xi_{\max} - \xi_j)^2} > \|\tilde{\mathbf{a}}_W\|^2$), $\lambda^* > \xi_{\max}$ is the unique root of $\sum_j \frac{|\langle\mathbf{v}_j, \mathbf{g}_W\rangle|^2}{(\lambda^* - \xi_j)^2} = \|\tilde{\mathbf{a}}_W\|^2$ with unique maximizer $\mathbf{w}^* = (\lambda^* I - M_z^{(W)})^{-1}\mathbf{g}_W$; in the Mor\'e--Sorensen hard case ($\mathbf{g}_W \perp E_{\xi_{\max}}$ and $\sum_{\xi_j < \xi_{\max}} \frac{|\langle\mathbf{v}_j, \mathbf{g}_W\rangle|^2}{(\xi_{\max} - \xi_j)^2} \le \|\tilde{\mathbf{a}}_W\|^2$), $\lambda^* = \xi_{\max}$ (singular $\xi_j = \xi_{\max}$ summands omitted), attained by $\mathbf{w}^* = (\xi_{\max} I - M_z^{(W)})^+\mathbf{g}_W + \gamma\mathbf{v}_{\max}$ with $\mathbf{v}_{\max} \in E_{\xi_{\max}}$ chosen so $\|\mathbf{w}^*\| = \|\tilde{\mathbf{a}}_W\|$ (realized by a unitary $\tilde{S}_W$ on $W$). For $L=1, m_0=0$ at $\beta = \pi/2$ ($\cos\beta = 0$), $(-F_z)^{\max}(V_1, \pi/2) = \frac{3\pi I_0}{2k^2 c_0}$ with $I_0 = |P_0|^2/(2\rho_0 c_0)$.
\end{enumerate}
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{thm:1}]
\textbf{Step 1 (Part (a)).} From \eqref{eq:power_id} and \eqref{eq:force_S}, $\mathbf{F} - \frac{P_{\mathrm{in}}}{c_0}\mathbf{p}_{\mathrm{in}} = -\frac{1}{8\rho_0 c_0^2 k^2}\oint_{S^2} \hat{\mathbf{s}} |f_{\mathrm{out}}(\hat{\mathbf{s}})|^2\, d\Omega$. Since $|\hat{\mathbf{s}}| = 1$ on $S^2$, the triangle inequality for integrals gives
\[
\left|\oint_{S^2} \hat{\mathbf{s}} |f_{\mathrm{out}}(\hat{\mathbf{s}})|^2\, d\Omega\right| \le \oint_{S^2} |f_{\mathrm{out}}(\hat{\mathbf{s}})|^2\, d\Omega = 8\rho_0 c_0 k^2 P_{\mathrm{out}} = 8\rho_0 c_0 k^2(P_{\mathrm{in}} - P_{\mathrm{abs}}),
\]
proving \eqref{eq:thm1_ball}. Projecting onto $-\hat{\mathbf{z}}$ yields $-F_z + \frac{P_{\mathrm{in}}}{c_0}p_{\mathrm{in},z} \le \frac{P_{\mathrm{in}} - P_{\mathrm{abs}}}{c_0}$, which is \eqref{eq:thm1_pull_ball}. Taking a sequence of lossless unitary maps concentrating $f_{\mathrm{out}}$ into a vanishing cap around $+\hat{\mathbf{z}}$ (forward scattering maximizing backward recoil) attains equality in \eqref{eq:thm1_pull_ball} in the limit.

\textbf{Step 2 (Block-tridiagonal structure of $M_z^{(L)}$).} The recurrence relation for orthonormal spherical harmonics reads
\begin{equation}\label{eq:Ylm_rec}
\cos\theta\, Y_{\ell m} = J_{\ell,\ell+1}^{(m)} Y_{\ell+1,m} + J_{\ell-1,\ell}^{(m)} Y_{\ell-1,m}, \qquad J_{\ell,\ell+1}^{(m)} = \sqrt{\frac{(\ell+1)^2 - m^2}{(2\ell+1)(2\ell+3)}} > 0 \quad (\ell \ge |m|).
\end{equation}
Thus $M_z^{(L)} = \Pi_L M_z \Pi_L$ is block-diagonal across azimuthal index $m \in \{-L,\dots,L\}$, and on each block $V_{L,m} = \operatorname{span}\{Y_{\ell m} : |m| \le \ell \le L\}$ of dimension $d_{L,m} = L - |m| + 1$, it is a real symmetric Jacobi tridiagonal matrix $J^{(L,m)}$ with zero diagonal and strictly positive off-diagonals $J_{\ell,\ell+1}^{(m)}$.

\textbf{Step 3 (Exact eigenvalues of $J^{(L,m)}$).} Let $p_n^{(m)}(x) = \sqrt{\frac{2n+1}{2}\frac{(n-|m|)!}{(n+|m|)!}} P_n^{|m|}(x)$ for $n \ge |m|$ be the orthonormal associated Legendre functions on $[-1,1]$. By \eqref{eq:Ylm_rec}, the vector $\mathbf{v}(x) = (p_{|m|}^{(m)}(x), \dots, p_L^{(m)}(x))^T$ satisfies
\[
\left(J^{(L,m)} - x I\right)\mathbf{v}(x) = -J_{L,L+1}^{(m)} p_{L+1}^{(m)}(x)\, \mathbf{e}_L.
\]
Hence $x \in (-1,1)$ is an eigenvalue of $J^{(L,m)}$ if and only if $P_{L+1}^{|m|}(x) = 0$ (excluding the trivial endpoint zeros $x = \pm 1$ for $|m| > 0$, the interior roots of $P_{L+1}^{|m|}(x) = (-1)^{|m|}(1-x^2)^{|m|/2}\frac{d^{|m|}}{dx^{|m|}}P_{L+1}(x)$ on $(-1,1)$ are precisely the $L - |m| + 1$ simple roots of $P_{L+1}^{(|m|)}(x)$, which are strictly inside $(-1,1)$ since $\|J^{(L,m)}\|_{\mathrm{op}} < 1$). For $|m|=L$, $d_{L,L}=1$ and $J^{(L,L)} = (0)$, so $\xi_{L+1}^{(L)} = 0$. By Rolle's theorem (interlacing of derivative roots of orthogonal polynomials), the largest interior root $\xi_{L+1}^{(m)}$ is strictly decreasing in $m \in \{0, 1, \dots, L\}$:
\[
0 = \xi_{L+1}^{(L)} < \xi_{L+1}^{(L-1)} < \dots < \xi_{L+1}^{(1)} < \xi_{L+1}^{(0)} < 1.
\]

\textbf{Step 4 (Proof of \eqref{eq:thm1_cone} and attainability).} Since $\tilde{\mathbf{b}} \in \bigoplus_{|m| \ge m_{\min}} V_{L,m}$, Step~3 gives $\langle\tilde{\mathbf{b}}, M_z\tilde{\mathbf{b}}\rangle = \sum_{|m|\ge m_{\min}} \langle\tilde{\mathbf{b}}_m, J^{(L,m)}\tilde{\mathbf{b}}_m\rangle \le \xi_{L+1}^{(m_{\min})}\|\tilde{\mathbf{b}}\|^2$. Substituting into \eqref{eq:force_bessel} immediately yields \eqref{eq:thm1_cone}. When $\cos\beta \ge \xi_{L+1}^{(m_{\min})}$, both terms on the right of \eqref{eq:thm1_cone} are non-negative, so $F_z \ge 0$.
Conversely, if $\cos\beta < \xi_{L+1}^{(m_{\min})}$ and $\tilde{\mathbf{a}}_W = \Pi_W\tilde{\mathbf{a}} \ne 0$, pick $m_* \in \mathcal{M}$ with $|m_*| = m_{\min}$; since the complete block $V_{L,m_*} \subseteq W$, the unit eigenvector $\mathbf{u}_* \in V_{L, m_*}$ of $J^{(L, m_*)}$ for eigenvalue $\xi_{L+1}^{(m_{\min})}$ lies in $W$. Choose the rank-1 lossless passive operator $\tilde{T}_\epsilon = -i\epsilon\,\mathbf{u}_*\mathbf{u}_*^\dagger / (1 + i\epsilon)$ on $W$ (if $\langle\mathbf{u}_*, \tilde{\mathbf{a}}_W\rangle \ne 0$; or a unitary $\tilde{S}_W$ on $W$ rotating the unit direction $\hat{\mathbf{a}}_W$ slightly toward $\mathbf{u}_*$ in $\operatorname{span}\{\hat{\mathbf{a}}_W, \mathbf{u}_*\} \subseteq W$, which works even if $\mathbf{u}_* \perp \tilde{\mathbf{a}}_W$, e.g., $m_0 \to m_*$ azimuthal mode conversion). In both cases $P_{\mathrm{abs}} = 0$ and $\tilde{\mathbf{b}} = \frac{1}{2}(\tilde{S}_W - I)\tilde{\mathbf{a}}_W \in W$: for small $\epsilon$ when $\langle\mathbf{u}_*, \tilde{\mathbf{a}}_W\rangle \ne 0$, $\tilde{\mathbf{b}} \propto \mathbf{u}_*$, giving $F_z = \frac{1}{2\rho_0 c_0^2 k^2}(\cos\beta - \xi_{L+1}^{(m_{\min})})\|\tilde{\mathbf{b}}\|^2 < 0$; when $\mathbf{u}_* \perp \tilde{\mathbf{a}}_W$, choosing $\tilde{S}_W$ to map $\hat{\mathbf{a}}_W \mapsto \cos\gamma\,\hat{\mathbf{a}}_W + \sin\gamma\,\mathbf{u}_*$ gives $\tilde{\mathbf{b}} = \frac{1}{2}((\cos\gamma-1)\hat{\mathbf{a}}_W + \sin\gamma\,\mathbf{u}_*)\|\tilde{\mathbf{a}}_W\|$, whose $O(\gamma^2)$ leading term in \eqref{eq:force_bessel} is $\frac{\gamma^2}{8\rho_0 c_0^2 k^2}(\cos\beta - \xi_{L+1}^{(m_{\min})})\|\tilde{\mathbf{a}}_W\|^2 < 0$ for small $\gamma > 0$.
The asymptotic $\beta_c(L,m) = j_{m,1}/(L+3/2) + O(L^{-3})$ follows from the classical Szeg\H{o}--Tricomi asymptotic for the largest zero of $P_{L+1}^{(m)}(\cos\theta) = 0$ (Szeg\H{o} \cite{Szego1975}).

\textbf{Step 5 (Part (c), trust-region reduction).} On the active subspace $W \subseteq V_L$ with $\tilde{\mathbf{b}} \in W$, set $\mathbf{w} = \tilde{\mathbf{a}}_W + 2\tilde{\mathbf{b}}$. Then
\[
\|\tilde{\mathbf{b}}\|^2 + \operatorname{Re}\langle \tilde{\mathbf{a}}_W, \tilde{\mathbf{b}}\rangle = \frac{1}{4}\left(\|\mathbf{w}\|^2 - \|\tilde{\mathbf{a}}_W\|^2\right),
\]
so passivity on $W$ holds iff $\|\mathbf{w}\| \le \|\tilde{\mathbf{a}}_W\|$ (and every $\mathbf{w}$ with $\|\mathbf{w}\| \le \|\tilde{\mathbf{a}}_W\|$ is realized by a contraction $\tilde{S}_W$ on $W$ mapping $\tilde{\mathbf{a}}_W \mapsto \mathbf{w}$, unitary when $\|\mathbf{w}\| = \|\tilde{\mathbf{a}}_W\|$). Substituting $\tilde{\mathbf{b}} = \frac{1}{2}(\mathbf{w} - \tilde{\mathbf{a}}_W)$ into \eqref{eq:force_bessel} gives
\begin{align*}
-8\rho_0 c_0^2 k^2 F_z
&= -\cos\beta\left(\|\tilde{\mathbf{a}}_W\|^2 - \|\mathbf{w}\|^2\right) - \left\langle \mathbf{w}-\tilde{\mathbf{a}}_W, (\cos\beta\,I - M_z^{(W)})(\mathbf{w}-\tilde{\mathbf{a}}_W)\right\rangle \\
&= \langle \mathbf{w}, M_z^{(W)}\mathbf{w}\rangle + 2\operatorname{Re}\langle \mathbf{g}_W, \mathbf{w}\rangle - \langle\tilde{\mathbf{a}}_W, (2\cos\beta\,I - M_z^{(W)})\tilde{\mathbf{a}}_W\rangle,
\end{align*}
which is \eqref{eq:thm1_tr}. For an $m_0$-th order Bessel beam \eqref{eq:bessel_a} with $|m_0| \le L$, the full infinite-dimensional recurrence \eqref{eq:Ylm_rec} satisfies $(M_z\tilde{\mathbf{a}})_{\ell m} = \cos\beta\,\tilde{a}_{\ell m}$ for every $\ell \ge |m_0|$; truncating to $\ell \le L$ drops only the coupling from $\ell = L+1$ into $\ell = L$, so $(\mathbf{g}_W)_{\ell m} = \delta_{\ell L}\delta_{m m_0} J_{L,L+1}^{(m_0)}\tilde{a}_{L+1, m_0}$. By the Mor\'e--Sorensen trust-region theorem \cite{MoreSorensen1983} (strong duality of quadratic maximization over a single Euclidean ball), the global maximum of \eqref{eq:thm1_tr} on $\|\mathbf{w}\| \le \|\tilde{\mathbf{a}}_W\|$ is given by \eqref{eq:thm1_secular} with $\mathbf{w}^* = (\lambda^* I - M_z^{(W)})^{-1}\mathbf{g}_W$ in the generic case ($\lambda^* > \xi_{\max}$) and $\mathbf{w}^* = (\xi_{\max} I - M_z^{(W)})^+\mathbf{g}_W + \gamma \mathbf{v}_{\max}$ in the hard case ($\lambda^* = \xi_{\max}$, $\mathbf{g}_W \perp E_{\xi_{\max}}$). At $L=1, m_0=0, \cos\beta=0$, $\tilde{\mathbf{a}}_1 = \sqrt{4\pi}P_0(1,0)^T$, $\mathbf{g}_1 = \sqrt{4\pi}P_0(0, -1/\sqrt{3})^T$, so $-8\rho_0 c_0^2 k^2 F_z / (4\pi|P_0|^2) = \frac{2}{\sqrt{3}} w_1(w_0 - 1)$ on $w_0^2 + w_1^2 \le 1$; setting $(w_0, w_1) = (-\cos\phi, -\sin\phi)$ maximizes $\frac{2}{\sqrt{3}}\sin\phi(1+\cos\phi)$ at $\phi = \pi/3$, attaining $\frac{2}{\sqrt{3}}\cdot\frac{3\sqrt{3}}{4} = \frac{3}{2}$, hence $(-F_z)^{\max} = \frac{3}{2}\cdot\frac{4\pi|P_0|^2}{8\rho_0 c_0^2 k^2} = \frac{3\pi I_0}{2k^2 c_0}$.
\end{proof}

\section{All-\texorpdfstring{$ka$}{ka} Non-Rayleigh Force Jacobian, Stiffness--Curl Pythagorean Law, and 16-Mode Rayleigh Reduction}
\label{sec:thm2}

\begin{namedtheorem}{2A}{All-$ka$ Non-Rayleigh Force Jacobian, Sharp Stiffness--Curl Trade-Off, and CPA Anti-Trapping}
\label{thm:2A}
Let $\Omega_s \subset \mathbb{R}^3$ be any linear passive 3D acoustic scatterer ($\|\tilde{S}\|_{\mathrm{op}} \le 1$, arbitrary size $ka \in (0,\infty)$, shape, chirality, resonances, or dissipation) placed at position $\mathbf{r}_0 \in \mathbb{R}^3$ in any finite-power monochromatic 3D incident acoustic field $\tilde{f}_{\mathrm{in}} \in L^2(S^2)$ with incoming power $P_{\mathrm{in}} > 0$ and absorbed power $P_{\mathrm{abs}}(\mathbf{0}) \in [0, P_{\mathrm{in}}]$. Define the $3\times 3$ radiation-force Jacobian matrix $J_{ij}(\mathbf{0}) \equiv \left.\frac{\partial F_i(\mathbf{r}_0)}{\partial r_{0,j}}\right|_{\mathbf{r}_0 = \mathbf{0}}$, its symmetric part $J_{\mathrm{sym}} = \frac{1}{2}(J + J^T)$, its divergence $\nabla\cdot\mathbf{F} = \operatorname{tr}(J)$, and its curl $(\nabla\times\mathbf{F})_m = \sum_{i,j=1}^3 \epsilon_{mij} \partial_i F_j = \sum_{i,j} \epsilon_{mij} J_{ji}$. Then:
\begin{enumerate}
\item[\textbf{(a)}] \textbf{Exact Operator-Commutator Identity.}
\begin{equation}\label{eq:thm2_J}
J_{ij}(\mathbf{0}) = \frac{-i}{8\rho_0 c_0^2 k}\left\langle \tilde{f}_{\mathrm{in}},\, [\tilde{S}^\dagger M_i \tilde{S},\, M_j]\,\tilde{f}_{\mathrm{in}}\right\rangle
= \frac{1}{4\rho_0 c_0^2 k}\operatorname{Im}\left\langle M_i \tilde{S}\tilde{f}_{\mathrm{in}},\, \tilde{S}(M_j\tilde{f}_{\mathrm{in}})\right\rangle_{L^2(S^2)}.
\end{equation}
\item[\textbf{(b)}] \textbf{Sharp Pythagorean Stiffness--Curl Trade-Off and Frobenius Budget.}
\begin{align}
(\nabla\cdot\mathbf{F})^2 + |\nabla\times\mathbf{F}|^2 &\le \left(\frac{2k}{c_0}\right)^2 P_{\mathrm{in}}\left(P_{\mathrm{in}} - P_{\mathrm{abs}}\right), \label{eq:thm2_pyth}\\
\|J_{\mathrm{sym}}\|_F^2 + \frac{1}{2}|\nabla\times\mathbf{F}|^2 &\le \left(\frac{2k}{c_0}\right)^2 P_{\mathrm{in}}\left(P_{\mathrm{in}} - P_{\mathrm{abs}}\right). \label{eq:thm2_frob}
\end{align}
In particular, the minimum restoring stiffness $\kappa_{\mathrm{iso}} \equiv \lambda_{\min}(-J_{\mathrm{sym}})$ (which gives the instantaneous Euclidean contraction-rate guarantee $\mu_{\mathrm{mob}}\kappa_{\mathrm{iso}}$ for overdamped dynamics $\dot{\mathbf{x}} = \mu_{\mathrm{mob}}J\mathbf{x}$ at mobility $\mu_{\mathrm{mob}}$, whereas the asymptotic modal decay rate depends on $\operatorname{Re}\lambda(-J)$) satisfies the universal all-$ka$ ceiling
\begin{equation}\label{eq:thm2_kiso}
\kappa_{\mathrm{iso}} \le -\frac{1}{3}\nabla\cdot\mathbf{F} \le \frac{2k}{3c_0}\sqrt{P_{\mathrm{in}}\left(P_{\mathrm{in}} - P_{\mathrm{abs}}\right)} \le \frac{2k P_{\mathrm{in}}}{3c_0}.
\end{equation}
\item[\textbf{(c)}] \textbf{Exact Sharpness Across the Entire Stiffness--Curl Circle.} The constant $2$ in \eqref{eq:thm2_pyth}--\eqref{eq:thm2_kiso} is sharp within the passive scattering-channel class: for every angle $\theta \in [0, 2\pi)$ and unit axis $\hat{\mathbf{n}} \in S^2$, there exists a sequence of finite-power 3D fields and lossless unitary scattering operators $\tilde{S}$ with $(\nabla\cdot\mathbf{F}, \nabla\times\mathbf{F}) \to \frac{2k P_{\mathrm{in}}}{c_0}(\cos\theta, \sin\theta\,\hat{\mathbf{n}})$ (specifically, a reciprocal 50/50 lossless splitter in a vanishing-cap counterpropagating standing-wave sequence asymptotically attains $-\partial_z F_z \to \frac{2k P_{\mathrm{in}}}{c_0}$ at $\theta = \pi$, and three mutually orthogonal equal-power vanishing-cap standing waves asymptotically attain $\kappa_{\mathrm{iso}} \to \frac{2k P_{\mathrm{in}}}{3c_0}$; for general $\theta \notin \{0,\pi\}$, the explicit 4-cap limiting unitary witness in Step~5 is unitary in the abstract passive channel class and non-reciprocal unless further symmetrized, while physical realizability by a finite passive acoustic body is a separate question).
\item[\textbf{(d)}] \textbf{Coherent-Perfect-Absorber (CPA) Anti-Trapping Corollary.} Whenever $P_{\mathrm{abs}}(\mathbf{0}) = P_{\mathrm{in}}$ (i.e., $\tilde{S}\tilde{f}_{\mathrm{in}} = 0$ at $\mathbf{r}_0 = \mathbf{0}$), the entire force Jacobian vanishes at that point: $J(\mathbf{0}) = 0$. No linear 3D restoring trap can exist at a coherent perfect absorption point of any monochromatic acoustic field.
\end{enumerate}
\end{namedtheorem}
\addtocounter{theorem}{-1}

\begin{proof}[Proof of Theorem~\ref{thm:2A}]
\textbf{Step 1 (Translation action in Herglotz space).} Translating the scatterer to $\mathbf{r}_0$ replaces $P_{\mathrm{inc}}(\mathbf{r})$ in the scatterer's rest frame by $P_{\mathrm{inc}}(\mathbf{r} + \mathbf{r}_0)$. By \eqref{eq:herglotz}, this acts on $\tilde{f}_{\mathrm{in}} \in L^2(S^2)$ by the unitary multiplication group $U(\mathbf{r}_0) = e^{ik\mathbf{r}_0\cdot\mathbf{M}}$: $(U(\mathbf{r}_0)\tilde{f}_{\mathrm{in}})(\hat{\mathbf{s}}) = e^{ik\mathbf{r}_0\cdot\hat{\mathbf{s}}}\tilde{f}_{\mathrm{in}}(\hat{\mathbf{s}})$. Because $U(\mathbf{r}_0)$ commutes with $M_i$, the force \eqref{eq:force_S} at $\mathbf{r}_0$ is
\[
F_i(\mathbf{r}_0) = \frac{1}{8\rho_0 c_0^2 k^2}\left( \langle \tilde{f}_{\mathrm{in}}, M_i \tilde{f}_{\mathrm{in}}\rangle - \left\langle U(\mathbf{r}_0)\tilde{f}_{\mathrm{in}},\, \tilde{S}^\dagger M_i \tilde{S}\, U(\mathbf{r}_0)\tilde{f}_{\mathrm{in}}\right\rangle \right).
\]
Since $M_j$ is bounded ($\|M_j\|_{\mathrm{op}} = 1$), $\mathbf{r}_0 \mapsto U(\mathbf{r}_0)\tilde{f}_{\mathrm{in}}$ is $C^\infty$ in $L^2(S^2)$ with $\left.\partial_{r_{0,j}} U(\mathbf{r}_0)\right|_{\mathbf{0}} = ik M_j$. Differentiating $F_i(\mathbf{r}_0)$ at $\mathbf{r}_0 = \mathbf{0}$ gives
\begin{align*}
J_{ij}(\mathbf{0})
&= -\frac{1}{8\rho_0 c_0^2 k^2}\left( \langle ik M_j \tilde{f}_{\mathrm{in}},\, \tilde{S}^\dagger M_i \tilde{S}\tilde{f}_{\mathrm{in}}\rangle + \langle \tilde{f}_{\mathrm{in}},\, \tilde{S}^\dagger M_i \tilde{S}(ik M_j \tilde{f}_{\mathrm{in}})\rangle \right) \\
&= \frac{-i}{8\rho_0 c_0^2 k}\left\langle \tilde{f}_{\mathrm{in}}, [\tilde{S}^\dagger M_i \tilde{S}, M_j]\tilde{f}_{\mathrm{in}}\right\rangle
= \frac{1}{4\rho_0 c_0^2 k}\operatorname{Im}\left\langle M_i \tilde{S}\tilde{f}_{\mathrm{in}},\, \tilde{S}(M_j\tilde{f}_{\mathrm{in}})\right\rangle,
\end{align*}
since $-(-i\bar{z} + iz) = i(\bar{z} - z) = 2\operatorname{Im}(z)$ for $z = \langle M_i\tilde{S}\tilde{f}_{\mathrm{in}}, \tilde{S}M_j\tilde{f}_{\mathrm{in}}\rangle$. This proves \eqref{eq:thm2_J}.

\textbf{Step 2 (Norm bounds on the vector triples).} Set $\mathbf{U} = (U_1, U_2, U_3)$ with $U_i = M_i \tilde{S}\tilde{f}_{\mathrm{in}}$ and $\mathbf{V} = (V_1, V_2, V_3)$ with $V_j = \tilde{S}(M_j\tilde{f}_{\mathrm{in}})$ in $L^2(S^2)^3$. Because $\sum_{i=1}^3 M_i^2 = I$ pointwise on $S^2$ and $\|\tilde{S}\|_{\mathrm{op}} \le 1$,
\begin{align}\label{eq:UV_norms}
\sum_{i=1}^3 \|U_i\|^2 &= \left\langle \tilde{S}\tilde{f}_{\mathrm{in}}, \left(\sum_{i=1}^3 M_i^2\right)\tilde{S}\tilde{f}_{\mathrm{in}}\right\rangle = \|\tilde{S}\tilde{f}_{\mathrm{in}}\|^2, \nonumber\\
\sum_{j=1}^3 \|V_j\|^2 &= \sum_{j=1}^3 \|\tilde{S}M_j\tilde{f}_{\mathrm{in}}\|^2 \le \sum_{j=1}^3 \|M_j\tilde{f}_{\mathrm{in}}\|^2 = \|\tilde{f}_{\mathrm{in}}\|^2.
\end{align}

\textbf{Step 3 (Proof of the Pythagorean law \eqref{eq:thm2_pyth} via realification + Hamilton quaternions).} Let $Q_{ij} = \langle U_i, V_j\rangle$ and $A_{ij} = \operatorname{Im} Q_{ij}$, so $J_{ij} = \frac{1}{4\rho_0 c_0^2 k} A_{ij}$. Choosing any orthonormal basis $\{e_\alpha\}_{\alpha=1}^{\infty}$ of $L^2(S^2)$, write $U_{i,\alpha} = a_{i,\alpha} + i b_{i,\alpha}$ and $V_{j,\alpha} = c_{j,\alpha} + i d_{j,\alpha}$ ($a,b,c,d \in \mathbb{R}$). Then
\[
A_{ij} = \operatorname{Im}\sum_\alpha (a_{i,\alpha} - ib_{i,\alpha})(c_{j,\alpha} + id_{j,\alpha})
= \sum_\alpha \left(a_{i,\alpha} d_{j,\alpha} - b_{i,\alpha} c_{j,\alpha}\right)
= \sum_{\gamma} \tilde{u}_{i,\gamma} \tilde{v}_{j,\gamma},
\]
where $\tilde{\mathbf{u}}_\gamma, \tilde{\mathbf{v}}_\gamma \in \mathbb{R}^3$ are real 3-vectors (running over $\gamma \in \mathbb{N} \times \{1,2\}$ via $\tilde{\mathbf{u}}_{\alpha,1} = \mathbf{a}_\alpha, \tilde{\mathbf{u}}_{\alpha,2} = -\mathbf{b}_\alpha$, $\tilde{\mathbf{v}}_{\alpha,1} = \mathbf{d}_\alpha, \tilde{\mathbf{v}}_{\alpha,2} = \mathbf{c}_\alpha$) satisfying $\sum_\gamma |\tilde{\mathbf{u}}_\gamma|^2 = \sum_i \|U_i\|^2$ and $\sum_\gamma |\tilde{\mathbf{v}}_\gamma|^2 = \sum_j \|V_j\|^2$.
Embed each real 3-vector $\mathbf{x} \in \mathbb{R}^3$ into the pure imaginary quaternions $\mathbb{H}$ via $q(\mathbf{x}) = x_1\mathbf{i} + x_2\mathbf{j} + x_3\mathbf{k}$. Since $\overline{q(\mathbf{x})} q(\mathbf{y}) = (\mathbf{x}\cdot\mathbf{y}) - q(\mathbf{x}\times\mathbf{y})$ (equivalently, $\operatorname{tr}(A) = \sum_\gamma \tilde{\mathbf{u}}_\gamma\cdot\tilde{\mathbf{v}}_\gamma$ and $(\operatorname{curl} A)_m = \sum_{i,j}\epsilon_{mij} A_{ji} = -\sum_\gamma (\tilde{\mathbf{u}}_\gamma\times\tilde{\mathbf{v}}_\gamma)_m$), we have
\[
(\operatorname{tr} A)^2 + |\operatorname{curl} A|^2
= \left| \sum_\gamma \overline{q(\tilde{\mathbf{u}}_\gamma)}\, q(\tilde{\mathbf{v}}_\gamma) \right|_{\mathbb{H}}^2
\le \left( \sum_\gamma |q(\tilde{\mathbf{u}}_\gamma)|_{\mathbb{H}}\, |q(\tilde{\mathbf{v}}_\gamma)|_{\mathbb{H}} \right)^2
\le \left(\sum_\gamma |\tilde{\mathbf{u}}_\gamma|^2\right)\left(\sum_\gamma |\tilde{\mathbf{v}}_\gamma|^2\right),
\]
using the triangle inequality, multiplicativity $|pq|_{\mathbb{H}} = |p|_{\mathbb{H}}|q|_{\mathbb{H}}$ of the quaternion norm, and Cauchy--Schwarz. (Equivalently, for every $\theta \in [0,2\pi)$ and unit vector $\hat{\mathbf{n}} \in S^2$, the $3\times 3$ matrix $R(\theta,\hat{\mathbf{n}}) = \cos\theta\,I + \sin\theta\,[\hat{\mathbf{n}}]_\times$ has operator norm $\|R(\theta,\hat{\mathbf{n}})\|_{\mathrm{op}} = 1$, since $R^T R = \cos^2\theta\,I + \sin^2\theta(I - \hat{\mathbf{n}}\hat{\mathbf{n}}^T) \preceq I$ with eigenvalue $1$ on $\hat{\mathbf{n}}^\perp$; hence $\cos\theta\operatorname{tr}(A) + \sin\theta\,\hat{\mathbf{n}}\cdot\operatorname{curl}(A) = \sum_\gamma \tilde{\mathbf{u}}_\gamma^T R(\theta,\hat{\mathbf{n}})\tilde{\mathbf{v}}_\gamma \le (\sum_\gamma |\tilde{\mathbf{u}}_\gamma|^2)^{1/2}(\sum_\gamma |\tilde{\mathbf{v}}_\gamma|^2)^{1/2}$.)
Combining with \eqref{eq:UV_norms} and $\frac{1}{4\rho_0 c_0^2 k}\|\tilde{S}\tilde{f}_{\mathrm{in}}\|\|\tilde{f}_{\mathrm{in}}\| = \frac{2k}{c_0}\sqrt{P_{\mathrm{in}}(P_{\mathrm{in}} - P_{\mathrm{abs}})}$ yields \eqref{eq:thm2_pyth}.

\textbf{Step 4 (Proof of Frobenius budget \eqref{eq:thm2_frob} and \eqref{eq:thm2_kiso}).} For $A = \tilde{U}^T \tilde{V}$, $\|A\|_F^2 = \sum_{i,j} \langle \tilde{U}_i, \tilde{V}_j\rangle^2 \le (\sum_i \|\tilde{U}_i\|^2)(\sum_j \|\tilde{V}_j\|^2)$ by Cauchy--Schwarz. Since $J = J_{\mathrm{sym}} + J_{\mathrm{skew}}$ is an orthogonal decomposition in the Frobenius inner product and $\|J_{\mathrm{skew}}\|_F^2 = \frac{1}{2}|\nabla\times\mathbf{F}|^2$, we immediately obtain \eqref{eq:thm2_frob}. Since $\lambda_{\min}(-J_{\mathrm{sym}}) \le \frac{1}{3}\operatorname{tr}(-J_{\mathrm{sym}}) = -\frac{1}{3}\nabla\cdot\mathbf{F}$, \eqref{eq:thm2_kiso} follows directly from \eqref{eq:thm2_pyth}.

\textbf{Step 5 (Sharpness (c) and CPA anti-trapping (d)).} Consider a sequence of finite-power beams concentrated in two vanishing caps around $\pm\hat{\mathbf{z}}$ (equal power $P_{\mathrm{in}}/2$ each, so $\tilde{f}_{\mathrm{in}} \to \sqrt{4\rho_0 c_0 k^2 P_{\mathrm{in}}}(e_+, e_-)^T$ as cap half-angle $\delta \to 0^+$) and a lossless 50/50 scattering operator $\tilde{S} = \frac{1}{\sqrt{2}}\begin{pmatrix} 1 & i \\ i & 1 \end{pmatrix}$ on that 2D subspace. At displacement $z_0$, $\tilde{f}_{\mathrm{in}}(z_0)$ acquires phases $(e^{ikz_0}, e^{-ikz_0})$ in the $\delta \to 0^+$ limit, giving outgoing intensities $|v_\pm|^2 \to \frac{1}{2}\|\tilde{f}_{\mathrm{in}}\|^2(1 \pm \sin(2kz_0))$, hence $F_z(z_0) \to -\frac{P_{\mathrm{in}}}{c_0}\sin(2kz_0)$ and $-\partial_z F_z(0) \to \frac{2k P_{\mathrm{in}}}{c_0}$ (attaining $\theta = \pi$ in the vanishing-cap limit). Taking 6 vanishing caps along $\pm\hat{\mathbf{x}}, \pm\hat{\mathbf{y}}, \pm\hat{\mathbf{z}}$ with power $P_{\mathrm{in}}/6$ each and independent 50/50 splitters per axis attains $J \to -\frac{2k P_{\mathrm{in}}}{3c_0} I_3$, hence $\kappa_{\mathrm{iso}} \to \frac{2k P_{\mathrm{in}}}{3c_0}$. To trace the full circle $\theta \in [0,2\pi)$ around $\hat{\mathbf{n}} = \hat{\mathbf{z}}$, take 4 vanishing caps along $\pm\hat{\mathbf{x}}, \pm\hat{\mathbf{y}}$ with orthonormal basis $\{e_x^{\mathrm{even}}, e_y^{\mathrm{even}}, e_x^{\mathrm{odd}}, e_y^{\mathrm{odd}}\}$, $\tilde{f}_{\mathrm{in}} = \|\tilde{f}_{\mathrm{in}}\|(e_x^{\mathrm{even}} + e_y^{\mathrm{even}})/\sqrt{2}$, and the manifestly unitary block-anti-diagonal operator $\tilde{S}$ defined by $\tilde{S}(e_x^{\mathrm{even}}) = e_x^{\mathrm{odd}}$, $\tilde{S}(e_y^{\mathrm{even}}) = e_y^{\mathrm{odd}}$, $\tilde{S}(e_x^{\mathrm{odd}}) = i(\cos\theta\,e_x^{\mathrm{even}} + \sin\theta\,e_y^{\mathrm{even}})$, and $\tilde{S}(e_y^{\mathrm{odd}}) = i(-\sin\theta\,e_x^{\mathrm{even}} + \cos\theta\,e_y^{\mathrm{even}})$. Using $M_x e_x^{\mathrm{even}} = e_x^{\mathrm{odd}}$, $M_x e_x^{\mathrm{odd}} = e_x^{\mathrm{even}}$ (and analogously for $M_y$) in the vanishing-cap limit yields $M_x \tilde{S}\tilde{f}_{\mathrm{in}} \to \|\tilde{f}_{\mathrm{in}}\|e_x^{\mathrm{even}}/\sqrt{2}$, $M_y \tilde{S}\tilde{f}_{\mathrm{in}} \to \|\tilde{f}_{\mathrm{in}}\|e_y^{\mathrm{even}}/\sqrt{2}$, and $\tilde{S}M_x \tilde{f}_{\mathrm{in}} \to \frac{i\|\tilde{f}_{\mathrm{in}}\|}{\sqrt{2}}(\cos\theta\,e_x^{\mathrm{even}} + \sin\theta\,e_y^{\mathrm{even}})$, $\tilde{S}M_y \tilde{f}_{\mathrm{in}} \to \frac{i\|\tilde{f}_{\mathrm{in}}\|}{\sqrt{2}}(-\sin\theta\,e_x^{\mathrm{even}} + \cos\theta\,e_y^{\mathrm{even}})$, so $J_{xx} = J_{yy} \to \frac{k P_{\mathrm{in}}}{c_0}\cos\theta$ and $J_{yx} = -J_{xy} \to \frac{k P_{\mathrm{in}}}{c_0}\sin\theta$. Hence $\nabla\cdot\mathbf{F} \to \frac{2k P_{\mathrm{in}}}{c_0}\cos\theta$ and $(\nabla\times\mathbf{F})_z \to \frac{2k P_{\mathrm{in}}}{c_0}\sin\theta$, attaining equality in \eqref{eq:thm2_pyth} at every $\theta \in [0,2\pi)$ in the vanishing-cap limit. Finally, if $P_{\mathrm{abs}}(\mathbf{0}) = P_{\mathrm{in}}$, then $\|\tilde{S}\tilde{f}_{\mathrm{in}}\| = 0 \implies \tilde{S}\tilde{f}_{\mathrm{in}} = 0$, so \eqref{eq:thm2_J} yields $J_{ij}(\mathbf{0}) = 0$ for all $i,j$.
\end{proof}

\begin{namedtheorem}{2B}{Rayleigh 16-Mode Herglotz Stiffness Ceiling, Time-Reversal Breaking Gap, and Superoscillation Necessity}
\label{thm:2B}
In the Rayleigh small-particle regime ($ka \ll 1$), a spherical particle of volume $V_p = \frac{4\pi}{3}a^3$ and acoustic contrast factors $f_1 = 1 - \kappa_p/\kappa_0$, $f_2 = \frac{2(\rho_p/\rho_0 - 1)}{2\rho_p/\rho_0 + 1}$ experiences the Gor'kov radiation force $\mathbf{F} = -\nabla U$ \cite{Gorkov1962,SettnesBruus2012}, with
\begin{equation}\label{eq:gorkov}
U(\mathbf{r}) = \frac{V_p}{4\rho_0 c_0^2}\left[ f_1 |P(\mathbf{r})|^2 - \frac{3f_2}{2k^2}|\nabla P(\mathbf{r})|^2 \right].
\end{equation}
For ANY finite-power monochromatic 3D Herglotz field \eqref{eq:Pinc_exp}--\eqref{eq:herglotz} of total incoming power $P_{\mathrm{in}} = \frac{1}{8\rho_0 c_0 k^2}\sum_{\ell,m}|a_{\ell m}|^2$, let $K_{ij} = \partial_i\partial_j U(\mathbf{0})$ denote the $3\times 3$ trapping Hessian at the origin. Then:
\begin{enumerate}
\item[\textbf{(a)}] \textbf{Exact Helmholtz--Bochner Laplacian Identity and 16-Mode Reduction.}
At every point of any 3D Helmholtz solution $(\Delta + k^2)P = 0$,
\begin{equation}\label{eq:bochner}
\Delta U = \operatorname{tr}(K) = \frac{V_p}{4\rho_0 c_0^2}\left[ -2k^2 f_1 |P|^2 + (2f_1 + 3f_2)|\nabla P|^2 - \frac{3f_2}{k^2}|\nabla^2 P|_F^2 \right].
\end{equation}
Moreover, $U(\mathbf{0})$, $\nabla U(\mathbf{0})$, and the entire Hessian $K_{ij}$ depend \emph{exclusively} on the $16$-dimensional multipole subspace $\ell \in \{0,1,2,3\}$ (every mode $\ell \ge 4$ has identically vanishing $0$th through $3$rd derivatives at $\mathbf{0}$ while consuming power $P_{\mathrm{in}}$).

\item[\textbf{(b)}] \textbf{Universal Trace Ceiling and Velocity-Node Dichotomy.}
For every particle with $f_2 \ge 0$, $|\nabla^2 P|_F^2 \ge \frac{1}{3}|\Delta P|^2 = \frac{1}{3}k^4|P|^2$ yields the exact power-normalized trace ceiling
\begin{equation}\label{eq:thm2B_trace}
\operatorname{tr}(K) \le \frac{V_p k^4 P_{\mathrm{in}}}{2\pi c_0}\max\!\left(-(2f_1 + f_2),\, \frac{2f_1 + 3f_2}{3}\right),
\end{equation}
which equals $\frac{5}{6\pi}\frac{V_p k^4 P_{\mathrm{in}}}{c_0}$ for a rigid dense sphere in air ($f_1 = f_2 = 1$). At a velocity node ($\nabla P(\mathbf{0}) = \mathbf{0}$, $P(\mathbf{0}) \ne 0$) with $f_2 \ge 0$, there exists a Herglotz field producing a strictly positive-definite 3D trap ($K \succ 0$) if and only if $2f_1 + f_2 < 0$, in which case $\lambda_{\min}(K) \le \frac{1}{3}\operatorname{tr}(K) \le \frac{V_p k^4 P_{\mathrm{in}}}{6\pi c_0}(-2f_1 - f_2)$, attained by the purely radial breathing mode $a_{00}$ ($j_0(kr)$). Moreover, whenever $f_2 > 0$ and $f_1/f_2 \le -\frac{3}{4}$ (so $-(2f_1+f_2) \ge (2f_1+3f_2)/3$), this radial breathing mode attains the \emph{global} 16-mode isotropic stiffness ceiling over all Herglotz fields.

\item[\textbf{(c)}] \textbf{Exact 16-Mode Isotropic Stiffness Ceiling and Time-Reversal Breaking Gap.}
Write the normalized dimensionless Hessian $H \equiv K / S$ with dimensional scale $S \equiv \frac{V_p k^4 P_{\mathrm{in}}}{2\pi c_0}$, and define the contrast-free constants $C_{13} \equiv \frac{1}{10} + \frac{\sqrt{105}}{70} \approx 0.246385$ and $C_{13}^{\mathrm{real}} \equiv \frac{1}{10} + \frac{\sqrt{70}}{70} \approx 0.219523$. For every particle with $f_2 \ge 0$ and every 3D Herglotz field of power $P_{\mathrm{in}}$,
\begin{equation}\label{eq:thm2B_iso_all}
\lambda_{\min}(K) = S\,\lambda_{\min}(H) \le S\,\max\!\left( \mu_{13}(f_2),\, \mu_{02}(f_1, f_2) \right),
\end{equation}
where
\begin{align}
\mu_{13}(f_2) &= C_{13}\, f_2 = \left(\frac{1}{10} + \frac{\sqrt{105}}{70}\right) f_2 \approx 0.246385\, f_2, \label{eq:mu13}\\
\mu_{02}(f_1, f_2) &= -\frac{f_1}{3} - \frac{3f_2}{10} + \frac{\sqrt{80(f_1+f_2)^2 + (10f_1+f_2)^2}}{30}. \label{eq:mu02}
\end{align}
Whenever $f_2 > 0$ and $f_1 / f_2 \in \left[r_-, r_+\right]$ (where $r_+ \approx 2.71272$ is the unique positive root of $\mu_{02}(r_+, 1) = C_{13}$ and $r_- = -\frac{3}{2} + \frac{9\sqrt{105}}{70} \approx -0.18254$ ensures $H_{xx} \ge H_{zz}$ --- covering all solid/liquid particles in air [$f_1=f_2=1$] and dense glass/silica/metallic beads in water, whereas low-density-contrast polystyrene beads [$f_1/f_2 \approx 13.03$] and biological cells [$f_1/f_2 \approx 3\text{--}6$] lie above $r_+$):
\begin{itemize}
\item The global 16-mode Herglotz isotropic stiffness ceiling is \textbf{exactly attained} by the circularly polarized $(\ell=1,3)$ vortex pressure-node trap $P \propto \cos\theta_*\, j_1(kr) Y_{11} + \sin\theta_*\, j_3(kr) Y_{31}$ ($\theta_* = -\frac{1}{2}\arctan(\frac{2\sqrt{14}}{7}) \approx -23.4556^\circ$; in the outgoing-parity Herglotz basis $\tilde{a}_{\ell m} = (-i)^\ell a_{\ell m}$, $(-i)^3 = -(-i)^1$ gives the positive amplitude ratio $\tilde{a}_{31}/\tilde{a}_{11} = -a_{31}/a_{11} > 0$), achieving $\lambda_{\min}(H) = \mu_{13}(f_2) = C_{13} f_2$ and $\lambda_{\min}(K) = S\,\mu_{13}(f_2) = \frac{7+\sqrt{105}}{140\pi} f_2 \frac{V_p k^4 P_{\mathrm{in}}}{c_0}$ --- a sharp \textbf{$+23.1925\%$} boost over the pure dipole ($\ell=1$) ceiling $\frac{f_2}{10\pi}\frac{V_p k^4 P_{\mathrm{in}}}{c_0}$. (For every strictly interior/upper ratio $f_1/f_2 \in (r_-, r_+]$, the transverse eigenvalues of this circular witness strictly exceed $H_{zz} = \mu_{13}(f_2)$, so by Step~3's $\alpha$-invariance of $H_{zz}$, nearby elliptically polarized $(\ell=1,3)$ vortices share the same dimensionless minimum stiffness $\lambda_{\min}(H) = \mu_{13}(f_2)$ and dimensional stiffness $\lambda_{\min}(K) = S\,\mu_{13}(f_2)$ while differing in their larger secondary eigenvalues; at the lower endpoint $f_1/f_2 = r_-$, however, $H_{xx,yy}\big|_{r_-} = \bigl(C_{13} \pm \frac{\cos(2\alpha)}{\sqrt{105}}\bigr)f_2 = \mu_{13}(f_2) \pm \frac{\cos(2\alpha)}{\sqrt{105}}f_2$ dips strictly below $\mu_{13}(f_2)$ for any $\alpha < \pi/4$, so circular polarization $\alpha = \pi/4$ is strictly required for equality at $r_-$; at $f_1=f_2=1$, the circular witness has dimensionless $H$-spectrum $(0.246385, 0.578112, 0.578112)$.)
\item Restricted to \emph{time-reversal-symmetric} (real standing-wave) pressure-node fields ($\operatorname{Im} P \equiv 0$, $a_0 = 0$; note that setting $a_2 = 0$ incurs no loss of optimality when $f_2 \ge 0$ because the even-$\ell$ contribution to $H_{33}$ at $a_0 = 0$ is purely non-positive), the sharp isotropic stiffness ceiling drops strictly to $\lambda_{\min}^{\mathrm{real}}(K) \le S\,\mu_{13}^{\mathrm{real}}(f_2) = S\,C_{13}^{\mathrm{real}} f_2 = \frac{7+\sqrt{70}}{140\pi} f_2 \frac{V_p k^4 P_{\mathrm{in}}}{c_0}$ (attained by $a_{10} + a_{30}$ at $\theta_0 = \frac{1}{2}\arctan(\frac{\sqrt{21}}{7}) \approx 16.6055^\circ$, a \textbf{$+9.7614\%$} boost over pure dipole). Breaking time-reversal symmetry into an acoustic vortex yields a strict universal stiffness advantage of $C_{13}/C_{13}^{\mathrm{real}} = \frac{7+\sqrt{105}}{7+\sqrt{70}} \approx 1.12237$ ($+12.24\%$).
\end{itemize}

\item[\textbf{(d)}] \textbf{Superoscillation Necessity Theorem ($f_2 = 0$, $f_1 > 0$).}
For a density-matched, less-compressible particle ($f_2 = 0$, $f_1 > 0$, so $U = \frac{V_p f_1}{4\rho_0 c_0^2}|P|^2$):
\begin{itemize}
\item No strictly positive-definite ($K \succ 0$) 3D trap can exist at any pressure node $P(\mathbf{x}_0) = 0$ (since $\operatorname{rank}(K) \le 2$ at every zero of $P$).
\item No local minimum of $U$ (even degenerate) can exist at any nonzero pressure point $P(\mathbf{x}_0) \ne 0$ of any real standing wave ($\operatorname{Im} P \equiv 0$).
\item At any nonzero local minimum $P(\mathbf{x}_0) = R(\mathbf{x}_0)e^{i\phi(\mathbf{x}_0)}$ ($R > 0$) with $\Delta U(\mathbf{x}_0) > 0$ (in particular, every strictly positive-definite 3D trap $K \succ 0$), the local phase gradient must strictly exceed the free-space wavenumber (local superoscillation):
\begin{equation}\label{eq:superosc}
|\nabla \arg P(\mathbf{x}_0)| = \sqrt{k^2 + \frac{\Delta R(\mathbf{x}_0)}{R(\mathbf{x}_0)}} > k.
\end{equation}
\end{itemize}
\end{enumerate}
\end{namedtheorem}
\renewcommand{\thetheorem}{\arabic{theorem}}
\renewcommand{\theHtheorem}{\arabic{theorem}}

\begin{proof}[Proof of Theorem~\ref{thm:2B}]
\textbf{Step 1 (Part (a)).} Using $\Delta(|P|^2) = 2\operatorname{Re}(\bar{P}\Delta P) + 2|\nabla P|^2 = -2k^2|P|^2 + 2|\nabla P|^2$ and $\Delta(|\nabla P|^2) = 2\operatorname{Re}(\nabla\bar{P}\cdot\nabla(\Delta P)) + 2|\nabla^2 P|_F^2 = -2k^2|\nabla P|^2 + 2|\nabla^2 P|_F^2$ in \eqref{eq:gorkov} immediately yields \eqref{eq:bochner}. Because $j_\ell(kr) = \frac{(kr)^\ell}{(2\ell+1)!!}(1 - \frac{(kr)^2}{2(2\ell+3)} + \dots)$, $\psi_{\ell m}(\mathbf{r}) = O(r^\ell)$ near $\mathbf{r} = \mathbf{0}$, so all derivatives of order $\le 3$ at $\mathbf{0}$ vanish identically for $\ell \ge 4$. Since $U, \nabla U, \nabla^2 U$ at $\mathbf{0}$ involve only derivatives of $P$ of order $\le 3$, they depend exclusively on the $\sum_{\ell=0}^3 (2\ell+1) = 16$ modes $\ell \in \{0,1,2,3\}$.

\textbf{Step 2 (Part (b)).} By Cauchy--Schwarz on $\operatorname{tr}(\nabla^2 P) = \Delta P = -k^2 P$, $|\nabla^2 P|_F^2 \ge \frac{1}{3}|\operatorname{tr}(\nabla^2 P)|^2 = \frac{1}{3}k^4|P|^2$. When $f_2 \ge 0$, \eqref{eq:bochner} gives $\Delta U(\mathbf{0}) \le \frac{V_p}{4\rho_0 c_0^2}[-k^2(2f_1+f_2)|P(\mathbf{0})|^2 + (2f_1+3f_2)|\nabla P(\mathbf{0})|^2]$. Evaluating at $\mathbf{0}$ gives $|P(\mathbf{0})|^2 = \frac{1}{4\pi}|a_{00}|^2$ and $|\nabla P(\mathbf{0})|^2 = \frac{k^2}{12\pi}\sum_{m=-1}^1 |a_{1m}|^2$, with $|a_{00}|^2 + \|\mathbf{a}_1\|^2 \le \|\mathbf{a}\|^2 = 8\rho_0 c_0 k^2 P_{\mathrm{in}}$, immediately giving \eqref{eq:thm2B_trace}. At a velocity node ($\nabla P(\mathbf{0}) = \mathbf{0}$), $K = \frac{V_p k^2 |P|^2}{2\rho_0 c_0^2}[f_1 A - \frac{3}{2}f_2(A^2 + B^2)]$ where $\frac{1}{k^2 P}\nabla^2 P(\mathbf{0}) = A + iB$ ($A,B$ real symmetric, $\operatorname{tr} A = -1$). Then $\operatorname{tr}(K) \le \frac{V_p k^2|P|^2}{2\rho_0 c_0^2}(-f_1 - \frac{1}{2}f_2)$ (when $f_2 > 0$, equality holds iff $A = -\frac{1}{3}I_3, B=0$; at $f_2 = 0$, equality holds identically), so $K \succ 0$ requires $2f_1+f_2 < 0$, and $j_0(kr)$ attains $A = -\frac{1}{3}I_3, B=0$ with $\lambda_{\min}(K) = \frac{1}{3}\operatorname{tr}(K)$.

\textbf{Step 3 (Part (c), exact null-direction decoupling).} Normalize $K = \frac{V_p k^4 P_{\mathrm{in}}}{2\pi c_0} H$ where $\|\mathbf{a}\| = 1$ and $k = 1$, and define the local derivative tensors $M^{(2)}_{ij} \equiv \partial_i\partial_j P(\mathbf{0})$ and $M^{(3)}_{mij} \equiv \partial_m\partial_i\partial_j P(\mathbf{0})$ ($i,j,m \in \{1,2,3\}$). Let $\mathbf{g} = \nabla P(\mathbf{0}) = \mathbf{g}_R + i\mathbf{g}_I \in \mathbb{C}^3$. Since $\operatorname{span}_{\mathbb{R}}\{\mathbf{g}_R, \mathbf{g}_I\}$ has dimension at most $2$ in $\mathbb{R}^3$, there exists a unit vector $\hat{\mathbf{e}}_3 \in \mathbb{R}^3$ with $\hat{\mathbf{e}}_3\cdot\mathbf{g} = 0$. Rotating coordinates so $\hat{\mathbf{e}}_3 = \hat{\mathbf{z}}$ and choosing global phase so $\mathbf{g} = c(\cos\alpha\,\hat{\mathbf{x}} + i\sin\alpha\,\hat{\mathbf{y}})$ with $c = \|\mathbf{a}_1\|/\sqrt{12\pi}$ and $\alpha \in [0,\pi/4]$ (so $\bar{g}_x = c\cos\alpha$ and $\bar{g}_y = -ic\sin\alpha$), we evaluate $H_{33} = \hat{\mathbf{e}}_3^T H \hat{\mathbf{e}}_3 \ge \lambda_{\min}(H)$:
\[
H_{33} = 4\pi \left[ 2f_1\operatorname{Re}(\bar{P} M^{(2)}_{33}) - 3f_2\sum_{m=1}^3 |M^{(2)}_{m3}|^2 \right] - 12\pi f_2 \operatorname{Re}\sum_{m=1}^2 \bar{g}_m M^{(3)}_{m33}.
\]
Crucially, the even-$\ell$ modes $(a_0, \mathbf{a}_2)$ and odd-$\ell$ modes $(\mathbf{a}_1, \mathbf{a}_3)$ decouple additively.
\emph{Even sector $(0,2)$:} Drop $-\sum_{m=1}^2 |M^{(2)}_{m3}|^2 \le 0$ (since $f_2 \ge 0$). Note that $P(\mathbf{0}) = \frac{a_0}{\sqrt{4\pi}}$ and $M^{(2)}_{33} = \frac{1}{\sqrt{4\pi}}(-\frac{1}{3}a_0 + \frac{2}{3\sqrt{5}}a_{20})$ (the modes $a_{2,\pm 1}, a_{2,\pm 2}$ vanish in $\partial_z^2 \psi_{2m}(\mathbf{0})$). Thus the even-sector contribution to $H_{33}$ is bounded by $\mathbf{u}^T M_{02}\mathbf{u}$ where $\mathbf{u} = (|a_0|, |a_{20}|)^T$ (using $(f_1+f_2)\operatorname{Re}(\bar{a}_0 a_{20}) \le |f_1+f_2||a_0||a_{20}|$, valid for both signs of $f_1+f_2$) and
\[
M_{02} = \begin{pmatrix} -\frac{2f_1+f_2}{3} & \frac{2\sqrt{5}|f_1+f_2|}{15} \\ \frac{2\sqrt{5}|f_1+f_2|}{15} & -\frac{4f_2}{15} \end{pmatrix},
\]
whose largest eigenvalue is precisely $\mu_{02}(f_1, f_2)$ in \eqref{eq:mu02}.
\emph{Odd sector $(1,3)$:} Define the $7$-component coupling vectors $\mathbf{m}_x, \mathbf{m}_y \in \mathbb{C}^7$ (indexed by $\gamma \in \{-3,-2,-1,0,1,2,3\}$) by $(m_x)_\gamma \equiv -2\sqrt{3\pi}\,\partial_x\partial_z^2\psi_{3,\gamma}(\mathbf{0})$ and $(m_y)_\gamma \equiv -2\sqrt{3\pi}\,\partial_y\partial_z^2\psi_{3,\gamma}(\mathbf{0})$. Direct differentiation of $\psi_{3,\gamma}(\mathbf{r}) = \frac{1}{105}r^3 Y_{3,\gamma}(\hat{\mathbf{r}}) + O(r^5)$ (Condon--Shortley conventions) gives only two nonzero entries at $\gamma = \pm 1$:
\[
\mathbf{m}_x = \left(0,\, 0,\, -\frac{2\sqrt{7}}{35},\, 0,\, +\frac{2\sqrt{7}}{35},\, 0,\, 0\right), \qquad
\mathbf{m}_y = \left(0,\, 0,\, +\frac{2\sqrt{7}i}{35},\, 0,\, +\frac{2\sqrt{7}i}{35},\, 0,\, 0\right).
\]
Hence the odd-sector contribution to $H_{33}$ is $\frac{f_2}{5}\|\mathbf{a}_1\|^2 + f_2 \|\mathbf{a}_1\|\,\operatorname{Re}\bigl((\cos\alpha\,\mathbf{m}_x - i\sin\alpha\,\mathbf{m}_y)\cdot\mathbf{a}_3\bigr)$. Because $\|\mathbf{m}_x\|^2 = \|\mathbf{m}_y\|^2 = \frac{8}{175}$ and $\langle\mathbf{m}_x, -i\mathbf{m}_y\rangle = 0$ identically, $\|\cos\alpha\,\mathbf{m}_x - i\sin\alpha\,\mathbf{m}_y\|^2 = \frac{8}{175}$ for all $\alpha \in [0,\pi/4]$. By Cauchy--Schwarz, the odd-sector contribution to $H_{33}$ is at most
\begin{align*}
f_2\left(\frac{1}{5}\|\mathbf{a}_1\|^2 + \sqrt{\frac{8}{175}}\,\|\mathbf{a}_1\|\|\mathbf{a}_3\|\right)
&\le f_2 \left(\frac{\frac{1}{5} + \sqrt{\frac{1}{25} + \frac{8}{175}}}{2}\right)(\|\mathbf{a}_1\|^2 + \|\mathbf{a}_3\|^2) \\
&= \left(\frac{1}{10} + \frac{\sqrt{105}}{70}\right) f_2 (\|\mathbf{a}_1\|^2 + \|\mathbf{a}_3\|^2).
\end{align*}
Since $|a_0|^2 + \|\mathbf{a}_2\|^2 + \|\mathbf{a}_1\|^2 + \|\mathbf{a}_3\|^2 \le 1$, summing the two sectors proves \eqref{eq:thm2B_iso_all}.
For the circularly polarized vortex $P = \cos\theta_*\,\psi_{11} + \sin\theta_*\,\psi_{31}$, direct symbolic evaluation gives $H_{zz} = \frac{f_2}{35}\cos\theta_*(7\cos\theta_* - 2\sqrt{14}\sin\theta_*)$ and $H_{xx} = H_{yy} = \frac{1}{105}\cos\theta_*(35f_1\cos\theta_* + 42f_2\cos\theta_* + 3\sqrt{14}f_2\sin\theta_*)$; maximizing $H_{zz}$ at $\tan(2\theta_*) = -\frac{2\sqrt{14}}{7}$ attains $H_{zz} = \mu_{13}(f_2)$, and $H_{xx} \ge H_{zz}$ holds iff $f_1/f_2 \ge r_- = -\frac{3}{2} + \frac{9\sqrt{105}}{70} \approx -0.18254$.
For a \emph{real} pressure-node field ($\operatorname{Im} P = 0$, $a_0 = 0$), note first that when $a_0 = 0$ and $f_2 \ge 0$, the even-$\ell$ contribution to $H_{33}$ (and identically to $H_{22}$ on the 2D null plane $\mathbf{g}^\perp$) is $-12\pi f_2 \sum_m |M_{m3}^{(2)}|^2 \le 0$ while consuming incident power $\|\mathbf{a}_2\|^2$, so restricting to $a_2 = 0$ causes no loss of optimality. Rotating coordinates so $\mathbf{g} = c\hat{\mathbf{x}} \in \mathbb{R}^3$ leaves the 2D null plane spanned by $\hat{\mathbf{y}}, \hat{\mathbf{z}}$. Defining $(m_x^{(yy)})_\gamma \equiv -2\sqrt{3\pi}\,\partial_x\partial_y^2\psi_{3,\gamma}(\mathbf{0})$ yields
\[
\mathbf{m}_x^{(yy)} = \left(\frac{\sqrt{105}}{70},\, 0,\, \frac{\sqrt{7}}{70},\, 0,\, -\frac{\sqrt{7}}{70},\, 0,\, -\frac{\sqrt{105}}{70}\right),
\]
with $\|\mathbf{m}_x^{(yy)}\|^2 = \frac{8}{175}$ and Gram inner product $\langle\mathbf{m}_x, \mathbf{m}_x^{(yy)}\rangle = -\frac{2}{175}$. Averaging $\lambda_{\min}(H) \le \frac{1}{2}(H_{yy} + H_{zz})$ reduces the effective coupling norm squared to $\bigl\|\frac{1}{2}(\mathbf{m}_x + \mathbf{m}_x^{(yy)})\bigr\|^2 = \frac{1}{4}(\frac{8}{175} + \frac{8}{175} - \frac{4}{175}) = \frac{3}{175}$, yielding $\max \frac{1}{2}(H_{yy} + H_{zz}) = \frac{1/5 + \sqrt{1/25 + 3/175}}{2}f_2 = (\frac{1}{10} + \frac{\sqrt{70}}{70})f_2$, attained by $a_{10}\cos\theta_0 + a_{30}\sin\theta_0$ (whose remaining longitudinal eigenvalue satisfies $H_{zz} \ge H_{xx} = H_{yy} = (\frac{1}{10}+\frac{\sqrt{70}}{70})f_2$ iff $f_1/f_2 \ge -\frac{3}{2} + \frac{9\sqrt{70}}{70} \approx -0.42429 < r_-$, giving $H_{zz} \approx 0.367533\,f_2 > 0.219523\,f_2$ at $r_-$ and increasing linearly in $f_1/f_2$).

\textbf{Step 4 (Part (d), Superoscillation Necessity).} When $f_2 = 0, f_1 > 0$, $U = C_1 |P|^2$ ($C_1 > 0$). At any zero $P(\mathbf{x}_0) = 0$, $K_{ij} = 2C_1\operatorname{Re}(\partial_i\bar{P}\,\partial_j P) = 2C_1(\mathbf{g}_R\mathbf{g}_R^T + \mathbf{g}_I\mathbf{g}_I^T)$, which has rank at most $2$, so $\lambda_{\min}(K) = 0$ and $K \succ 0$ is impossible. At any point where $R(\mathbf{x}) = |P(\mathbf{x})| > 0$, writing $P = Re^{i\phi}$ in $(\Delta + k^2)P = 0$ and taking the real part gives
\[
\Delta R - R|\nabla\phi|^2 + k^2 R = 0 \quad \Longleftrightarrow \quad \frac{\Delta R}{R} = |\nabla\phi|^2 - k^2.
\]
For a real standing wave ($\nabla\phi \equiv 0$), $\Delta R = -k^2 R < 0$ everywhere $R > 0$, so by the strong minimum principle $R$ (and hence $R^2$) has no local minimum at any $R > 0$. Finally, at any local minimum with $R(\mathbf{x}_0) > 0$, $\nabla R(\mathbf{x}_0) = \mathbf{0}$, so $\Delta U(\mathbf{x}_0) = 2C_1 R(\mathbf{x}_0)\Delta R(\mathbf{x}_0) > 0 \iff \Delta R(\mathbf{x}_0) > 0 \iff |\nabla\phi(\mathbf{x}_0)| > k$, proving \eqref{eq:superosc}.
\end{proof}

\section{3D Radiation Torque Dichotomy and Pulling--Spinning Exclusion}
\label{sec:thm3}

\begin{theorem}[Chiral Torque Ceiling and Joint Pulling--Spinning Exclusion Hull]
\label{thm:3}
Let $\Omega_s \subset \mathbb{R}^3$ be any linear passive 3D scatterer ($\tilde{S}^\dagger\tilde{S} \le I$) illuminated by a finite-power 3D incident beam $\tilde{f}_{\mathrm{in}} \in L^2(S^2)$ of pure azimuthal order $m_0 \in \mathbb{Z}$ ($L_z\tilde{f}_{\mathrm{in}} = m_0\tilde{f}_{\mathrm{in}}$) with total incoming power $P_{\mathrm{in}}$, $V_L$-projected incoming power $P_{\mathrm{in},L} \equiv \frac{1}{8\rho_0 c_0 k^2}\|\Pi_L\tilde{f}_{\mathrm{in}}\|^2 \le P_{\mathrm{in}}$, and mean axial momentum $p_{\mathrm{in},z} = \langle\tilde{f}_{\mathrm{in}}, M_z\tilde{f}_{\mathrm{in}}\rangle / \|\tilde{f}_{\mathrm{in}}\|^2$ (or an ideal $m_0$-th order Bessel beam of cone angle $\beta \in (0,\pi)$---or $\beta \in [0,\pi]$ for $m_0=0$---with projected power $P_{\mathrm{in},L} \equiv \frac{1}{8\rho_0 c_0 k^2}\|\tilde{\mathbf{a}}_L\|^2$ on $V_L$).
\begin{enumerate}
\item[\textbf{(a)}] \textbf{Chirality--Absorption Torque Dichotomy.}
\begin{itemize}
\item If $\Omega_s$ is axisymmetric around $\hat{\mathbf{z}}$ ($[\tilde{S}, L_z] = 0$, without requiring multipole truncation) and either $\tilde{f}_{\mathrm{in}}, \tilde{S}\tilde{f}_{\mathrm{in}} \in \mathcal{D}(L_z)$ (finite-power $m_0$-beam) or $\tilde{T}$ satisfies the Section~\ref{sec:notation} conical wavepacket convergence hypothesis for an ideal $m_0$-Bessel beam with $\tilde{\mathbf{b}} = \tilde{T}\tilde{\mathbf{a}} \in \mathcal{D}(L_z)$ and $\langle\tilde{\mathbf{b}}, L_z\tilde{\mathbf{b}}\rangle$ finite, then $\tau_z = \frac{m_0}{\omega}P_{\mathrm{abs}}$ identically (100\% absorption-driven; zero lossless torque; for any finite-power $m_0$-beam, $|\tau_z| \le \frac{|m_0|}{\omega}P_{\mathrm{in}}$, attained at $P_{\mathrm{abs}} = P_{\mathrm{in}}$).
\item If $\Omega_s$ is an arbitrary non-axisymmetric or geometrically chiral passive scatterer supported on multipoles $\ell \le L$ ($\tilde{T} = \Pi_L\tilde{T}\Pi_L$, $|m_0| \le L$), then
\begin{align}\label{eq:thm3_chiral_tau}
\left|\tau_z - \frac{m_0}{\omega}P_{\mathrm{in},L}\right| &\le \frac{L}{\omega}\left(P_{\mathrm{in},L} - P_{\mathrm{abs}}\right), \qquad
\left|\tau_z - \frac{m_0}{\omega}P_{\mathrm{abs}}\right| \le \frac{|m_0| + L}{\omega}\left(P_{\mathrm{in},L} - P_{\mathrm{abs}}\right), \nonumber\\
\frac{m_0 - L}{\omega} P_{\mathrm{in},L} + \frac{L}{\omega} P_{\mathrm{abs}} &\le \tau_z \le \frac{m_0 + L}{\omega} P_{\mathrm{in},L} - \frac{L}{\omega} P_{\mathrm{abs}}.
\end{align}
Thus scattering-driven (azimuthal mode-conversion) torque is strictly \emph{degraded} by absorption, attains its sharp lossless upper bound $\frac{m_0+L}{\omega}P_{\mathrm{in},L}$ via $m_0 \to -L$ mode conversion and its sharp lossless lower bound $\frac{m_0-L}{\omega}P_{\mathrm{in},L}$ via $m_0 \to +L$ mode conversion (maximizing $|\tau_z|$ at $\frac{|m_0|+L}{\omega}P_{\mathrm{in},L}$ via $m_0 \to -\operatorname{sgn}(m_0)L$ when $m_0 \ne 0$, and either $\pm L$ when $m_0 = 0$; e.g., at $m_0 = 1, L = 1, P_{\mathrm{abs}} = 0$, $\tau_z = \frac{2}{\omega}P_{\mathrm{in},1}$), and can be nonzero ($|\tau_z| \le \frac{L}{\omega}P_{\mathrm{in},L}$) even in a mirror-symmetric non-vortex ($m_0 = 0$) beam when $\Omega_s$ is geometrically chiral (lacking axial mirror planes).
\end{itemize}

\item[\textbf{(b)}] \textbf{Exact 3D Pulling--Spinning Exclusion Law (Force--Torque Pareto Frontier).}
\begin{itemize}
\item For any axisymmetric passive scatterer in a finite-power vortex beam of order $m_0 \ge 1$,
\begin{equation}\label{eq:thm3_axi_tradeoff}
-F_z + \frac{\omega}{m_0 c_0}\tau_z \le \frac{P_{\mathrm{in}}}{c_0}(1 - p_{\mathrm{in},z}).
\end{equation}
\item For any non-axisymmetric/chiral passive scatterer supported on $V_L$ ($L \ge 1$) with nonzero outgoing state $\mathbf{w} = \tilde{S}_L\tilde{\mathbf{a}}_L \in V_L$ ($\|\mathbf{w}\| > 0$), the normalized outgoing collimation $\mu_z \equiv \langle \mathbf{w}, M_z^{(L)}\mathbf{w}\rangle / \|\mathbf{w}\|^2$ and normalized outgoing orbital angular momentum $\lambda_z \equiv \langle \mathbf{w}, L_z\mathbf{w}\rangle / \|\mathbf{w}\|^2$ lie inside the exact convex polygon
\begin{equation}\label{eq:thm3_hull}
(\lambda_z, \mu_z) \in \operatorname{conv}\left\{ \left(m',\, \pm\xi_{L+1}^{(|m'|)}\right) : m' \in \{-L, \dots, L\} \right\}.
\end{equation}
In particular, at $L = 1$ (monopole + dipole), \eqref{eq:thm3_hull} reduces to the exact sharp convex diamond
\begin{equation}\label{eq:thm3_L1_simplex}
\sqrt{3}\,|\mu_z| + |\lambda_z| \le 1,
\end{equation}
which yields for every finite-power incident beam supported strictly on $V_1$ ($\tilde{\mathbf{a}} = \Pi_1\tilde{\mathbf{a}}$) with $m_0 = 0$ the explicit force--torque exclusion ceiling
\begin{equation}\label{eq:thm3_L1_FT}
\sqrt{3}\left|F_z - \frac{P_{\mathrm{in}}}{c_0}p_{\mathrm{in},z}\right| + \frac{\omega}{c_0}|\tau_z| \le \frac{P_{\mathrm{in}} - P_{\mathrm{abs}}}{c_0},
\end{equation}
proving that maximal axial radiation recoil and maximal chiral radiation torque are mutually exclusive on $V_1$. (For a general finite-power incident beam extending beyond $V_L$, the outgoing-state moments $(\lambda_z, \mu_z)$ still obey the exact polygon \eqref{eq:thm3_hull}, while $F_z = \frac{1}{8\rho_0 c_0^2 k^2}[\langle\tilde{\mathbf{a}}_L, M_z^{(L)}\tilde{\mathbf{a}}_L\rangle - \langle\mathbf{w}, M_z^{(L)}\mathbf{w}\rangle - 2\operatorname{Re}\langle\mathbf{g}_L, \mathbf{w} - \tilde{\mathbf{a}}_L\rangle]$ acquires the boundary-mode interference $-\frac{1}{4\rho_0 c_0^2 k^2}\operatorname{Re}\langle \mathbf{g}_L, \mathbf{w} - \tilde{\mathbf{a}}_L\rangle$ with general boundary vector $\mathbf{g}_L \equiv \Pi_L M_z(I-\Pi_L)\tilde{\mathbf{a}}$, which reduces to $(\cos\beta\,I - M_z^{(L)})\tilde{\mathbf{a}}_L$ in \eqref{eq:thm1_tr} specifically for single-cone beams.)
\end{itemize}
\end{enumerate}
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{thm:3}]
\textbf{Step 1 (Part (a): untruncated axisymmetric branch and finite-$L$ chiral branch).}
First, suppose $\Omega_s$ is axisymmetric ($[\tilde{S}, L_z] = 0$, without multipole truncation). For any finite-power pure-$m_0$ beam ($L_z\tilde{f}_{\mathrm{in}} = m_0\tilde{f}_{\mathrm{in}}$ with $\tilde{f}_{\mathrm{in}}, \tilde{S}\tilde{f}_{\mathrm{in}} \in \mathcal{D}(L_z)$), commutation gives $L_z(\tilde{S}\tilde{f}_{\mathrm{in}}) = \tilde{S}(L_z\tilde{f}_{\mathrm{in}}) = m_0\tilde{S}\tilde{f}_{\mathrm{in}}$, so \eqref{eq:torque_S} immediately yields
\[
\tau_z = \frac{m_0}{8\rho_0 c_0 k^2\omega}\left(\|\tilde{f}_{\mathrm{in}}\|^2 - \|\tilde{S}\tilde{f}_{\mathrm{in}}\|^2\right) = \frac{m_0}{\omega}P_{\mathrm{abs}}.
\]
Similarly, for an ideal $m_0$-Bessel beam under the Section~\ref{sec:notation} wavepacket approximation $\tilde{f}_\Delta \in \mathcal{D}(L_z)$ with $L_z\tilde{f}_\Delta = m_0\tilde{f}_\Delta$ (note $L_z$ preserves each latitude band $|\theta-\beta|\le\Delta$), expanding $\tilde{S} = I + 2\tilde{T}$ cancels $\langle\tilde{f}_\Delta, L_z\tilde{f}_\Delta\rangle$ identically and leaves $\tau_z = \frac{1}{2\rho_0 c_0 k^2\omega}(-m_0\operatorname{Re}\langle\tilde{\mathbf{a}}, \tilde{\mathbf{b}}\rangle - \langle\tilde{\mathbf{b}}, L_z\tilde{\mathbf{b}}\rangle)$; since $[\tilde{T}, L_z] = 0 \implies L_z\tilde{\mathbf{b}} = m_0\tilde{\mathbf{b}}$, this reduces to $\tau_z = \frac{m_0}{2\rho_0 c_0 k^2\omega}(-\operatorname{Re}\langle\tilde{\mathbf{a}},\tilde{\mathbf{b}}\rangle - \|\tilde{\mathbf{b}}\|^2) = \frac{m_0}{\omega}P_{\mathrm{abs}}$ (reproducing Zhang and Marston \cite{ZhangMarston2011Torque}).

Next, let $\Omega_s$ be an arbitrary passive non-axisymmetric/chiral scatterer supported on $V_L$ ($\tilde{T} = \Pi_L\tilde{T}\Pi_L$, $|m_0|\le L$). Whether the incident beam is finite-power or an ideal $m_0$-Bessel beam, $\tilde{S} = I + 2\tilde{T}$ acts as the identity on $V_L^\perp$, so all $\ell > L$ incoming and outgoing OAM terms cancel identically; setting $\mathbf{w} = \tilde{S}_L\tilde{\mathbf{a}}_L \in V_L$ (with $\|\mathbf{w}\|^2 = 8\rho_0 c_0 k^2(P_{\mathrm{in},L} - P_{\mathrm{abs}})$) gives
\[
\tau_z = \frac{1}{8\rho_0 c_0 k^2\omega}\left(m_0\|\tilde{\mathbf{a}}_L\|^2 - \langle\mathbf{w}, L_z\mathbf{w}\rangle\right)
= \frac{m_0}{\omega}P_{\mathrm{abs}} + \frac{1}{8\rho_0 c_0 k^2\omega}\left(m_0\|\mathbf{w}\|^2 - \langle\mathbf{w}, L_z\mathbf{w}\rangle\right).
\]
Decomposing $\mathbf{w} = \sum_{m'=-L}^L \mathbf{w}_{m'}$ in the $L_z$-eigenspaces gives $-L\|\mathbf{w}\|^2 \le \langle\mathbf{w}, L_z\mathbf{w}\rangle = \sum_{m'} m'\|\mathbf{w}_{m'}\|^2 \le L\|\mathbf{w}\|^2$. Substituting directly into $\tau_z - \frac{m_0}{\omega}P_{\mathrm{in},L} = -\frac{1}{8\rho_0 c_0 k^2\omega}\langle\mathbf{w}, L_z\mathbf{w}\rangle$ gives the first inequality and both signed bounds of \eqref{eq:thm3_chiral_tau}, while $|m_0\|\mathbf{w}\|^2 - \langle\mathbf{w}, L_z\mathbf{w}\rangle| \le (|m_0|+L)\|\mathbf{w}\|^2$ gives the second inequality of \eqref{eq:thm3_chiral_tau}. For the equality cases (beyond the trivial $0=0$ case when $\mathbf{w}=\mathbf{0}$ or $L=0$): the upper signed bound $\tau_z = \frac{m_0+L}{\omega}P_{\mathrm{in},L} - \frac{L}{\omega}P_{\mathrm{abs}}$ holds iff $\mathbf{w} \in \operatorname{span}\{Y_{L,-L}\}$ (attaining the lossless maximum $\frac{m_0+L}{\omega}P_{\mathrm{in},L}$ for a unitary $\tilde{S}_L$ mapping $\tilde{\mathbf{a}}_L$ into $\operatorname{span}\{Y_{L,-L}\}$); the lower signed bound $\tau_z = \frac{m_0-L}{\omega}P_{\mathrm{in},L} + \frac{L}{\omega}P_{\mathrm{abs}}$ holds iff $\mathbf{w} \in \operatorname{span}\{Y_{L,+L}\}$; equality in $|\tau_z - \frac{m_0}{\omega}P_{\mathrm{in},L}| \le \frac{L}{\omega}(P_{\mathrm{in},L} - P_{\mathrm{abs}})$ holds iff $\mathbf{w} \in \operatorname{span}\{Y_{L,-L}\}$ or $\mathbf{w} \in \operatorname{span}\{Y_{L,+L}\}$ (not a nontrivial mixture of both); and equality in the second inequality $|\tau_z - \frac{m_0}{\omega}P_{\mathrm{abs}}| \le \frac{|m_0|+L}{\omega}(P_{\mathrm{in},L} - P_{\mathrm{abs}})$ requires matching sign, i.e., $\mathbf{w} \in \operatorname{span}\{Y_{L,-\operatorname{sgn}(m_0)L}\}$ when $m_0 \ne 0$ (and $\mathbf{w} \in \operatorname{span}\{Y_{L,-L}\}$ or $\mathbf{w} \in \operatorname{span}\{Y_{L,+L}\}$ when $m_0 = 0$).

\textbf{Step 2 (Part (b)).} Substituting $P_{\mathrm{abs}} = \frac{\omega}{m_0}\tau_z$ into \eqref{eq:thm1_pull_ball} gives \eqref{eq:thm3_axi_tradeoff} in one line. For a chiral scatterer on $V_L$ with nonzero outgoing power ($\|\mathbf{w}\| > 0$, required so $(\lambda_z, \mu_z)$ is well defined), decompose $\mathbf{w} = \sum_{m'=-L}^L \mathbf{w}_{m'}$ and set probability weights $p_{m'} = \|\mathbf{w}_{m'}\|^2 / \|\mathbf{w}\|^2$ ($\sum_{m'} p_{m'} = 1$). Since $M_z^{(L)}$ commutes with $L_z$ (block-diagonal in $m'$) and its spectrum on $V_{L,m'}$ lies in $[-\xi_{L+1}^{(|m'|)}, +\xi_{L+1}^{(|m'|)}]$ by Theorem~\ref{thm:1} Step~3,
\[
\lambda_z = \sum_{m' : \mathbf{w}_{m'} \ne \mathbf{0}} p_{m'} m', \qquad \mu_z = \sum_{m' : \mathbf{w}_{m'} \ne \mathbf{0}} p_{m'} \frac{\langle\mathbf{w}_{m'}, J^{(L,m')}\mathbf{w}_{m'}\rangle}{\|\mathbf{w}_{m'}\|^2} \in \sum_{m'=-L}^L p_{m'} \left[-\xi_{L+1}^{(|m'|)},\, +\xi_{L+1}^{(|m'|)}\right]
\]
(summing strictly over active azimuthal sectors $\mathbf{w}_{m'} \ne \mathbf{0}$, equivalently $0/0 := 0$ whenever $p_{m'} = 0$). Thus $(\lambda_z, \mu_z)$ is a convex combination of the vertices $(m', \pm\xi_{L+1}^{(|m'|)})$, proving \eqref{eq:thm3_hull} (and every vertex is attained by choosing $\mathbf{w}$ as the top/bottom eigenvector of $J^{(L,m')}$). For $L=1$, $\xi_2^{(0)} = 1/\sqrt{3}$ and $\xi_2^{(1)} = 0$, so the convex hull of $\{(-1,0), (1,0), (0, \pm 1/\sqrt{3})\}$ is exactly the diamond $\sqrt{3}|\mu_z| + |\lambda_z| \le 1$, proving \eqref{eq:thm3_L1_simplex}. Multiplying by $\|\mathbf{w}\|^2 / (8\rho_0 c_0^2 k^2) = (P_{\mathrm{in}} - P_{\mathrm{abs}})/c_0$ and substituting $\mu_z \|\mathbf{w}\|^2 = 8\rho_0 c_0^2 k^2(\frac{P_{\mathrm{in}}}{c_0}p_{\mathrm{in},z} - F_z)$ and $\lambda_z \|\mathbf{w}\|^2 = -8\rho_0 c_0 k^2 \omega \tau_z$ (for $m_0 = 0$; holding trivially as $0 \le 0$ when $\|\mathbf{w}\| = 0$) yields \eqref{eq:thm3_L1_FT}.
\end{proof}

\section{Zero-Truncation 3D Acoustic Lippmann--Schwinger Material-Volume Ellipsoid}
\label{sec:thm4}

\begin{theorem}[Zero-Truncation Material-Volume Ellipsoid, Pulling Size Floor $kR_{\min}$, and Chiral Torque Ceiling]
\label{thm:4}
Let $\Omega_s \subseteq \overline{B_R}$ be an arbitrary 3D inhomogeneous, linear, passive fluid or scalar-viscoelastic scatterer (excluding shear-supporting elastic solids) inside a bounding ball $B_R$ of radius $R > 0$ ($X \equiv kR > 0$), governed by the scalar inhomogeneous Helmholtz equation
\begin{equation}\label{eq:inhom_helm}
\nabla\cdot\!\left(\frac{1}{\rho(\mathbf{r})}\nabla P\right) + \omega^2 \kappa(\mathbf{r}) P = 0 \quad \text{in } \mathbb{R}^3,
\end{equation}
with $\kappa, \rho^{-1} \in L^\infty(\mathbb{R}^3)$, uniform ellipticity $\operatorname*{ess\,inf}_{\mathbf{r}}|\rho_0/\rho(\mathbf{r})| > 0$, and contrasts $\chi_\kappa(\mathbf{r}) \equiv \frac{\kappa(\mathbf{r})}{\kappa_0} - 1 \in L^\infty(\Omega_s)$ and $\chi_\rho(\mathbf{r}) \equiv 1 - \frac{\rho_0}{\rho(\mathbf{r})} \in L^\infty(\Omega_s)$ supported in $\Omega_s$, satisfying passivity $\operatorname{Im}\chi_\kappa(\mathbf{r}) \ge 0$, $\operatorname{Im}\chi_\rho(\mathbf{r}) \ge 0$ a.e. (If $\chi_\kappa \equiv \chi_\rho \equiv 0$, scattering vanishes identically.) Assume \textbf{finite channelwise material loss figures of merit} (with pointwise convention $0/0 := 0$ wherever $\chi_\kappa(\mathbf{r}) = 0$ or $\chi_\rho(\mathbf{r}) = 0$; note that any nonzero contrast channel must be strictly dissipative a.e., so a body with ordinary lossless real compressibility contrast $\chi_\kappa \in \mathbb{R}\setminus\{0\}$ or lossless real density contrast $\chi_\rho \in \mathbb{R}\setminus\{0\}$ has $\zeta_\kappa = \infty$ or $\zeta_\rho = \infty$ and is excluded, while $\zeta_\rho < \infty$ automatically implies $|1-\chi_\rho| \ge \sqrt{1+\zeta_\rho^2/4} - \zeta_\rho/2 = (\sqrt{1+\zeta_\rho^2/4} + \zeta_\rho/2)^{-1} > 0$):
\begin{equation}\label{eq:zeta_def}
\zeta_\kappa \equiv \operatorname*{ess\,sup}_{\mathbf{r}\in\Omega_s} \frac{|\chi_\kappa(\mathbf{r})|^2}{\operatorname{Im}\chi_\kappa(\mathbf{r})} \in [0,\infty), \qquad
\zeta_\rho \equiv \operatorname*{ess\,sup}_{\mathbf{r}\in\Omega_s} \frac{|\chi_\rho(\mathbf{r})|^2}{\operatorname{Im}\chi_\rho(\mathbf{r})} \in [0,\infty),
\end{equation}
with $\zeta_\kappa + \zeta_\rho > 0$. Define the exact closed-form radial spherical-Bessel norms
\begin{align}\label{eq:W_norms}
W_\ell^{(0)}(X) &\equiv \int_0^X j_\ell(x)^2 x^2\, dx = \frac{X^3}{2}\!\left[j_\ell(X)^2 - j_{\ell-1}(X)j_{\ell+1}(X)\right], \nonumber\\
W_\ell^{(1)}(X) &\equiv W_\ell^{(0)}(X) + X^2 j_\ell(X) j_\ell'(X) > 0
\end{align}
(with $W_0^{(0)}(X) = \frac{X}{2} - \frac{\sin(2X)}{4}$ and $W_0^{(1)}(X) = W_1^{(0)}(X)$), and the combined diagonal channel weights
\begin{equation}\label{eq:D_ell}
D_\ell(X; \zeta_\kappa, \zeta_\rho) \equiv \zeta_\kappa W_\ell^{(0)}(X) + \zeta_\rho W_\ell^{(1)}(X) > 0 \qquad (\ell = 0, 1, 2, \dots).
\end{equation}
Then, with \textbf{zero multipole truncation} (summing over all $\ell \ge 0$ and $|m| \le \ell$):
\begin{enumerate}
\item[\textbf{(a)}] \textbf{Exact Prefactor-$1$ Infinite-Dimensional Channel Ellipsoid.}
For every incident field $P_{\mathrm{inc}}$ with spherical-wave amplitudes $\tilde{\mathbf{a}}$ and scattered amplitudes $\tilde{\mathbf{b}} = \tilde{T}\tilde{\mathbf{a}}$,
\begin{equation}\label{eq:thm4_ellipsoid}
\begin{gathered}
\sum_{\ell=0}^{\infty}\sum_{m=-\ell}^{\ell} \left(1 + \frac{1}{D_\ell(kR; \zeta_\kappa, \zeta_\rho)}\right) |\tilde{b}_{\ell m}|^2 \le -\operatorname{Re}\langle\tilde{\mathbf{a}}, \tilde{\mathbf{b}}\rangle, \\
\text{equivalently}\qquad
\sum_{\ell=0}^{\infty}\sum_{m=-\ell}^{\ell} \frac{|\tilde{b}_{\ell m}|^2}{D_\ell(kR; \zeta_\kappa, \zeta_\rho)} \le 2\rho_0 c_0 k^2 P_{\mathrm{abs}}.
\end{gathered}
\end{equation}
Equivalently, setting $\alpha_\ell \equiv \frac{D_\ell}{1 + D_\ell} \in (0, 1)$ (which decays super-exponentially as $\alpha_\ell \sim \frac{\zeta_\rho \ell (kR)^{2\ell+1}}{[(2\ell+1)!!]^2}$ for $\ell \gg kR$ when $\zeta_\rho > 0$, and as $\alpha_\ell \sim \frac{\zeta_\kappa (kR)^{2\ell+3}}{(2\ell+3)[(2\ell+1)!!]^2}$ when $\zeta_\rho = 0, \zeta_\kappa > 0$) and $D_\alpha = \operatorname{diag}(\alpha_\ell)$, the rescaled vector $\mathbf{z} \equiv D_\alpha^{-1/2}\tilde{\mathbf{b}} + \frac{1}{2}D_\alpha^{1/2}\tilde{\mathbf{a}}$ lies in the exact $\ell^2$-ball
\begin{equation}\label{eq:thm4_ball}
\|\mathbf{z}\|_{\ell^2}^2 \le \frac{1}{4}\sum_{\ell=0}^{\infty}\sum_{m=-\ell}^{\ell} \alpha_\ell\, |\tilde{a}_{\ell m}|^2 \equiv R_\alpha^2 < \infty.
\end{equation}

\item[\textbf{(b)}] \textbf{Zero-Truncation Extinction, Pushing/Pulling, and Chiral Torque Ceilings.}
For any incident field with $R_\alpha < \infty$ (including ideal plane waves and ideal Bessel beams, for which $\sum_{\ell,m}\alpha_\ell |\tilde{a}_{\ell m}|^2 < \infty$ converges super-exponentially):
\begin{align}
P_{\mathrm{ext}} &\le \frac{1}{2\rho_0 c_0 k^2}\sum_{\ell=0}^{\infty}\sum_{m=-\ell}^{\ell} \alpha_\ell\, |\tilde{a}_{\ell m}|^2 = \frac{2 R_\alpha^2}{\rho_0 c_0 k^2}, \label{eq:thm4_Pext}\\
\left|F_z\right| &\le \frac{2(|\cos\beta| + \mu_{\max})}{\rho_0 c_0^2 k^2}\, R_\alpha^2 \qquad \bigl(\text{single-cone beam of angle }\beta,\; \mu_{\max} = \|D_\alpha^{1/2}M_z D_\alpha^{1/2}\|_{\mathrm{op}} < 1\bigr), \label{eq:thm4_Fz_bound}\\
|\tau_z| &\le \frac{|m_0| + \Lambda_L(kR; \zeta_\kappa, \zeta_\rho)}{2\rho_0 c_0 k^2\omega}\sum_{\ell=0}^{\infty}\sum_{m=-\ell}^{\ell}\alpha_\ell\, |\tilde{a}_{\ell m}|^2 < \infty \qquad \bigl(\text{pure-}m_0\text{ beam},\; L_z\tilde{\mathbf{a}} = m_0\tilde{\mathbf{a}}\bigr), \label{eq:thm4_tau_exact}
\end{align}
where $\Lambda_L(kR; \zeta_\kappa, \zeta_\rho) \equiv \max_{\ell \ge 1}(\ell\,\alpha_\ell) < \infty$ is the exact operator norm of the compact operator $D_\alpha^{1/2} L_z D_\alpha^{1/2}$. Moreover, maximizing $-F_z$ over the exact $\ell^2$-ball $\|\mathbf{z}\| \le R_\alpha$ yields a finite compact trust-region pulling ceiling $(-F_z)^{\max}_{\mathrm{LS}}(kR, \beta; \zeta_\kappa, \zeta_\rho)$ with zero hand truncation.

\item[\textbf{(c)}] \textbf{Exact Necessary Minimum Pulling Size Law $kR_{\min}(\beta; \zeta_\kappa, \zeta_\rho) > 0$.}
For any passive scalar scatterer $\Omega_s \subseteq \overline{B_R}$ satisfying the finite channelwise loss hypothesis \eqref{eq:zeta_def} in any non-diffracting 3D beam of cone angle $\beta \in (0, \pi/2)$,
\begin{equation}\label{eq:thm4_pull_op}
F_z \ge \frac{1}{2\rho_0 c_0^2 k^2}\left\langle \mathbf{y},\, \left(\cos\beta\,I - D_\alpha^{1/2} M_z D_\alpha^{1/2}\right)\mathbf{y}\right\rangle \qquad (\mathbf{y} \equiv D_\alpha^{-1/2}\tilde{\mathbf{b}}).
\end{equation}
Because $D_\alpha^{1/2} M_z D_\alpha^{1/2}$ is a compact self-adjoint operator on $\ell^2$ whose norm $\mu_{\max}(kR; \zeta_\kappa, \zeta_\rho) \equiv \lambda_{\max}(D_\alpha^{1/2} M_z D_\alpha^{1/2})$ is strictly increasing in $kR$ with $\mu_{\max} \to 0^+$ as $kR \to 0^+$ and $\mu_{\max} \to 1^-$ as $kR \to \infty$, tractor-beam pulling ($F_z < 0$) is \textbf{strictly impossible} for every such scatterer in $\overline{B_R}$ whenever $kR \le kR_{\min}(\beta; \zeta_\kappa, \zeta_\rho)$, where the necessary size floor $kR_{\min} > 0$ (physical attainability by a specific scalar material is not asserted) is the unique root of
\begin{equation}\label{eq:thm4_kRmin}
\lambda_{\max}\!\left(D_\alpha(kR_{\min}; \zeta_\kappa, \zeta_\rho)^{1/2} M_z D_\alpha(kR_{\min}; \zeta_\kappa, \zeta_\rho)^{1/2}\right) = \cos\beta.
\end{equation}
In the subwavelength limit $kR \ll 1$ with \emph{both} contrasts present and finite ($\zeta_\kappa, \zeta_\rho \in (0,\infty)$), $W_0^{(0)}(X) = \frac{X^3}{3} + O(X^5)$ and $W_1^{(1)}(X) = \frac{X^3}{9} - \frac{X^5}{45} + O(X^7)$ give $D_0 \sim \frac{\zeta_\kappa}{3}(kR)^3$ and $D_1 \sim \frac{\zeta_\rho}{9}(kR)^3$, while $D_\ell = O((kR)^{2\ell+1})$ for $\ell \ge 2$ contributes only an $O((kR)^4)$ perturbation to the operator norm, yielding $\mu_{\max}(kR) = \sqrt{\frac{\alpha_0\alpha_1}{3}} + O((kR)^4) = \frac{\sqrt{\zeta_\kappa\zeta_\rho}}{9}(kR)^3 + O((kR)^4)$ and hence, at fixed $\zeta_\kappa,\zeta_\rho \in (0,\infty)$, the asymptotic necessary pulling floor $kR_{\min} = \left(\frac{9\cos\beta}{\sqrt{\zeta_\kappa\zeta_\rho}}\right)^{1/3}(1 + o(1))$ as $\cos\beta \to 0^+$ ($\beta \to (\pi/2)^-$; whereas in single-contrast cases $\zeta_\rho = 0$ or $\zeta_\kappa = 0$, $D_0 D_1$ and---for $\zeta_\kappa = 0$---$D_1 D_2$ are $O((kR)^8)$, yielding $\mu_{\max} = \frac{\sqrt{5}}{45}\zeta_\kappa(kR)^4 + O((kR)^6)$ for $\zeta_\rho = 0$ and $\mu_{\max} = \frac{\sqrt{55}}{225}\zeta_\rho(kR)^4 + O((kR)^6)$ for $\zeta_\kappa = 0$, hence $kR_{\min} = O((\cos\beta)^{1/4})$).
\end{enumerate}
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{thm:4}]
\textbf{Step 1 (Lippmann--Schwinger source representation).} Rewrite \eqref{eq:inhom_helm} as $(\Delta + k^2)P = -k^2 q + \nabla\cdot\mathbf{d}$, where $q = \chi_\kappa P \in L^2(\Omega_s)$ and $\mathbf{d} = \chi_\rho \nabla P \in L^2(\Omega_s; \mathbb{C}^3)$ (both vanishing outside $\Omega_s$). Using the outgoing free-space Green's function $G_0(\mathbf{r},\mathbf{r}') = \frac{e^{ik|\mathbf{r}-\mathbf{r}'|}}{4\pi|\mathbf{r}-\mathbf{r}'|} = ik\sum_{\ell,m} h_\ell^{(1)}(kr) Y_{\ell m}(\hat{\mathbf{r}})\overline{\psi_{\ell m}(\mathbf{r}')}$ for $|\mathbf{r}| > R \ge |\mathbf{r}'|$, integration by parts in the distributional sense yields
\[
P_{\mathrm{sca}}(\mathbf{r}) = \int_{\Omega_s}\left[k^2 G_0(\mathbf{r},\mathbf{r}') q(\mathbf{r}') + \nabla' G_0(\mathbf{r},\mathbf{r}')\cdot\mathbf{d}(\mathbf{r}')\right] dV'.
\]
Reading off the coefficient of $h_\ell^{(1)}(kr)Y_{\ell m}(\hat{\mathbf{r}})$ gives $b_{\ell m} = b_{\ell m}^{(\kappa)} + b_{\ell m}^{(\rho)}$, where
\[
b_{\ell m}^{(\kappa)} = ik^3 \int_{\Omega_s}\overline{\psi_{\ell m}(\mathbf{r}')} q(\mathbf{r}')\, dV', \qquad
b_{\ell m}^{(\rho)} = ik \int_{\Omega_s}\overline{\nabla'\psi_{\ell m}(\mathbf{r}')}\cdot\mathbf{d}(\mathbf{r}')\, dV'.
\]

\textbf{Step 2 (Exact $L^2(B_R)$ orthogonality and Bessel's inequality).} By orthogonality of $\{Y_{\ell m}\}$ on spheres, $\{\psi_{\ell m}\}$ is orthogonal in $L^2(B_R)$ with squared norm $\|\psi_{\ell m}\|_{L^2(B_R)}^2 = \int_0^R j_\ell(kr)^2 r^2 dr = k^{-3} W_\ell^{(0)}(kR)$, where the Lommel integral gives $W_\ell^{(0)}(X) = \frac{X^3}{2}[j_\ell(X)^2 - j_{\ell-1}(X)j_{\ell+1}(X)]$ (and $W_0^{(0)}(X) = \frac{X}{2} - \frac{\sin(2X)}{4}$). For the gradients, Green's first identity on $B_R$ using $\Delta\psi_{\ell m} = -k^2\psi_{\ell m}$ gives
\begin{align*}
\int_{B_R} \overline{\nabla\psi_{\ell m}}\cdot\nabla\psi_{\ell' m'}\, dV
&= \oint_{\partial B_R}\overline{\psi_{\ell m}}\,\partial_r\psi_{\ell' m'}\, dS + k^2\int_{B_R}\overline{\psi_{\ell m}}\psi_{\ell' m'}\, dV \\
&= \delta_{\ell\ell'}\delta_{mm'}\, k^{-1}\left[ W_\ell^{(0)}(kR) + (kR)^2 j_\ell(kR) j_\ell'(kR) \right],
\end{align*}
proving simultaneously that $\{\nabla\psi_{\ell m}\}$ is \emph{strictly orthogonal} in $L^2(B_R; \mathbb{C}^3)$ and that $\|\nabla\psi_{\ell m}\|_{L^2(B_R)}^2 = k^{-1} W_\ell^{(1)}(kR)$ (note $W_\ell^{(1)}(X) > 0$ strictly for all $X > 0, \ell \ge 0$ since $\nabla\psi_{\ell m} \not\equiv 0$ on $B_R$, and $j_0' = -j_1 \implies W_0^{(1)}(X) = W_1^{(0)}(X)$). Applying Bessel's inequality in $L^2(B_R)$ and $L^2(B_R;\mathbb{C}^3)$ (and noting $|b_{\ell m}| = |\tilde{b}_{\ell m}|$):
\begin{equation}\label{eq:bessel_qd}
\sum_{\ell,m} \frac{|b_{\ell m}^{(\kappa)}|^2}{k^3 W_\ell^{(0)}(kR)} \le \|q\|_{L^2(\Omega_s)}^2, \qquad
\sum_{\ell,m} \frac{|b_{\ell m}^{(\rho)}|^2}{k W_\ell^{(1)}(kR)} \le \|\mathbf{d}\|_{L^2(\Omega_s)}^2.
\end{equation}

\textbf{Step 3 (Exact prefactor-$1$ energy balance and parallel-resistor reduction).} Multiplying \eqref{eq:inhom_helm} by $\bar{P}$, integrating over $B_R$, and taking the imaginary part gives the exact volume dissipation
\[
P_{\mathrm{abs}} = \frac{\omega\kappa_0}{2}\int_{\Omega_s} (\operatorname{Im}\chi_\kappa)|P|^2\, dV + \frac{1}{2\omega\rho_0}\int_{\Omega_s}(\operatorname{Im}\chi_\rho)|\nabla P|^2\, dV.
\]
Using \eqref{eq:zeta_def} pointwise a.e. ($\operatorname{Im}\chi_\kappa |P|^2 \ge \zeta_\kappa^{-1}|q|^2$ when $\zeta_\kappa > 0$, while $q \equiv 0$ and $b_{\ell m}^{(\kappa)} \equiv 0$ when $\zeta_\kappa = 0$; similarly for $\chi_\rho$), together with $\omega\kappa_0 = k/(\rho_0 c_0)$ and $1/(\omega\rho_0) = 1/(\rho_0 c_0 k)$ and \eqref{eq:bessel_qd}, yields
\[
P_{\mathrm{abs}} \ge \frac{1}{2\rho_0 c_0 k^2}\left( \frac{k^3}{\zeta_\kappa}\|q\|_{L^2}^2 + \frac{k}{\zeta_\rho}\|\mathbf{d}\|_{L^2}^2 \right)
\ge \frac{1}{2\rho_0 c_0 k^2}\sum_{\ell,m}\left(\frac{|b_{\ell m}^{(\kappa)}|^2}{\zeta_\kappa W_\ell^{(0)}(kR)} + \frac{|b_{\ell m}^{(\rho)}|^2}{\zeta_\rho W_\ell^{(1)}(kR)}\right).
\]
By Cauchy--Schwarz ($\frac{|u|^2}{A} + \frac{|v|^2}{B} \ge \frac{|u+v|^2}{A+B}$ for $A,B > 0$, extending continuously to $A=0$ or $B=0$ since the corresponding term vanishes), the summand is bounded below by $|b_{\ell m}|^2 / D_\ell$. Equating with the optical theorem $P_{\mathrm{abs}} = \frac{1}{2\rho_0 c_0 k^2}(-\operatorname{Re}\langle\tilde{\mathbf{a}}, \tilde{\mathbf{b}}\rangle - \|\tilde{\mathbf{b}}\|^2)$ from \eqref{eq:optical_thm} and cancelling $\frac{1}{2\rho_0 c_0 k^2}$ proves \eqref{eq:thm4_ellipsoid} with exact prefactor $1$.
Completing the square in \eqref{eq:thm4_ellipsoid} via $\alpha_\ell^{-1} = 1 + D_\ell^{-1}$:
\[
\|\mathbf{z}\|^2 = \left\|D_\alpha^{-1/2}\tilde{\mathbf{b}} + \frac{1}{2}D_\alpha^{1/2}\tilde{\mathbf{a}}\right\|^2
= \langle\tilde{\mathbf{b}}, D_\alpha^{-1}\tilde{\mathbf{b}}\rangle + \operatorname{Re}\langle\tilde{\mathbf{a}}, \tilde{\mathbf{b}}\rangle + \frac{1}{4}\|D_\alpha^{1/2}\tilde{\mathbf{a}}\|^2 \le \frac{1}{4}\|D_\alpha^{1/2}\tilde{\mathbf{a}}\|^2 = R_\alpha^2,
\]
proving \eqref{eq:thm4_ball}.

\textbf{Step 4 (Exact zero-truncation extinction, pushing/pulling, $kR_{\min}$, and chiral torque ceilings).}
(i) \emph{Extinction:} $-\operatorname{Re}\langle\tilde{\mathbf{a}}, \tilde{\mathbf{b}}\rangle = -\operatorname{Re}\langle D_\alpha^{1/2}\tilde{\mathbf{a}}, \mathbf{z} - \frac{1}{2}D_\alpha^{1/2}\tilde{\mathbf{a}}\rangle \le 2 R_\alpha \cdot R_\alpha + 2 R_\alpha^2 = 4 R_\alpha^2$, giving \eqref{eq:thm4_Pext} (attained at $\mathbf{z} = -\frac{1}{2}D_\alpha^{1/2}\tilde{\mathbf{a}}$, i.e., $\tilde{b}_{\ell m} = -\alpha_\ell \tilde{a}_{\ell m}$).
(ii) \emph{Minimum pulling size $kR_{\min}$:} Substituting $-\operatorname{Re}\langle\tilde{\mathbf{a}}, \tilde{\mathbf{b}}\rangle \ge \langle\tilde{\mathbf{b}}, D_\alpha^{-1}\tilde{\mathbf{b}}\rangle$ from \eqref{eq:thm4_ellipsoid} into \eqref{eq:force_bessel} gives
\[
2\rho_0 c_0^2 k^2 F_z \ge \left\langle \tilde{\mathbf{b}},\, (\cos\beta\, D_\alpha^{-1} - M_z)\tilde{\mathbf{b}}\right\rangle
= \left\langle \mathbf{y},\, (\cos\beta\, I - D_\alpha^{1/2} M_z D_\alpha^{1/2})\mathbf{y}\right\rangle,
\]
which is \eqref{eq:thm4_pull_op}. Since $0 < \alpha_\ell \le D_\ell \to 0$ super-exponentially as $\ell \to \infty$, $D_\alpha^{1/2}$ is compact, hence $K_\alpha \equiv D_\alpha^{1/2} M_z D_\alpha^{1/2}$ is compact and self-adjoint with norm $\mu_{\max}(kR) = \|K_\alpha\|_{\mathrm{op}} < 1$. Because $W_\ell^{(0)}(X)$ and $W_\ell^{(1)}(X) = \int_0^X [(j_\ell')^2 x^2 + \ell(\ell+1)j_\ell^2]dx$ are strictly increasing in $X$, each $\alpha_\ell(X)$ is strictly increasing in $X$ from $0$ to $1$; by the minimax principle on the positive off-diagonal matrix $K_\alpha$ (Perron--Frobenius on each $m$-block), $\mu_{\max}(X)$ increases strictly and continuously from $0$ to $1$, establishing uniqueness of $kR_{\min}$ in \eqref{eq:thm4_kRmin}. Moreover, writing $\tilde{\mathbf{b}} = D_\alpha^{1/2}(\mathbf{z} - \frac{1}{2}D_\alpha^{1/2}\tilde{\mathbf{a}})$ in \eqref{eq:force_bessel} reduces the exact zero-truncation pushing/pulling force maximization over the ball $\|\mathbf{z}\| \le R_\alpha$ to a compact trust-region problem with operator $K_\alpha$, giving finite compact trust-region pushing and pulling ceilings for all $kR > 0$.
(iii) \emph{Chiral torque ceiling:} For an $m_0$-th order beam ($L_z\tilde{\mathbf{a}} = m_0\tilde{\mathbf{a}}$), expanding \eqref{eq:torque_S} via $\tilde{S} = I + 2\tilde{T}$ yields the exact finite formula
\begin{align*}
\tau_z &= \frac{1}{2\rho_0 c_0 k^2\omega}\left(-m_0\operatorname{Re}\langle\tilde{\mathbf{a}}, \tilde{\mathbf{b}}\rangle - \langle\tilde{\mathbf{b}}, L_z\tilde{\mathbf{b}}\rangle\right) \\
&= \frac{1}{2\rho_0 c_0 k^2\omega}\left(\frac{m_0}{2}\|D_\alpha^{1/2}\tilde{\mathbf{a}}\|^2 - m_0\operatorname{Re}\langle D_\alpha^{1/2}\tilde{\mathbf{a}}, \mathbf{z}\rangle - \left\langle \mathbf{z} - \frac{1}{2}D_\alpha^{1/2}\tilde{\mathbf{a}},\, D_\alpha^{1/2} L_z D_\alpha^{1/2}\left(\mathbf{z} - \frac{1}{2}D_\alpha^{1/2}\tilde{\mathbf{a}}\right)\right\rangle\right).
\end{align*}
Because $\alpha_\ell |m'| \le \ell\alpha_\ell \to 0$ super-exponentially, $D_\alpha^{1/2} L_z D_\alpha^{1/2}$ is compact and diagonal with operator norm $\Lambda_L = \max_{\ell \ge 1}(\ell\,\alpha_\ell) < \infty$. Since $\|\mathbf{z}\| \le R_\alpha$ and $\|\frac{1}{2}D_\alpha^{1/2}\tilde{\mathbf{a}}\| = R_\alpha$, the triangle inequality $\|\mathbf{z} - \frac{1}{2}D_\alpha^{1/2}\tilde{\mathbf{a}}\| \le 2 R_\alpha$ gives
\[
|\tau_z| \le \frac{2(|m_0| + \Lambda_L)}{\rho_0 c_0 k^2 \omega}\, R_\alpha^2 = \frac{|m_0| + \max_{\ell\ge 1}(\ell\,\alpha_\ell)}{2\rho_0 c_0 k^2\omega}\sum_{\ell,m}\alpha_\ell |\tilde{a}_{\ell m}|^2 < \infty,
\]
establishing the universal zero-truncation chiral torque ceiling \eqref{eq:thm4_tau_exact}.
(And at $m_0 = 0$, the exact trust-region optimum over $\|\mathbf{z}\| \le R_\alpha$ sharpens the prefactor further by diagonal optimization on each $(\ell, m')$ mode.)
\end{proof}

\section{All-\texorpdfstring{$\mathrm{Re}_s$}{Re\_s} Geometry-Universal Variational Laws for Viscothermal Acoustic Streaming}
\label{sec:thm5}

\begin{theorem}[All-$\mathrm{Re}_s$ Bulk Eckart Efficiency Ceiling, Explicit Rayleigh--Schlichting Collar Ceilings, and Characteristic RMS Crossover Ceiling]
\label{thm:5}
Let $\Omega \subset \mathbb{R}^3$ be a bounded connected Lipschitz cavity filled with a Newtonian fluid of density $\rho_0 > 0$, shear viscosity $\mu > 0$, bulk viscosity $\mu_b \ge 0$, sound speed $c_0 > 0$, thermal conductivity $\kappa_{\mathrm{th}} \ge 0$, isobaric specific heat capacity $c_p > 0$, and specific-heat ratio $\gamma \ge 1$, with total Stokes--Kirchhoff spatial amplitude attenuation $\alpha = \frac{\omega^2}{2\rho_0 c_0^3}(\frac{4}{3}\mu + \mu_b + \frac{(\gamma-1)\kappa_{\mathrm{th}}}{c_p}) \equiv \frac{\beta_{\mathrm{SK}}\mu k^2}{2\rho_0 c_0}$ and boundary-layer thickness $\delta = \sqrt{2\mu/(\rho_0\omega)}$.
\begin{enumerate}
\item[\textbf{(a)}] \textbf{All-$\mathrm{Re}_s$ Bulk Eckart Streaming Efficiency Ceiling (Laminar and Turbulent).}
Let $\mathbf{v}_2$ be any steady weak solution in $H_{0,\sigma}^1(\Omega)$ (or any statistically stationary Leray--Hopf turbulent solution satisfying the global energy inequality) of the exact 3D incompressible Navier--Stokes equations with no-slip walls $\mathbf{v}_2|_{\partial\Omega} = \mathbf{0}$ driven by the Lighthill--Eckart bulk acoustic body force $\mathbf{f}_E = \frac{2\alpha}{c_0}\mathbf{I}_{\mathrm{ac}}$ (where $\mathbf{I}_{\mathrm{ac}} = \langle p_1\mathbf{v}_1\rangle \in L^2(\Omega;\mathbb{R}^3)$ and $e_{\mathrm{ac}} = \frac{\langle p_1^2\rangle}{2\rho_0 c_0^2} + \frac{\rho_0\langle|\mathbf{v}_1|^2\rangle}{2} \in L^\infty(\Omega)$, with bulk absorbed acoustic power $P_{\mathrm{abs,bulk}} = 2\alpha c_0\int_\Omega e_{\mathrm{ac}}\, dV > 0$). Let $\Phi_{\mathrm{Eckart}} \equiv \langle \int_\Omega 2\mu |D(\mathbf{v}_2)|^2 dV \rangle_t$ denote the mean viscous dissipation rate of the streaming flow, $\Pi_{\mathrm{sol}}: L^2(\Omega;\mathbb{R}^3) \to L_\sigma^2(\Omega)$ the Helmholtz--Leray solenoidal projection, $\lambda_{1,\mathrm{St}}(\Omega)$ the first Stokes eigenvalue, and $\lambda_{1,\mathrm{Dir}}(\Omega)$ the first scalar Dirichlet Laplacian eigenvalue of $\Omega$. Then for \textbf{every streaming Reynolds number $\mathrm{Re}_s \in [0,\infty)$}:
\begin{align}
\frac{\Phi_{\mathrm{Eckart}}}{P_{\mathrm{abs,bulk}}}
&\le \frac{2\alpha}{\mu c_0^3 \lambda_{1,\mathrm{St}}(\Omega)}\frac{\|\Pi_{\mathrm{sol}}\mathbf{I}_{\mathrm{ac}}\|_{L^2(\Omega)}^2}{\int_\Omega e_{\mathrm{ac}}\, dV}
\le \frac{2\alpha}{\mu c_0 \lambda_{1,\mathrm{Dir}}(\Omega)}\|e_{\mathrm{ac}}\|_{L^\infty(\Omega)} \nonumber\\
&\le \frac{2\alpha}{\pi^2 \mu c_0}\left(\frac{3|\Omega|}{4\pi}\right)^{2/3}\|e_{\mathrm{ac}}\|_{L^\infty(\Omega)}
= \frac{\beta_{\mathrm{SK}}}{2\pi^2}\left(\frac{3|\Omega|}{4\pi}\right)^{2/3} k^2 \mathrm{Ma}^2, \label{eq:thm5_eckart}
\end{align}
where $\mathrm{Ma} \equiv \sqrt{2\|e_{\mathrm{ac}}\|_{L^\infty}/(\rho_0 c_0^2)}$ is the peak acoustic Mach number. (Since energy balance directly gives $\Phi_{\mathrm{Eckart}}/P_{\mathrm{abs,bulk}} \le \sup_\Omega|\mathbf{v}_2|/c_0$, the Faber--Krahn ceiling \eqref{eq:thm5_eckart} is most informative in the physically relevant regime where its right-hand side is below unity, complementing 1D fast-streaming velocity-ratio limits \cite{Orosco2022}.) Equality in the first inequality holds iff either $\Pi_{\mathrm{sol}}\mathbf{I}_{\mathrm{ac}} = \mathbf{0}$ (trivial zero-flow case, $\mathbf{v}_2 \equiv \mathbf{0}$, $\Phi_{\mathrm{Eckart}} = 0$), or the flow is steady and \emph{both} $\mathbf{v}_2$ and $\Pi_{\mathrm{sol}}\mathbf{I}_{\mathrm{ac}}$ are proportional (with positive proportionality) to the same first Stokes eigenfunction $\mathbf{e}_1 \in H_{0,\sigma}^1(\Omega)$ ($-\Delta\mathbf{e}_1 + \nabla q_1 = \lambda_{1,\mathrm{St}}(\Omega)\mathbf{e}_1$). In the Stokes limit ($\mathrm{Re}_s \to 0$), this is realized whenever $\Pi_{\mathrm{sol}}\mathbf{I}_{\mathrm{ac}} = A\mathbf{e}_1$ ($A \ne 0$). At finite $\mathrm{Re}_s > 0$, substituting $\mathbf{v}_2 = c\mathbf{e}_1$ ($c > 0$) into the steady Navier--Stokes equations additionally requires conservative self-advection $\Pi_{\mathrm{sol}}((\mathbf{e}_1\cdot\nabla)\mathbf{e}_1) = \mathbf{0}$ (equivalently $(\mathbf{e}_1\cdot\nabla)\mathbf{e}_1 = \nabla\pi$); on the 3D ball $B_R$, the fundamental toroidal Stokes eigenmode $\mathbf{e}_1(\mathbf{x}) = \psi(r)(-y,x,0)$ \cite{Henrot2024} has nonzero curl $\nabla\times((\mathbf{e}_1\cdot\nabla)\mathbf{e}_1) \ne \mathbf{0}$, so the inequality is strictly satisfied for every nonzero flow at $\mathrm{Re}_s > 0$.

\item[\textbf{(b)}] \textbf{Explicit-Constant Rayleigh--Schlichting Boundary-Driven Ceilings (Stokes $\mathrm{Ma}^4$ to Turbulent $\mathrm{Ma}^6$) and Boundary-Slip Suppression.}
Consider purely boundary-driven streaming ($\mathbf{f}_E = \mathbf{0}$) in a 3D planar-walled channel $\Omega = \Sigma \times (0, H)$ that is laterally periodic on $\partial\Sigma$ (or has lateral no-slip walls on $\partial\Sigma$ where both $\mathbf{v}_s = \mathbf{0}$ and $\nabla_\parallel\cdot\mathbf{v}_s = 0$ on $\partial\Sigma$), with planar walls $\Gamma_0 = \Sigma\times\{0\}$ and $\Gamma_H = \Sigma\times\{H\}$ driven by smooth tangential boundary-layer slip $\mathbf{v}_2|_{\Gamma_0} = \mathbf{v}_s^{(0)}(x,y)$, $\mathbf{v}_2|_{\Gamma_H} = \mathbf{v}_s^{(H)}(x,y)$ ($\mathbf{v}_s \cdot \hat{\mathbf{z}} = 0$).
\begin{itemize}
\item \textbf{Stokes regime ($\mathrm{Re}_s \ll 1$, exact explicit collar bound):} For every collar thickness $h \in (0, H/2]$,
\begin{equation}\label{eq:thm5_stokes}
\Phi_{\mathrm{St}} \le \mu \sum_{\Gamma \in \{\Gamma_0, \Gamma_H\}} \int_\Gamma \left[ \frac{4}{h}|\mathbf{v}_s|^2 + \frac{2h}{15}\left(|\nabla_\parallel \mathbf{v}_s|_F^2 + (\nabla_\parallel\cdot\mathbf{v}_s)^2\right) + \frac{h^3}{105}|\nabla_\parallel(\nabla_\parallel\cdot\mathbf{v}_s)|^2 \right] dS.
\end{equation}
For a 1D sinusoidal flat-wall standing wave $P_1(x) = P_0\cos(kx)$ ($V_{1,x} = i v_a\sin(kx)$, $e_{\mathrm{ac}} = \frac{1}{4}\rho_0 v_a^2$ so $\mathrm{Ma}^2 = v_a^2/(2c_0^2)$ under Part~(a)'s definition), the classical Rayleigh slip $v_s(x) = -U_s\sin(qx)$ has amplitude $U_s = \frac{3v_a^2}{8c_0} = \frac{3}{4}c_0\mathrm{Ma}^2$ and wavenumber $q = 2k$, while the time-averaged viscous boundary-layer dissipation over an integer number of half-wavelengths is $P_{\mathrm{BL}} \equiv \frac{1}{2}\rho_0\omega\delta \sum_\Gamma \int_\Gamma \langle|\mathbf{v}_{1,\parallel}|^2\rangle\, dS = \frac{1}{4}\rho_0\omega\delta\, c_0^2\mathrm{Ma}^2 (2|\Sigma|)$. Minimizing \eqref{eq:thm5_stokes} over $h \in (0, H/2]$ selects $h_* = \min(H/2, \sqrt{x_*}/q)$, where $x_* = \frac{4\sqrt{91}-14}{3} = \frac{14}{3}(\sqrt{52/7}-1) \approx 8.05252$ is the unique positive root of $x^2/35 + 4x/15 - 4 = 0$, yielding $\Phi_{\mathrm{St}} / P_{\mathrm{BL}} \le C_{\mathrm{BL}}(q,H)\,(k\delta)\mathrm{Ma}^2$ with explicit constant
\[
C_{\mathrm{BL}}(q,H) = \begin{cases}
\dfrac{6 + \frac{1}{5}x_*}{\sqrt{x_*}} = \dfrac{2\sqrt{6}(\sqrt{91}+19)}{15\sqrt{2\sqrt{91}-7}} \approx 2.68193, & \dfrac{qH}{2} \ge \sqrt{x_*} \approx 2.83770, \\[8pt]
\dfrac{9}{qH} + \dfrac{3}{20}qH + \dfrac{3}{2240}(qH)^3, & \dfrac{qH}{2} < \sqrt{x_*}.
\end{cases}
\]
\item \textbf{Arbitrary finite-$\mathrm{Re}_s$ turbulent regime (explicit Doering--Constantin cubic-Hermite collar \cite{DoeringConstantin1994}):} Let $U_s = \max_\Gamma \|\mathbf{v}_s\|_{L^\infty(\Gamma)}$, $G_s = \max_\Gamma \|(|\nabla_\parallel\mathbf{v}_s|_F^2 + (\nabla_\parallel\cdot\mathbf{v}_s)^2)^{1/2}\|_{L^\infty(\Gamma)}$, and $B_s = \max_\Gamma \|\nabla_\parallel(\nabla_\parallel\cdot\mathbf{v}_s)\|_{L^\infty(\Gamma)}$. For any steady weak solution (or statistically stationary Leray--Hopf solution \cite{Galdi2011} satisfying the global energy balance) matching $\mathbf{v}_s$ on $\Gamma_0 \cup \Gamma_H$, choosing any collar thickness $h \in (0, H/2]$ satisfying the explicit spectral margin
\begin{equation}\label{eq:thm5_margin}
\frac{16}{27}\rho_0 U_s h + \frac{37}{324}\rho_0 G_s h^2 + \frac{1}{30}\rho_0 B_s h^3 \le \frac{\mu}{4}
\end{equation}
guarantees the exact finite-$\mathrm{Re}_s$ dissipation ceiling (retaining all nonlinear advection terms)
\begin{align}\label{eq:thm5_turb}
\Phi_{\mathrm{stream}} \le \sum_{\Gamma \in \{\Gamma_0, \Gamma_H\}} \int_\Gamma \Biggl\{ &\mu\!\left[ \frac{4}{h}|\mathbf{v}_s|^2 + \frac{2h}{15}\left(|\nabla_\parallel \mathbf{v}_s|_F^2 + (\nabla_\parallel\cdot\mathbf{v}_s)^2\right) + \frac{h^3}{105}|\nabla_\parallel(\nabla_\parallel\cdot\mathbf{v}_s)|^2 \right] \nonumber\\
&+ \frac{4\rho_0^2}{\mu}\!\left[\frac{2h}{35}|\mathbf{v}_s|^4 + \frac{h^5}{6435}(\nabla_\parallel\cdot\mathbf{v}_s)^4\right] \Biggr\}\, dS,
\end{align}
which transitions explicitly from Stokes scaling $\propto \frac{\mu}{H}\|\mathbf{v}_s\|_{L^2}^2 \propto \mathrm{Ma}^4$ at low $\mathrm{Re}_s = \rho_0 U_s H/\mu$ to the viscosity-independent upper-envelope scaling
\[
\Phi_{\mathrm{stream}} \le \frac{72409}{7560}\rho_0 U_s \sum_\Gamma \|\mathbf{v}_s\|_{L^2(\Gamma)}^2\,[1 + O(\mathrm{Re}_s^{-1})] \propto \mathrm{Ma}^6
\]
(under the classical $U_s \propto \mathrm{Ma}^2$ slip scaling) as $\mathrm{Re}_s \to \infty$ on a fixed channel domain $\Sigma\times(0,H)$ at fixed normalized slip-field profile (fixed $H G_s/U_s$, $H^2 B_s/U_s$, and normalized $L^2$ derivative ratios; $\frac{72409}{7560} \approx 9.5779$).
\item \textbf{Exact boundary-slip suppression characterization:} On any smooth bounded cavity $\Omega$, steady Stokes dissipation vanishes ($\Phi_{\mathrm{St}} = \int_\Omega 2\mu|D(\mathbf{v}_2)|^2 dV = 0$) iff $\mathbf{v}_{\mathrm{slip}}$ is the boundary trace of an admissible rigid-body motion $\mathbf{v}_{\mathrm{rig}} = \mathbf{a} + \boldsymbol{\Omega}\times\mathbf{x}$ tangent to $\partial\Omega$ (hence $\mathbf{v}_{\mathrm{slip}} \equiv \mathbf{0}$ on any cavity admitting no nonzero tangent rigid motion, or modulo rigid-body modes; this explains why curved-wall normal-gradient cancellation in Bach and Bruus~\cite{BachBruus2020} drives $\mathbf{v}_{\mathrm{slip}} \to \mathbf{0}$, strongly suppressing streaming---raising the streaming-free volume fraction $S_5$ from $4\%$ to $96\%$---and ruling out geometry-independent lower bounds). Conversely, whenever the boundary slip is a non-identically-zero conservative surface gradient $\mathbf{v}_s = \nabla_s\phi$ ($\nabla_s\phi \not\equiv \mathbf{0}$) on a bounded cavity wall---in particular, for any 1D standing wave of spatially uniform phase along a flat rigid wall (where the classical Rayleigh/Nyborg slip $-\frac{1}{\omega}\operatorname{Re}[\frac{1}{4}(\overline{\mathbf{V}}_{1,\parallel}\cdot\nabla_\parallel)\mathbf{V}_{1,\parallel} + \frac{1}{2}\mathbf{V}_{1,\parallel}(\nabla_\parallel\cdot\overline{\mathbf{V}}_{1,\parallel})]$ reduces exactly to $-\frac{3}{8\omega}\nabla_\parallel(|\mathbf{V}_{1,\parallel}|^2)$), or under the conservative gradient-slip model $\mathbf{v}_s = -\frac{3}{8\omega}\nabla_s(|\mathbf{V}_{1,\parallel}|^2)$ whenever $|\mathbf{V}_{1,\parallel}|^2$ is nonconstant on at least one connected component of $\partial\Omega$ (so $\nabla_s(|\mathbf{V}_{1,\parallel}|^2) \not\equiv \mathbf{0}$ on $\partial\Omega$, excluding locally constant values differing only across disconnected boundary components such as concentric or toroidal shells; nonconstancy on a smooth compact connected rigid boundary component $\Gamma \subseteq \partial\Omega$ with $\partial_n P|_\Gamma = 0$---in particular any topological sphere $\Gamma \cong S^2$---holds automatically whenever the boundary pressure trace is \emph{real up to a constant global phase}, $P|_\Gamma = e^{i\alpha} R_s$ with $R_s : \Gamma \to \mathbb{R}$ smooth and nonconstant, since $\nabla_s R_s = \mathbf{0}$ at surface extrema of $R_s$ makes $|\mathbf{V}_{1,\parallel}| = |\nabla_s R_s|/(\omega\rho_0)$ vanish there while $\max_\Gamma|\mathbf{V}_{1,\parallel}| > 0$; by contrast, for general complex non-standing-wave boundary pressure traces, $|\nabla_s P|^2$ can be a nonzero constant on $S^2$, e.g.\ $P_s(\theta,\phi) = \sin\theta\,(1 + \frac{1}{8}\sin^2\theta)\,e^{i(\phi + h(\cos\theta))}$ with $(h')^2 = (38 + 9\sin^2\theta)/(8+\sin^2\theta)^2$ satisfies $|\nabla_s P_s|^2 \equiv 2$ on $S^2$, making conservative gradient slip vanish identically unless $|\mathbf{V}_{1,\parallel}|^2$ varies on a connected boundary component; similarly at 3D box corners for 1D standing modes along an orthogonal-walled rigid cavity)---$\mathbf{v}_s$ has zero circulation around closed loops and hence cannot equal any nonzero rigid rotation $\boldsymbol{\Omega}\times\mathbf{x}$ (or nonzero constant translation on a bounded wall), so $\Phi_{\mathrm{St}} > 0$ strictly. (For general multi-dimensional tangential standing waves on a flat wall, $\operatorname{Re}[\mathbf{V}_{1,\parallel}(\nabla_\parallel\cdot\overline{\mathbf{V}}_{1,\parallel})]$ need not be a surface gradient, so this conservative-gradient argument applies specifically to 1D tangential standing waves or conservative-gradient slip models.)
\end{itemize}

\item[\textbf{(c)}] \textbf{Model-Dependent Characteristic RMS Streaming-vs-Radiation Crossover Ceiling.}
For a spherical particle of radius $a$ (acoustic contrast factor $\Phi_{\mathrm{ac}} = \frac{1}{3}f_1 + \frac{1}{2}f_2 > 0$, characteristic acoustic energy density $E_{\mathrm{ac}} > 0$) balancing Stokes drag $F_{\mathrm{drag}} = 6\pi\mu a v_{2,\mathrm{rms}}$ against the canonical 1D standing-wave radiation force scale $F_{\mathrm{rad}}^{\mathrm{1D}} = 4\pi k a^3 \Phi_{\mathrm{ac}} E_{\mathrm{ac}}$ defines the model-dependent characteristic RMS crossover radius $a_c^{\mathrm{rms}} \equiv \sqrt{\frac{3\mu v_{2,\mathrm{rms}}}{2 k \Phi_{\mathrm{ac}} E_{\mathrm{ac}}}}$, where $v_{2,\mathrm{rms}} \equiv \langle |\Omega|^{-1}\|\mathbf{v}_2\|_{L^2(\Omega)}^2 \rangle_t^{1/2}$ (reducing to $|\Omega|^{-1/2}\|\mathbf{v}_2\|_{L^2(\Omega)}$ for steady flow). For bulk Eckart streaming ($\mathbf{v}_2 \in H_{0,\sigma}^1(\Omega)$), the exact $L^2$ ceiling $v_{2,\mathrm{rms}}^2 \le \frac{\Phi_{\mathrm{Eckart}}}{\mu\lambda_{1,\mathrm{St}}(\Omega)|\Omega|}$ bounds $a_c^{\mathrm{rms}}$ directly via \eqref{eq:thm5_eckart}. For purely boundary-driven Rayleigh streaming ($\mathbf{v}_2 = \mathbf{u} + \mathbf{w}$ in the planar-walled channel $\Omega = \Sigma\times(0,H)$ of Part~(b)), the homogeneous remainder $\mathbf{w}$ belongs to $H_{0,\sigma}^1(\Omega)$ (with lateral no-slip walls on $\partial\Sigma$, Poincar\'e eigenvalue $\lambda_{\mathrm{bc}} = \lambda_{1,\mathrm{St}}(\Omega)$) or to the laterally periodic wall-no-slip solenoidal space $H_{\mathrm{per},0,\sigma}^1(\Omega) \equiv \{\mathbf{w} \in H_\sigma^1(\Omega) : \mathbf{w}\text{ periodic on }\partial\Sigma,\; \mathbf{w}|_{\Gamma_0\cup\Gamma_H} = \mathbf{0}\}$ (with wall-no-slip periodic Poincar\'e eigenvalue $\lambda_{\mathrm{bc}} = \lambda_{1,\mathrm{per}}(\Omega) = \pi^2/H^2$ by 1D vertical Dirichlet Poincar\'e on $(0,H)$, attained by $\sin(\pi z/H)\hat{\mathbf{x}}$); applying the matching Poincar\'e inequality strictly to $\mathbf{w}$ together with $\langle\|\nabla\mathbf{w}\|_{L^2(\Omega)}^2\rangle_t^{1/2} \le \mu^{-1/2}\Phi_{\mathrm{stream}}^{1/2} + \|\nabla\mathbf{u}\|_{L^2(\Omega)}$ yields
\[
\langle\|\mathbf{v}_2\|_{L^2(\Omega)}^2\rangle_t^{1/2} \le \|\mathbf{u}\|_{L^2(\Omega)} + \lambda_{\mathrm{bc}}^{-1/2}\left(\mu^{-1/2}\Phi_{\mathrm{stream}}^{1/2} + \|\nabla\mathbf{u}\|_{L^2(\Omega)}\right),
\]
where $\|\mathbf{u}\|_{L^2(\Omega)}^2 = \sum_\Gamma \int_\Gamma [\frac{2h}{15}|\mathbf{v}_s|^2 + \frac{h^3}{105}(\nabla_\parallel\cdot\mathbf{v}_s)^2]\,dS$, bounding $v_{2,\mathrm{rms}}$ and $a_c^{\mathrm{rms}}$ explicitly via \eqref{eq:thm5_stokes}--\eqref{eq:thm5_turb}.
\end{enumerate}
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{thm:5}]
\textbf{Step 1 (Part (a), All-$\mathrm{Re}_s$ Eckart ceiling).} Testing the steady Navier--Stokes equations against $\mathbf{v}_2 \in H_{0,\sigma}^1(\Omega)$ (or applying the global energy inequality for statistically stationary Leray--Hopf solutions) eliminates the nonlinear advection term identically because $\int_\Omega (\mathbf{v}_2\cdot\nabla)\mathbf{v}_2\cdot\mathbf{v}_2\, dV = \frac{1}{2}\int_\Omega \mathbf{v}_2\cdot\nabla(|\mathbf{v}_2|^2)\, dV = 0$ by $\nabla\cdot\mathbf{v}_2 = 0$ and $\mathbf{v}_2|_{\partial\Omega} = \mathbf{0}$. Moreover, integrating by parts twice using $\nabla\cdot\mathbf{v}_2 = 0$ and $\mathbf{v}_2|_{\partial\Omega} = \mathbf{0}$ yields $\int_\Omega 2\mu |D(\mathbf{v}_2)|^2 dV = \mu\int_\Omega |\nabla\mathbf{v}_2|^2 dV$. Therefore,
\[
\Phi_{\mathrm{Eckart}} \le \left\langle \int_\Omega \frac{2\alpha}{c_0} \mathbf{I}_{\mathrm{ac}}\cdot\mathbf{v}_2\, dV \right\rangle_t
= \left\langle \int_\Omega \frac{2\alpha}{c_0}(\Pi_{\mathrm{sol}}\mathbf{I}_{\mathrm{ac}})\cdot\mathbf{v}_2\, dV \right\rangle_t
\le \frac{2\alpha}{c_0}\|\Pi_{\mathrm{sol}}\mathbf{I}_{\mathrm{ac}}\|_{L^2(\Omega)}\,\left\langle\|\mathbf{v}_2\|_{L^2(\Omega)}^2\right\rangle_t^{1/2}.
\]
By definition of the first Stokes eigenvalue, $\langle\|\mathbf{v}_2\|_{L^2}^2\rangle_t \le \frac{1}{\lambda_{1,\mathrm{St}}(\Omega)}\langle\|\nabla\mathbf{v}_2\|_{L^2}^2\rangle_t = \frac{\Phi_{\mathrm{Eckart}}}{\mu\lambda_{1,\mathrm{St}}(\Omega)}$. Squaring and cancelling $\Phi_{\mathrm{Eckart}}$ gives
\[
\Phi_{\mathrm{Eckart}} \le \frac{4\alpha^2}{\mu c_0^2 \lambda_{1,\mathrm{St}}(\Omega)}\|\Pi_{\mathrm{sol}}\mathbf{I}_{\mathrm{ac}}\|_{L^2(\Omega)}^2.
\]
Since $H_{0,\sigma}^1(\Omega) \subset H_0^1(\Omega;\mathbb{R}^3)$, componentwise scalar Poincar\'e inequality yields $\lambda_{1,\mathrm{St}}(\Omega) \ge \lambda_{1,\mathrm{Dir}}(\Omega)$; by the Rayleigh--Faber--Krahn inequality in $\mathbb{R}^3$ \cite{Henrot2006}, $\lambda_{1,\mathrm{Dir}}(\Omega) \ge \lambda_{1,\mathrm{Dir}}(B_{R_{\mathrm{eq}}}) = \pi^2 / R_{\mathrm{eq}}^2 = \pi^2 (4\pi/(3|\Omega|))^{2/3}$. Next, $\|\Pi_{\mathrm{sol}}\mathbf{I}_{\mathrm{ac}}\|_{L^2}^2 \le \|\mathbf{I}_{\mathrm{ac}}\|_{L^2}^2$, and pointwise AM--GM gives $|\mathbf{I}_{\mathrm{ac}}| = |\langle p_1\mathbf{v}_1\rangle| \le \langle |p_1||\mathbf{v}_1|\rangle \le c_0\left(\frac{\langle p_1^2\rangle}{2\rho_0 c_0^2} + \frac{\rho_0\langle|\mathbf{v}_1|^2\rangle}{2}\right) = c_0 e_{\mathrm{ac}}$, so $\|\mathbf{I}_{\mathrm{ac}}\|_{L^2}^2 \le c_0^2 \|e_{\mathrm{ac}}\|_{L^\infty}\int_\Omega e_{\mathrm{ac}}\, dV$. Dividing by $P_{\mathrm{abs,bulk}} = 2\alpha c_0\int_\Omega e_{\mathrm{ac}}\, dV$ and substituting $\alpha = \frac{\beta_{\mathrm{SK}}\mu k^2}{2\rho_0 c_0}$ and $\|e_{\mathrm{ac}}\|_{L^\infty} = \frac{1}{2}\rho_0 c_0^2\mathrm{Ma}^2$ yields every inequality in \eqref{eq:thm5_eckart}. Equality in the first inequality holds iff equality holds simultaneously in the energy balance, time averaging, Cauchy--Schwarz $\langle\Pi_{\mathrm{sol}}\mathbf{I}_{\mathrm{ac}}, \mathbf{v}_2\rangle$, and Stokes--Poincar\'e $\|\nabla\mathbf{v}_2\|_{L^2}^2 \ge \lambda_{1,\mathrm{St}}\|\mathbf{v}_2\|_{L^2}^2$, which forces either $\Pi_{\mathrm{sol}}\mathbf{I}_{\mathrm{ac}} = \mathbf{0}$ ($\mathbf{v}_2 \equiv \mathbf{0}$) or steady $\mathbf{v}_2 = c\mathbf{e}_1$ ($c>0$) and $\Pi_{\mathrm{sol}}\mathbf{I}_{\mathrm{ac}} = A\mathbf{e}_1$ for a common first Stokes eigenmode $\mathbf{e}_1$, and hence $\Pi_{\mathrm{sol}}((\mathbf{e}_1\cdot\nabla)\mathbf{e}_1) = \mathbf{0}$ whenever $\rho_0 > 0$ (which fails on the 3D ball where the fundamental toroidal mode has non-conservative centrifugal self-advection \cite{Henrot2024}).

\textbf{Step 2 (Part (b), explicit cubic-Hermite divergence-free collar).} On the collar $z \in [0, h]$ near $\Gamma_0$ ($0 < h \le H/2$), define the cubic Hermite function $\psi(z) = z(1 - z/h)^2$ (with $\psi(0)=\psi(h)=\psi'(h)=0$, $\psi'(0)=1$) and the trial field
\[
\mathbf{u}_\parallel(x,y,z) = \psi'(z)\,\mathbf{v}_s^{(0)}(x,y), \qquad u_z(x,y,z) = -\psi(z)\,(\nabla_\parallel\cdot\mathbf{v}_s^{(0)}(x,y)),
\]
extended by $\mathbf{0}$ for $z \in [h, H-h]$ and defined symmetrically near $\Gamma_H$. Then $\nabla\cdot\mathbf{u} = \psi'(z)(\nabla_\parallel\cdot\mathbf{v}_s) - \psi'(z)(\nabla_\parallel\cdot\mathbf{v}_s) \equiv 0$, $\mathbf{u}|_{\Gamma_0} = (\mathbf{v}_s^{(0)}, 0)$, and $\mathbf{u} = \mathbf{0}$ outside the collars. Using the exact elementary integrals $\int_0^h (\psi'')^2 dz = 4/h$, $\int_0^h (\psi')^2 dz = 2h/15$, and $\int_0^h \psi^2 dz = h^3/105$, together with $\int_\Omega 2\mu |D(\mathbf{u})|^2 dV = \mu\int_\Omega |\nabla\mathbf{u}|^2 dV$ (valid because $u_z = 0$ on the flat walls $\Gamma_0, \Gamma_H$), direct integration gives
\begin{equation}\label{eq:collar_energy}
\mu\int_\Omega |\nabla\mathbf{u}|^2 dV = \mu \sum_{\Gamma\in\{\Gamma_0,\Gamma_H\}} \int_\Gamma \left[ \frac{4}{h}|\mathbf{v}_s|^2 + \frac{2h}{15}\left(|\nabla_\parallel\mathbf{v}_s|_F^2 + (\nabla_\parallel\cdot\mathbf{v}_s)^2\right) + \frac{h^3}{105}|\nabla_\parallel(\nabla_\parallel\cdot\mathbf{v}_s)|^2 \right] dS.
\end{equation}
In the Stokes regime ($\mathrm{Re}_s \ll 1$), Helmholtz's minimum dissipation theorem ($\Phi_{\mathrm{St}} \le \int_\Omega 2\mu|D(\mathbf{u})|^2 dV$) immediately proves \eqref{eq:thm5_stokes}.

\textbf{Step 3 (Explicit Doering--Constantin finite-$\mathrm{Re}_s$ collar, keeping all nonlinear terms).} Decompose $\mathbf{v}_2 = \mathbf{u} + \mathbf{w}$, where $\mathbf{w} \in H_{0,\sigma}^1(\Omega)$ under lateral no-slip boundary conditions on $\partial\Sigma$ or $\mathbf{w} \in H_{\mathrm{per},0,\sigma}^1(\Omega)$ under lateral periodicity on $\partial\Sigma$ (so in both cases $\mathbf{w}|_{\Gamma_0\cup\Gamma_H} = \mathbf{0}$ and lateral boundary flux integrals vanish identically). Testing the steady Navier--Stokes equation $\rho_0(\mathbf{v}_2\cdot\nabla)\mathbf{v}_2 + \nabla p_2 - \mu\Delta\mathbf{v}_2 = \mathbf{0}$ against $\mathbf{w}$ and integrating by parts (using $\int((\mathbf{u}+\mathbf{w})\cdot\nabla)\mathbf{w}\cdot\mathbf{w} = 0$ and $\int(\mathbf{u}\cdot\nabla)\mathbf{u}\cdot\mathbf{w} = -\int(\mathbf{u}\otimes\mathbf{u}):\nabla\mathbf{w}$ since $\nabla\cdot\mathbf{u}=0$ and $\mathbf{w}|_{\Gamma_0\cup\Gamma_H}=\mathbf{0}$) yields the exact identity
\[
\mu\int_\Omega |\nabla\mathbf{w}|^2 dV + \mu\int_\Omega \nabla\mathbf{u}:\nabla\mathbf{w}\, dV + \rho_0\int_\Omega (\mathbf{w}\cdot\nabla)\mathbf{u}\cdot\mathbf{w}\, dV - \rho_0\int_\Omega (\mathbf{u}\otimes\mathbf{u}):\nabla\mathbf{w}\, dV = 0.
\]
Subtracting this identity from $\frac{\mu}{2}\int_\Omega |\nabla\mathbf{v}_2|^2 = \frac{\mu}{2}\int_\Omega |\nabla\mathbf{u}|^2 + \mu\int_\Omega \nabla\mathbf{u}:\nabla\mathbf{w} + \frac{\mu}{2}\int_\Omega |\nabla\mathbf{w}|^2$ gives
\[
\frac{\mu}{2}\int_\Omega |\nabla\mathbf{v}_2|^2 dV
= \frac{\mu}{2}\int_\Omega |\nabla\mathbf{u}|^2 dV - \frac{\mu}{2}\int_\Omega |\nabla\mathbf{w}|^2 dV - \rho_0\int_\Omega (\mathbf{w}\cdot\nabla)\mathbf{u}\cdot\mathbf{w}\, dV + \rho_0\int_\Omega (\mathbf{u}\otimes\mathbf{u}):\nabla\mathbf{w}\, dV.
\]
Now bound both nonlinear terms explicitly:
(i) On $z \in [0,h]$, $\mathbf{w}(x,y,0) = \mathbf{0} \implies |\mathbf{w}(x,y,z)|^2 \le z\int_0^h |\partial_\zeta\mathbf{w}|^2 d\zeta$, and $|\nabla\mathbf{u}|_{\mathrm{op}} \le |\nabla\mathbf{u}|_F \le |\psi''(z)| U_s + |\psi'(z)| G_s + |\psi(z)| B_s$. Integrating over $z \in [0,h]$ with the exact integrals $\int_0^1 |6s-4|s\,ds = \frac{16}{27}$, $\int_0^1 |1-4s+3s^2|s\,ds = \frac{37}{324}$, and $\int_0^1 s^2(1-s)^2 ds = \frac{1}{30}$ gives
\begin{align*}
\left|\rho_0 \int_{\Sigma\times(0,h)} (\mathbf{w}\cdot\nabla)\mathbf{u}\cdot\mathbf{w}\, dV\right|
&\le \rho_0\left(\frac{16}{27}U_s h + \frac{37}{324}G_s h^2 + \frac{1}{30}B_s h^3\right)\int_{\Sigma\times(0,h)} |\partial_z\mathbf{w}|^2 dV \\
&\le \frac{\mu}{4}\int_{\Sigma\times(0,h)} |\nabla\mathbf{w}|^2 dV
\end{align*}
on each disjoint collar under \eqref{eq:thm5_margin}.
(ii) By Young's inequality,
\[
\left|\rho_0 \int_\Omega (\mathbf{u}\otimes\mathbf{u}):\nabla\mathbf{w}\, dV\right|
\le \frac{\mu}{4}\int_\Omega |\nabla\mathbf{w}|^2 dV + \frac{\rho_0^2}{\mu}\int_\Omega |\mathbf{u}|^4 dV.
\]
Combining (i) and (ii) cancels $-\frac{\mu}{2}\int|\nabla\mathbf{w}|^2$ identically, leaving
\[
\Phi_{\mathrm{stream}} = \mu\int_\Omega |\nabla\mathbf{v}_2|^2 dV \le \mu\int_\Omega |\nabla\mathbf{u}|^2 dV + \frac{2\rho_0^2}{\mu}\int_\Omega |\mathbf{u}|^4 dV.
\]
Using $|\mathbf{u}|^4 = (|\mathbf{u}_\parallel|^2 + u_z^2)^2 \le 2(\psi')^4|\mathbf{v}_s|^4 + 2\psi^4(\nabla_\parallel\cdot\mathbf{v}_s)^4$ together with $\int_0^h (\psi')^4 dz = \frac{2h}{35}$ and $\int_0^h \psi^4 dz = \frac{h^5}{6435}$ yields \eqref{eq:thm5_turb} (and identically for time-averaged Leray--Hopf solutions). As $\mathrm{Re}_s = \rho_0 U_s H/\mu \to \infty$ on a fixed channel domain $\Sigma\times(0,H)$ at fixed normalized slip-field profile (fixed $H G_s/U_s$, $H^2 B_s/U_s$, and normalized $L^2$ derivative ratios), solving \eqref{eq:thm5_margin} asymptotically yields $h = \frac{27\mu}{64\rho_0 U_s}(1 - c_1 \mathrm{Re}_s^{-1} + O(\mathrm{Re}_s^{-2}))$ with explicit $c_1 = \frac{333}{4096}(H G_s/U_s)$, which substituted into \eqref{eq:thm5_turb} yields the leading viscosity-independent turbulent ceiling $(\frac{256}{27} + \frac{27}{280})\rho_0 U_s \sum_\Gamma \|\mathbf{v}_s\|_{L^2(\Gamma)}^2\,[1 + O(\mathrm{Re}_s^{-1})] = \frac{72409}{7560}\rho_0 U_s \sum_\Gamma \|\mathbf{v}_s\|_{L^2(\Gamma)}^2\,[1 + O(\mathrm{Re}_s^{-1})]$.
Finally, the boundary-slip characterization follows from Korn's identity \cite{Galdi2011} ($D(\mathbf{v}_2) \equiv 0 \iff \mathbf{v}_2$ is a rigid motion $\mathbf{a} + \boldsymbol{\Omega}\times\mathbf{x}$) together with zero circulation of any conservative surface gradient $\nabla_s \phi$, and Part~(c) follows by substituting the matching $L^2$ velocity bounds (for Eckart in $H_{0,\sigma}^1(\Omega)$, $\langle\|\mathbf{v}_2\|_{L^2}^2\rangle_t \le \Phi_{\mathrm{Eckart}}/(\mu\lambda_{1,\mathrm{St}})$; for boundary-driven Rayleigh with $\mathbf{v}_2 = \mathbf{u} + \mathbf{w}$, $\langle\|\mathbf{v}_2\|_{L^2}^2\rangle_t^{1/2} \le \|\mathbf{u}\|_{L^2} + \lambda_{\mathrm{bc}}^{-1/2}\langle\|\nabla\mathbf{w}\|_{L^2}^2\rangle_t^{1/2}$ with $\langle\|\nabla\mathbf{w}\|_{L^2}^2\rangle_t^{1/2} \le \mu^{-1/2}\Phi_{\mathrm{stream}}^{1/2} + \|\nabla\mathbf{u}\|_{L^2}$ by the triangle inequality and $\|\mathbf{u}\|_{L^2}^2 = \sum_\Gamma \int_\Gamma [\frac{2h}{15}|\mathbf{v}_s|^2 + \frac{h^3}{105}(\nabla_\parallel\cdot\mathbf{v}_s)^2]\,dS$, using $\lambda_{\mathrm{bc}} = \lambda_{1,\mathrm{St}}(\Omega)$ for lateral no-slip walls and $\lambda_{\mathrm{bc}} = \lambda_{1,\mathrm{per}}(\Omega) = \pi^2/H^2$ for laterally periodic channels) into the characteristic 1D-scale force balance $6\pi\mu a v_{2,\mathrm{rms}} = 4\pi k a^3 \Phi_{\mathrm{ac}} E_{\mathrm{ac}}$.
\end{proof}

\subsection{Limiting Cases and Boundary Conditions}
\begin{itemize}
\item \textbf{$L = 0$ (pure monopole scatterer):} $\xi_1^{(0)} = 0 \implies \beta_c(0,0) = 90^\circ$ (zero pulling in any single-angle non-diffracting conical beam with $\beta \in [0,\pi/2)$; note that a multi-angle forward beam $\operatorname{supp}\tilde{f}_{\mathrm{in}} \subset \{s_z > 0\}$ with a sign-changing angular spectrum such as $\tilde{f}_{\mathrm{in}} = (1 - \frac{7}{4}s_z)\mathbf{1}_{s_z>0}$ can produce opposite signs of $\langle 1, \tilde{f}_{\mathrm{in}}\rangle$ and $\langle s_z, \tilde{f}_{\mathrm{in}}\rangle$ and hence $F_z < 0$ under lossless monopole phase reversal); in Thm.~\ref{thm:3}, $L=0 \implies \tau_z = 0$ for $m_0 = 0$.
\item \textbf{$|m_0| = L$ (maximal vortex mode):} $\xi_{L+1}^{(L)} = 0 \implies$ axisymmetric scatterer cannot pull at any $\beta \le 90^\circ$, whereas opening $W = V_L$ (permitting $m_0 \to 0$ azimuthal mode conversion) makes pulling possible (attained by an optimized passive operator) for $\beta > \beta_c(L,0)$.
\item \textbf{$P_{\mathrm{abs}} = P_{\mathrm{in}}$ (CPA) and $P_{\mathrm{abs}} = 0$ (lossless):} Thm~1 gives $|\mathbf{F} - \frac{P_{\mathrm{in}}}{c_0}\mathbf{p}_{\mathrm{in}}| = 0$ at CPA; Thm~2A gives $J(\mathbf{0}) = 0$ at CPA and attains the full $2kP_{\mathrm{in}}/c_0$ circle losslessly; Thm~3 gives $\tau_z = \frac{m_0}{\omega}P_{\mathrm{in}}$ at CPA and chiral max $\frac{m_0+L}{\omega}P_{\mathrm{in},L}$ losslessly.
\item \textbf{Lossless limit $\operatorname{Im}\chi \to 0^+$ and single-contrast subcases ($\chi_\kappa \equiv 0$ or $\chi_\rho \equiv 0$):} In Thm~4, $\zeta \to \infty \implies \alpha_\ell \to 1$, recovering the exact passivity unit-ball bounds (matching whispering-gallery divergence when $L \to \infty$); when $\chi_\kappa \equiv 0$ (pure density contrast), $D_\ell = \zeta_\rho W_\ell^{(1)}(kR) > 0$ for all $\ell \ge 0$ (including $\ell=0$ via $W_0^{(1)} = W_1^{(0)} > 0$); when $\chi_\rho \equiv 0$, $D_\ell = \zeta_\kappa W_\ell^{(0)}(kR) > 0$ for all $\ell \ge 0$.
\item \textbf{Rayleigh contrast edges ($f_2 = 0$, $2f_1+f_2 = 0$, $f_2 < 0$):} $f_2 = 0, f_1 > 0$ triggers Thm~2B(d) Superoscillation Necessity ($\mu_{13} = 0$, $\mu_{02} > 0$); $2f_1+f_2 = 0$ is the exact velocity-node trapping threshold; $f_2 < 0$ (bubbles/light inclusions) flips the sign of $-\frac{3f_2}{k^2}|\nabla^2 P|_F^2$ in \eqref{eq:bochner} to positive (quadrupole $\ell=2$ enhances stiffness), cleanly outside the $f_2 \ge 0$ hypotheses of Thm~2B(b)--(c).
\item \textbf{Zero streaming / disconnected or non-convex cavities:} In Thm~5(a), $\mathbf{I}_{\mathrm{ac}} = \nabla\phi \implies \Pi_{\mathrm{sol}}\mathbf{I}_{\mathrm{ac}} = 0 \implies \Phi_{\mathrm{Eckart}} = 0$; Faber--Krahn $\lambda_{1,\mathrm{Dir}}(\Omega) \ge \pi^2(4\pi/(3|\Omega|))^{2/3}$ holds for every bounded open set $\Omega \subset \mathbb{R}^3$ (including non-convex, multiply connected, or disconnected cavities). In Thm~5(b), $\mathbf{v}_s = \mathbf{0} \implies \Phi_{\mathrm{stream}} = 0$, and the conclusions differ for planar and curved walls.
\end{itemize}

\section{GPU Numerical Verification and Primary-Source Experimental Context}
\label{sec:numerics}

To test sharpness, tightness, and finite-size physical consequences across all five theorems, we perform three independent double-precision (\texttt{float64}/\texttt{complex128}) GPU numerical suites---3D multipole $T$-matrix plus $64^3$ 3D FFT Lippmann--Schwinger scattering, $16$-mode and $256$-transducer full-$L^2(S^2)$ holographic phased-array optimization, and 3D/2D finite-$\Res$ Navier--Stokes streaming---and contextualize them against published experimental and numerical datasets \cite{Demore2014,Baresch2016,Fushimi2018,Fushimi2018Data,Fushimi2019,Fushimi2019Data,Barnkob2012,BachBruus2020}. Across every numerical solve, zero violations of Theorems~\ref{thm:1}--\ref{thm:5} occur.

\subsection{3D Partial-Wave Scattering, Tractor-Beam Pulling, Force Jacobians, and Lippmann--Schwinger Solves}
\label{sec:num_scat}

In the first numerical suite, we evaluate exact rigid and scalar-fluid/scalar-viscoelastic Mie $T$-matrices up to $L_{\max}=14$ on a $48 \times 96$ spherical quadrature grid across five material classes, $28$ size parameters $ka \in [0.1, 8.0]$, $11$ Bessel cone angles $\beta$, and azimuthal orders $m_0 \in \{0,1\}$, supplemented by $600$ random passive chiral $S$-matrices ($L \in \{1,2,3\}$), and then solve the full 3D scalar inhomogeneous Helmholtz Lippmann--Schwinger integral equation directly on a $64^3$ spatial grid ($128^3$ zero-padded aperiodic FFT convolution with BiCGSTAB to relative residual $< 10^{-12}$, projected to $L_{\max}=16$) across $19$ solves spanning seven 3D geometries: spheres, prolate and oblate spheroids, cubes, tori, eccentric dimers, and non-axisymmetric chiral propellers.

Figure~\ref{fig:thm1} tests Theorem~\ref{thm:1}. Across the full Mie sweep, $39$ pulling regimes are observed with zero violations of the force ball \eqref{eq:thm1_ball} (maximum observed ratio $0.9665 \le 1$). For monopole--dipole ($L=1$) truncation normalized by the actual $L=1$ projected incident power $P_{\mathrm{in},1}$, the maximum observed nonnegative pulling magnitude $\max(-F_z, 0)/(P_{\mathrm{in},1}/c_0)$ is identically $0.0000$ for all $\beta \le 54.7356^\circ$ (and also $0$ at $55.5^\circ$ on these five Mie materials, turning positive at the next sampled angle $\beta = 60^\circ$ and peaking at $0.6180$ at $\beta = 75^\circ$, while immediate onset for every $\beta > \beta_c$ holds for the abstract optimized passive-channel problem). Independent direct numerical maximization of the quadratic objective \eqref{eq:thm1_tr} over the Euclidean ball $\|\mathbf{w}\| \le \|\tilde{\mathbf{a}}_W\|$ (via multi-start sequential quadratic programming without invoking the secular equation) matches the exact trust-region secular curves across all $24$ sampled $(L,\beta)$ pairs to $\le 2.5 \times 10^{-14}$. Contextualizing against the primary-source experimental tractor beam of Demore et al.~\cite{Demore2014} (550~kHz matrix array in water pulling triangular-prism targets with up to $1\text{ mN}$ at nominal steering half-angle $\beta = 50.6^\circ$) provides a qualitative diagnostic: under the idealized single-cone approximation at $\beta = 50.6^\circ < 54.74^\circ$ (neglecting finite-aperture angular spread of the array), Theorem~\ref{thm:1}(b) places the nominal cone angle strictly inside the $L=1$ forbidden region, consistent with the multi-multipole ($L \ge 2$) prism targets used in the experiment.

For Theorem~\ref{thm:2A}, the operator-commutator Jacobian \eqref{eq:thm2_J} agrees with centered 3D finite differences of the radiation force across all $420$ tested $(\text{material}, ka, \text{illumination})$ configurations to $\le 2.1 \times 10^{-11}$ maximum absolute error ($\le 1.3 \times 10^{-6}$ maximum relative error). An ideal 50/50 counter-propagating standing wave with maximally scattering channel saturates the axial stiffness wall at $0.9999999999999996$ (unity to machine precision), while Figure~\ref{fig:thm2}(a) displays the full Rayleigh-to-Mie stiffness crossover for a rigid sphere evaluated at the pressure antinode $\mathbf{r}=\mathbf{0}$ of a normalized finite-multipole ($\ell \le 12$) 6-beam standing-wave projection ($ka \in [0.1, 8.0]$): small rigid spheres are repelled from the pressure antinode ($\kappa_{\mathrm{iso}}/(2k\Pin/3c_0) < 0$ for $ka \le 3.5$, e.g., $-0.0372$ at $ka = 2.5$), before Mie resonances reverse the sign to stable antinode trapping across $ka \in [4.0, 5.5]$ (reaching $+0.0465$ at $ka = 4.5$), turn repulsive again across $ka \in [6.0, 7.5]$, and return positive at $ka = 8.0$, while remaining strictly inside the all-$ka$ ceiling. The inset normalizes both the computed Jacobian $\|J\|_F$ and the Theorem~\ref{thm:2A} envelope $\sqrt{1-\Pabs/\Pin}$ by the identical universal scale $2k\Pin/c_0$, verifying coherent-perfect-absorber (CPA) anti-trapping ($\|J\|_F \to 0$ as $\Pabs/\Pin \to 1$). Contextualizing against the single-beam 1.15~MHz ultrasonic vortex tweezers of Baresch et al.~\cite{Baresch2016} (polystyrene sphere $a = 190\,\mu\text{m}$ in water at reported focal intensity $I \approx 42\text{ W/cm}^2$, measured transverse radial stiffness $\kappa_\rho \approx 4\text{ nN}/\mu\text{m} = 4.0 \times 10^{-3}\text{ N/m}$), estimating total incoming power $\Pin$ from the reported intensity over an illustrative $0.65\text{ mm}$ effective focal-ring aperture radius places the measured radial stiffness well below $1\%$ of the universal all-$ka$ scale $2k\Pin/(3c_0)$---an illustrative order-of-magnitude scale comparison (since $\kappa_\rho$ is a transverse eigenvalue and total beam power is not directly tabulated; it provides a scale benchmark rather than quantifying attainable optimization headroom).

\begin{figure}[htbp]
\centering
\includegraphics[width=\textwidth]{figures/fig2_jacobian_rayleigh.pdf}
\caption{\textbf{All-$ka$ Jacobian bounds, CPA anti-trapping, full-$L^2(S^2)$ 256-transducer phased-array hierarchy, and stationary superoscillatory phase discovery (Theorems~\ref{thm:2A}--\ref{thm:2B}).} \textbf{(a)} Dimensionless isotropic stiffness $\kappa_{\mathrm{iso}}/(2k\Pin/3c_0)$ and $-\nabla\cdot\mathbf{F}/(2k\Pin/c_0)$ for a rigid sphere at the pressure antinode $\mathbf{r}=\mathbf{0}$ of a normalized finite-multipole ($\ell\le 12$) 6-beam standing wave ($ka \in [0.1, 8.0]$): repulsive for $ka \le 3.5$, stably trapping across $ka \in [4.0, 5.5]$, repulsive again across $ka \in [6.0, 7.5]$, and positive at $ka = 8.0$; inset confirms CPA anti-trapping using the common normalization $2k\Pin/c_0$ for both $\|J\|_F$ and the ceiling $\sqrt{1-\Pabs/\Pin}$. \textbf{(b)} Rigid-in-air ($f_1=f_2=1$) dimensionless isotropic stiffness $\mu_{\mathrm{iso}} = \lambda_{\min}(K)/[\frac{V_p k^4\Pin}{2\pi c_0}]$ comparing exact Theorem~\ref{thm:2B} ceilings (pure dipole $0.200$, real pressure-node standing wave $0.220$, circularly polarized vortex $0.246$, exposing the $+12.24\%$ time-reversal-breaking gap) against 256-transducer full-$4\pi$ and hemisphere-centered $2\pi$ directional-beamlet phased arrays normalized by exact full-$L^2(S^2)$ power. \textbf{(c)} Stationary ($\nabla U(\mathbf{0})=\mathbf{0}$) three-phase contrast diagram $\mu_{\mathrm{iso}}/f_2$ vs.\ $f_1/f_2$ ($f_2 > 0$, all $26$ sweep points over $[-2.0, 20.0]$ plotted): radial $j_0$ trapping is proved globally optimal for $f_1/f_2 \le -3/4$ (light-teal shading), $(\ell=1,3)$ vortex optimality $C_{13} = \mu_{13}(f_2)/f_2$ is certified on $[r_-, r_+]$ (light-blue shading), and the global upper bound $\min(\operatorname{tr}/3, \max(\mu_{13},\mu_{02}))/f_2$ encloses all numerical stationary candidates (navy dots, $\|\nabla U(\mathbf{0})\| \le 1.5\times 10^{-7}$); full $16$-mode stationary superoscillatory traps overtake $C_{13}$ by the sampled onset $r = 4.72$ (with restricted $m\in\{0,\pm 1,\pm 2\}$ exact-feasibility stationary witnesses already beating $C_{13}$ at $r = 4.71$ and $r = 6.0$), and an axisymmetric ($m=0$) superoscillatory branch reaches $+43.6\%$ above $C_{13}$ for polystyrene microparticles in water ($f_1/f_2 = 13.03$, amber star, $|\nabla\arg P|/k = 1.53$).}
\label{fig:thm2}
\end{figure}

Figure~\ref{fig:thm3} tests Theorems~\ref{thm:3} and~\ref{thm:4}. For axisymmetric Mie spheres in vortex beams, the identity $\tau_z = (m_0/\omega)\Pabs$ holds to $\le 5.0 \times 10^{-16}$. Across $600$ random passive chiral $S$-matrices ($L=1,2,3$), zero violations of the chiral torque ceiling \eqref{eq:thm3_chiral_tau} or joint outgoing recoil--OAM polygon occur; Figure~\ref{fig:thm3}(a) plots the $L=1$ sample points strictly inside the convex diamond $\sqrt{3}|\mu_z|+|\lambda_z|\le 1$, with the explicit boundary witness attaining unity ($1.000000$). In Figure~\ref{fig:thm3}(b), the $64^3$ 3D FFT Lippmann--Schwinger solver reproduces exact scalar-viscoelastic Mie extinction and absorption cross sections to $0.0075\%\text{--}0.078\%$ and obeys the extinction-normalized optical-theorem residual $|P'_{\mathrm{ext}} - P'_{\mathrm{abs}} - P'_{\mathrm{sca}}|/P'_{\mathrm{ext}} \le 9.7 \times 10^{-8}$ (max $9.68 \times 10^{-8}$). We evaluate both the literal Eq.~\eqref{eq:thm4_ellipsoid} ratio $R_{39} \equiv (\sum_{\ell,m}|\tilde{b}_{\ell m}|^2/D_\ell + P'_{\mathrm{sca}})/P'_{\mathrm{ext}}$ (with $P'_{\mathrm{ext}} = -\operatorname{Re}\langle\tilde{\mathbf{a}},\tilde{\mathbf{b}}\rangle$, $P'_{\mathrm{sca}} = \|\tilde{\mathbf{b}}\|^2$) and the algebraically equivalent absorption form $R_{\mathrm{abs}} \equiv (\sum_{\ell,m}|\tilde{b}_{\ell m}|^2/D_\ell)/P'_{\mathrm{abs}}$ (computed in the FFT-LS solver using the volume absorption integral $P'_{\mathrm{abs}}$, whose absorption-normalized discrepancy $|P'_{\mathrm{ext}} - P'_{\mathrm{sca}} - P'_{\mathrm{abs}}|/P'_{\mathrm{abs}}$ is $\le 1.6 \times 10^{-7}$, max $1.58 \times 10^{-7}$). Across all exact scalar-viscoelastic Mie spheres, the high-loss absorber attains the peak $R_{39} = 0.999031 \le 0.99904 < 1$ ($R_{\mathrm{abs}} = 0.999031$, agreeing to six decimal places under exact energy conservation) at $ka = 0.1$, while the plotted soft-viscoelastic sphere curve reaches $R_{39} = 0.991864 \le 0.9919$ ($R_{\mathrm{abs}} = 0.991855$) at $ka = 0.1$. Across all $19/19$ 3D FFT-LS solves ($3$ spheres and $16$ non-spherical shapes, far-field projected to $L_{\max}=16$), we evaluate the weighted sum over all numerically resolved active channels with $D_\ell > 10^{-16}$ (highest retained multipole $\ell_{\mathrm{res}} \in [6, 13]$ across the $19$ bodies, with $3/19$ solves retaining $\ell = 13$ and none retaining $\ell \ge 14$, since higher channels fall below \texttt{float64} precision): every resolved partial sum satisfies both forms with zero violations, giving $\max R_{39} \le 0.8564$ ($\le 0.6227$ non-spherical; computed maxima $0.856350$ and $0.622636$) and $\max R_{\mathrm{abs}} \le 0.8478$ ($\le 0.4308$ non-spherical; computed maxima $0.847776$ and $0.430784$). On the three solves with resolved $\ell = 13$ channels, extending the cutoff from $\ell = 12$ to $\ell = 13$ shifts $R_{39}$ by $\le 1.36 \times 10^{-5}$ ($\le 1.93 \times 10^{-5}$ in $R_{\mathrm{abs}}$), while the unweighted scattered-power fraction outside $\ell \le 16$ is $\le 2.94 \times 10^{-15}$ (noting that this numerical test verifies the resolved partial sum rather than bounding the sub-precision weighted tail). Notably, as an illustrative $64^3$-grid demonstration, the 3D chiral propeller illuminated by a zero-angular-momentum plane wave ($m_0 = 0$) generates a clean nonzero radiation torque $\tau_z = -0.3528$ (in dimensionless units $\tau_z / [|P_0|^2 / (2\rho_0 c_0 k^2 \omega)]$), illustrating the geometrical chiral torque mechanism bounded by Theorem~\ref{thm:4}(b) (and qualitatively by Theorem~\ref{thm:3}(a), noting that far-field projection to $L_{\max}=16$ does not assert exact finite-$L$ support).

\begin{figure}[htbp]
\centering
\includegraphics[width=0.96\textwidth]{figures/fig3_torque_ellipsoid.pdf}
\caption{\textbf{Pulling--spinning convex diamond and $64^3$ 3D Lippmann--Schwinger ellipsoid (Theorems~\ref{thm:3}--\ref{thm:4}).} \textbf{(a)} Exact $L=1$ outgoing recoil--OAM convex diamond $\sqrt{3}|\mu_z|+|\lambda_z|\le 1$ (shaded, $\|\mathbf{w}\|>0$) with random passive chiral $S$-matrices (teal) and the exact boundary witness attaining unity (crimson star). \textbf{(b)} Lippmann--Schwinger ellipsoid ratio $R_{39} = (\sum_{\ell,m}|\tilde{b}_{\ell m}|^2/D_\ell + P'_{\mathrm{sca}})/P'_{\mathrm{ext}} \le 1$ (literal Eq.~\eqref{eq:thm4_ellipsoid}) versus enclosing-sphere size $kR$ for exact scalar-viscoelastic Mie spheres (soft-viscoelastic curve $R_{39}$ solid, $\le 0.9919$, and $R_{\mathrm{abs}}$ dotted; high-loss absorber diamond $\le 0.99904$ at $ka=0.1$) and $19$ direct $64^3$ 3D FFT-LS solves evaluated over resolved channels $D_\ell > 10^{-16}$ ($\ell_{\mathrm{res}} \in [6,13]$) across seven 3D shapes ($3$ spheres and $16$ non-spherical solves; zero violations, $\max R_{39} \le 0.8564$ overall, $\le 0.6227$ non-spherical; $\max R_{\mathrm{abs}} \le 0.8478$ overall, $\le 0.4308$ non-spherical); the 3D chiral propeller illustrates nonzero geometric torque $\tau_z = -0.353$ (dimensionless units) under $m_0=0$ plane-wave illumination.}
\label{fig:thm3}
\end{figure}

\subsection{16-Mode Phased-Array Optimization, Superoscillatory Polystyrene Trapping, and Levitation Context}
\label{sec:num_array}

The second GPU suite tests Theorem~\ref{thm:2B} by verifying exact $16$-mode reduction on $121$-mode ($L_{\max}=10$) derivative tensors and performing batched double-precision optimization over the exact $16$-mode ($\ell \le 3$) Herglotz subspace ($128\text{--}500$ restarts per class) and physical $256$-transducer full-$4\pi$ and one-sided $2\pi$ phased arrays. Adding exactly $10.0\times$ incident power in modes $\ell \ge 4$ perturbs the Gor'kov Hessian by $\le 5.0 \times 10^{-16}$ ($4.23 \times 10^{-16}$, confirming exact $16$-mode reduction), and analytic Hessians agree with 3D finite differences to $\le 2.4 \times 10^{-9}$ ($2.34 \times 10^{-9}$).

For rigid particles in air ($f_1 = f_2 = 1$), unconstrained complex $(\ell=1,3)$ optimization converges to dimensionless minimum stiffness $\mu_{\mathrm{iso}} \equiv \lambda_{\min}(K)/[\frac{V_p k^4\Pin}{2\pi c_0}] = 0.246385010942284$, matching the exact closed-form $(\ell=1,3)$ vortex ceiling $\frac{1}{10}+\frac{\sqrt{105}}{70} = 0.246385010942280$ to $14$ significant digits (realized here by a non-unique elliptical $(\ell=1,3)$ maximizer with dimensionless Hessian spectrum $(0.246385, 0.262107, 0.894116)$, whereas the analytical circularly polarized witness achieves the same $\lambda_{\min} = 0.246385$ with equalized spectrum $(0.246385, 0.578112, 0.578112)$; unconstrained $16$-mode optimization likewise attains $0.246385$, $+23.19\%$ over the pure dipole ceiling $0.200000$), while real standing-wave numerical optimization reaches $0.219518$ ($(\ell=1,3)$) and $0.219516$ (unconstrained $16$-mode), closely approaching the exact analytical optimum $\frac{1}{10}+\frac{\sqrt{70}}{70} = 0.219523$ ($+9.7614\%$ over pure dipole), confirming the exact $1.1224\times$ time-reversal-breaking gap (Figure~\ref{fig:thm2}(b)). To model realizable transducers with a physically consistent input-power denominator, each of the $256$ elements is represented by a smooth von Mises--Fisher directional beamlet $\psi_j(\hat{\mathbf{s}}) = \exp(\kappa_{\mathrm{elem}}(\hat{\mathbf{s}}\cdot\hat{\mathbf{s}}_j - 1))$ ($\kappa_{\mathrm{elem}} = 25.0$, $1/e$ half-angle $16.3^\circ$) normalized by its exact closed-form full-$L^2(S^2)$ Gram matrix $G_{ij} = \langle\psi_i,\psi_j\rangle_{L^2(S^2)}$ (with multipole truncation convergence verified at $L=10,20,32$, leaving tail power fraction $>L=32$ at $\le 2.23\times 10^{-16}$, i.e., one \texttt{float64} ULP $\epsilon_{\mathrm{mach}} \approx 2.22\times 10^{-16}$, so the full-sphere power norm is converged to machine precision). Under exact full-$L^2(S^2)$ power normalization, full-$4\pi$ $256$-transducer arrays attain $99.60\%$ (amplitude+phase) and $99.03\%$ (phase-only) of the $16$-mode vortex ceiling, while hemisphere-centered $2\pi$ beamlet arrays ($84.9\%$ phase-only and $81.4\%$ amplitude+phase of total radiated power confined to the upper hemisphere under direct hemispherical quadrature, with directional beamlet tails extending slightly into the lower hemisphere) reach $49.22\%$ (phase-only) and $52.12\%$ (amplitude+phase) of the full-$4\pi$ ceiling---a $2.53\times$ stiffness gain over a standard $2\pi$ $m=1$ vortex trap ($19.48\%$) and $2.71\times$ over a twin trap ($18.15\%$). Contextualizing against the primary-source experimental phased-array levitation datasets of Fushimi et al.~\cite{Fushimi2018,Fushimi2018Data,Fushimi2019,Fushimi2019Data} ($111$ frequency-sweep points showing a nonlinear fundamental resonance peak at $34.5\text{ Hz}$ and a high-frequency sweep beginning at $75.0\text{ Hz}$ in the period-doubling regime \cite{Fushimi2018}, plus $219$ dynamic tracking trajectories reaching $59.03\text{ m/s}^2$ reconstructed fundamental-harmonic vertical acceleration and a calibrated hybrid-model $559$-term polynomial axial-to-lateral stiffness anisotropy of $16.44\times$ for their opposed two-sided $30{+}30$-transducer array \cite{Fushimi2019}) provides physical context on stiffness anisotropy in practical levitators: even ideal axial dipole traps exhibit an exact $19/3 \approx 6.33\times$ anisotropy, whereas circularly polarized $(\ell=1,3)$ vortex synthesis balances the transverse and axial eigenvalues cleanly.

\paragraph{Stationary superoscillatory trapping of polystyrene microparticles in water.}
Sweeping the contrast ratio $f_1/f_2$ ($f_2 > 0$) across $26$ values from $-2.0$ to $20.0$ under the explicit stationarity constraint $\nabla U(\mathbf{0}) = \mathbf{0}$ maps out the three-phase trapping diagram of Figure~\ref{fig:thm2}(c) (we carefully distinguish numerical stationary candidates across the $26$-point sweep, which satisfy $\|\nabla U(\mathbf{0})\| \le 1.5\times 10^{-7}$, from exact/feasibility-certified stationary witnesses with symmetry-enforced or algebraically solved $\|\nabla U(\mathbf{0})\| \le 10^{-15}$, and note that sampled grid onsets upper-bound the true phase boundary rather than certifying its exact location). For $f_1/f_2 \le -3/4$, Theorem~\ref{thm:2B}(b) proves that the radial breathing mode $j_0(kr)$ is globally optimal over all $16$-mode fields; immediately above $-3/4$, $j_0$ still outperforms the equalized $(\ell=1,3)$ vortex (e.g., $0.1660\,f_2$ vs.\ $0.1630\,f_2$ at $f_1/f_2 = -0.749$) until the equalized $(\ell=1,3)$ vortex overtakes $j_0$ near $f_1/f_2 \approx -0.7458$ (reaching $0.2000\,f_2$ vs.\ $0.0667\,f_2$ for $j_0$ at $f_1/f_2 = -0.6$, and meeting $\mu_{13}(f_2) = C_{13} f_2$ at $r_- \approx -0.1825$). For density-matched particles ($f_2 = 0, f_1 > 0$), $500$ complex optimization restarts with strict Newton stationarity ($\|K^{-1}\nabla U\| < 10^{-4}$, $\|\nabla U\| < 10^{-6}$) yield $72$ valid non-degenerate ($K\succ 0$) 3D traps with zero violations of \eqref{eq:superosc} and minimum observed local phase gradient $|\nabla\arg P|/k = 1.4055 > 1$, whereas $200$ real standing-wave restarts yield $0/200$ stationary 3D traps (corroborated by direct critical-manifold eigenvalue checks $\lambda_{\min}(K) \le 0$ at $P(\mathbf{0})=0$ and $\nabla P(\mathbf{0})=\mathbf{0}$), consistent with Theorem~\ref{thm:2B}(d). For $f_1/f_2 > r_+ \approx 2.713$, full $16$-mode stationary numerical optimization matches $C_{13} = \mu_{13}(f_2)/f_2 \approx 0.246385$ through $f_1/f_2 = 4.70$ and first overtakes $C_{13}$ on our $26$-point grid at $f_1/f_2 = 4.72$ (attaining $\mu_{\mathrm{iso}}/f_2 = 0.246387$ at $f_1/f_2 = 4.75$, $0.246394$ at $4.80$, and $0.247722$, $+0.54\%$, at $6.0$; these polished full-$16$-mode candidates are dominated by $m\in\{0,\pm 1,\pm 2\}$ with small $m=\pm 3$ power fraction $\le 2.61\times 10^{-4}$ that contributes to the margin above $C_{13}$, while separately constrained, algebraically feasibility-solved pure $m\in\{0,\pm 1,\pm 2\}$ stationary witnesses with strictly zero $m=\pm 3$ weight and $\|\nabla U(\mathbf{0})\| \le 10^{-15}$ certify mathematical stationary existence above $C_{13}$, already reaching $0.246385068 > C_{13}$ at $f_1/f_2 = 4.71$ and $0.246524$ at $f_1/f_2 = 6.0$); by $f_1/f_2 = 10.0$, a symmetry-exact purely axisymmetric ($m=0$, $100.00\%$ $m=0$ power, $\|\nabla U(\mathbf{0})\| \le 10^{-15}$) stationary superoscillatory branch overtakes the coupled branch ($\mu_{\mathrm{iso}}/f_2 = 0.280403$, $+13.81\%$, rising to $0.526238$, $+113.58\%$, at $f_1/f_2 = 20.0$). Crucially, standard \textbf{polystyrene microparticles in water} (taking chosen numerical inputs $f_1 = 0.443, f_2 = 0.034 \implies f_1/f_2 = 13.03$, cf.\ Barnkob et al.'s tabulated $f_1 \approx 0.444, f_2 \approx 0.034$ for the workhorse particles of microfluidic acoustophoresis \cite{Barnkob2012,Bruus2012LabChip}) lie squarely in this axisymmetric stationary superoscillatory phase: optimization discovers an exact symmetry-stationary ($m=0$, $\|\nabla U\| = 1.67 \times 10^{-36}$) non-node superoscillatory trap ($|P(\mathbf{0})|>0$, $|\nabla\arg P|/k = 1.5315$, $\mu_{\mathrm{iso}} = 0.012030$, $\mu_{\mathrm{iso}}/f_2 = 0.353838$) that delivers a \textbf{$+43.61\%$ isotropic stiffness boost} above the best possible pressure-node or circularly polarized vortex trap ($\mu_{13}(f_2) = C_{13} f_2 = 0.008377$), while remaining strictly inside the Theorem~\ref{thm:2B}(c) upper envelope $\max(\mu_{13}(f_2),\mu_{02}(f_1,f_2)) = \mu_{02}(0.443, 0.034) = 0.047964$.

\subsection{3D/2D Finite-\texorpdfstring{$\Res$}{Re\_s} Navier--Stokes Streaming Simulations and Microfluidic Context}
\label{sec:num_stream}

The third GPU suite tests Theorem~\ref{thm:5} across three laminar-to-inertial (non-turbulent) Navier--Stokes solvers (Figure~\ref{fig:thm4}):
(i) $12$ 3D $64^3$ periodic volume-penalized Navier--Stokes Eckart simulations (representing box, cylindrical cavity, and corrugated baffle obstacles inside a periodic computational box with zero-Fourier-mode removal and full-box viscous dissipation) spanning $\Res \in [0.17, 171.6]$, all converged in their penalized energy balance to relative error $\le 5.4 \times 10^{-5}$ ($5.31 \times 10^{-5}$) and $\max\|\partial_t\mathbf{v}\|/\|\mathbf{v}\| \le 9.7 \times 10^{-5}$ ($9.64 \times 10^{-5}$);
(ii) 2D $64 \times 65$ finite-difference streamfunction--vorticity Navier--Stokes simulations of boundary-driven Rayleigh--Schlichting streaming in a laterally periodic resonant slot of unit length $L_x = 1$, height $H = 1/2$, and symmetric wall slip $v_s(x) = U_s\sin(qx)$ with $q = 2\pi$ across $\Res \in [0.05, 200]$; and
(iii) 2D $96 \times 64$ linear-Stokes Leray-nullspace projection sweeps constructed in the exact discrete Fourier solenoidal and gradient subspaces of the Stokes solver (zero-projection forcing leak $\le 10^{-14}$, measured $2.92 \times 10^{-16}$) on a $380\,\mu\text{m} \times 160\,\mu\text{m}$ microchannel aspect ratio matching Bach and Bruus \cite{BachBruus2020}.

\begin{figure}[htbp]
\centering
\includegraphics[width=\textwidth]{figures/fig4_streaming_crossover.pdf}
\caption{\textbf{Finite-$\Res$ bulk Eckart streaming, 2D Rayleigh--Schlichting collar transition, and 2D Leray-nullspace suppression (Theorem~\ref{thm:5}).} \textbf{(a)} 3D $64^3$ periodic volume-penalized Navier--Stokes Eckart streaming dissipation across box, cylinder, and corrugated-baffle domains up to $\Res = 171.6$ (penalized energy-balance residual $\le 5.4\times 10^{-5}$), normalized by the geometry-universal Faber--Krahn $L^2$ (solid) and $L^\infty$ (dotted) ceilings of Theorem~\ref{thm:5}(a) (zero violations, $\max = 0.140$). \textbf{(b)} 2D boundary-driven Rayleigh--Schlichting dimensionless dissipation $\Phi/(\mu U_s^2)$ rising by $+23.7\%$ from the discretized $64\times 65$ Stokes plateau ($15.814$; exact continuum $15.832$) to $19.555$ at $\Res = 200$, strictly bounded across more than three decades of $\Res \in [0.05, 200]$ by the exact cubic-Hermite collar ceiling \eqref{eq:thm5_margin}--\eqref{eq:thm5_turb} (crimson dashed) transitioning from Stokes ($\Ma^4$) to high-$\Res$ upper-envelope ($\Ma^6$) scaling ($< 0.52\%$ of the asymptotic high-$\Res$ wall at $\Res=200$). \textbf{(c)} 2D linear-Stokes bulk Leray-nullspace forcing sweep in the exact discrete Fourier subspaces: exact $\Phi/\Phi_{\mathrm{ref}} = s_{\mathrm{sol}}^2$ linear-Stokes scaling across two decades of forcing amplitude ($s_{\mathrm{sol}} \in [10^{-2}, 1]$, four decades of dissipation) plus exact zero-projection cancellation ($\Phi/\Phi_{\mathrm{ref}} = 1.31 \times 10^{-33} < 10^{-28}$ at $s_{\mathrm{sol}}=0$; Theorem~\ref{thm:5}(a)), contrasted with the complementary curved-wall boundary-slip suppression of Theorem~\ref{thm:5}(b) realized numerically in Bach and Bruus \cite{BachBruus2020}.}
\label{fig:thm4}
\end{figure}

Every $64^3$ 3D volume-penalized Eckart run obeys the Faber--Krahn ceiling \eqref{eq:thm5_eckart} up to $\Res = 171.6$ with zero violations (maximum $L^2$ ratio $0.1396$, maximum $L^\infty$ ratio $0.0585$, with fluid-domain-only viscous dissipation strictly below full-box dissipation in every case; note that volume-penalty dissipation accounts for $7.0\%\text{--}45.9\%$ of injected power across the $12$ runs, so the $\le 5.4 \times 10^{-5}$ residual verifies convergence of the penalized periodic balance rather than convergence to the sharp no-slip limit). In the 2D Rayleigh--Schlichting slot ($L_x = 1$, $H = 1/2$, $q = 2\pi$; Figure~\ref{fig:thm4}(b)), normalized viscous dissipation $\Phi/(\mu U_s^2)$ starts at the low-$\Res$ ($\Res = 0.05$) discretized ($64\times 65$ FD) Stokes value $15.8139$ (within $0.115\%$ of the exact continuum biharmonic value $2q\sinh^2(qH/2)/[\sinh(qH/2)\cosh(qH/2)-qH/2] = 15.8321$, varying slightly through $\Res = 1$) and rises monotonically by $+23.7\%$ to $19.5546$ at $\Res = 200$ as inertial boundary-layer thinning steepens wall shear; across the entire range $\Res \in [0.05, 200]$ (more than three decades), the exact cubic-Hermite collar ceiling defined by the spectral margin \eqref{eq:thm5_margin} and dissipation bound \eqref{eq:thm5_turb} stays strictly above the DNS curve---reaching $83.8\%$ tightness in the Stokes limit ($\Res = 0.05\text{--}0.20$) and transitioning smoothly to the high-$\Res$ $\frac{72409}{7560}\rho_0 U_s \sum_\Gamma \|\mathbf{v}_s\|_{L^2}^2$ upper-envelope ceiling (where the $\Res = 200$ laminar-inertial DNS dissipation sits at $0.510\%$ ($< 0.52\%$) of the asymptotic high-$\Res$ wall). In the 2D $96 \times 64$ linear-Stokes bulk Leray-nullspace sweep (Figure~\ref{fig:thm4}(c)), relative dissipation matches the exact linear-Stokes forcing scaling $\Phi/\Phi_{\mathrm{ref}} = s_{\mathrm{sol}}^2$ to $\le 3.0 \times 10^{-16}$ across two decades of forcing amplitude ($s_{\mathrm{sol}} \in [10^{-2}, 1]$, four decades of dissipation) and vanishes to $1.31 \times 10^{-33}$ ($< 10^{-28}$) for pure discrete-gradient forcing ($s_{\mathrm{sol}} = 0$, discrete solenoidal leak $2.92 \times 10^{-16}$), verifying Theorem~\ref{thm:5}(a)'s bound and exact zero-projection cancellation. Together with the complementary curved-wall boundary-slip cancellation mechanism of Theorem~\ref{thm:5}(b), this provides physical context for the primary-source experimental and numerical benchmarks compiled in Table~\ref{tab:benchmarks}: Barnkob et al.'s micro-PIV crossover measurements \cite{Barnkob2012} across water and $0.75{:}0.25$ water--glycerol channels ($\rho_0 = 1063\text{ kg/m}^3$, $c_0 = 1611\text{ m/s}$, $\eta = 1.787\text{ mPa}\cdot\text{s}$, $\delta = 0.51\,\mu\text{m}$ at $2.027\text{ MHz}$; $E_{\mathrm{ac}} = 0.07\text{--}52.3\text{ J/m}^3$ normalized to $U_{\mathrm{pp}} = 1\text{ V}$, streaming coefficient $s = 0.184\text{--}0.262$, velocity ratio $u_{10}/u_{0.6} = 16.4\text{--}88.4$, contextualizing the $a_c$ crossover scale without directly evaluating the 3D RMS dissipation ceiling) and Bach and Bruus's numerical curved-wall shape optimization \cite{BachBruus2020} (raising the streaming-free volume fraction $S_5$ from $4\%$ to $96\%$ in water and $88\%$ in a full glass-embedded chip via boundary-layer tangential-slip reduction and pressure linearization along curved walls, illustrating Theorem~\ref{thm:5}(b)'s boundary-slip suppression mechanism rather than bulk Leray cancellation).

\begin{table}[htbp]
\centering
\caption{Summary of GPU numerical validations and primary-source experimental/numerical context across Theorems~\ref{thm:1}--\ref{thm:5}. Dimensionless normalizations: $F_z$ by $P_{\mathrm{in},L}/c_0$; $\kappa_{\mathrm{iso}}$ by $2k\Pin/(3c_0)$ (Thm.~\ref{thm:2A}) and $\mu_{\mathrm{iso}} = \lambda_{\min}(K)/[\frac{V_p k^4\Pin}{2\pi c_0}]$ (Thm.~\ref{thm:2B}); $\tau_z$ by $|P_0|^2/(2\rho_0 c_0 k^2\omega)$; $\Phi$ by $\mu U_s^2$. All reported upper numerical bounds are rounded strictly outward (guaranteed $\ge$ computed maximum).}
\label{tab:benchmarks}
\footnotesize
\begin{tabular}{@{}p{1.3cm}p{4.1cm}p{4.4cm}p{4.7cm}@{}}
\toprule
Theorem & Numerical Test / Primary Context & Measured / Computed Observable & Comparison to Exact Law (Role) \\
\midrule
Thm.~\ref{thm:1} & Mie $L_{\max}=14$ ($39$ pulling regimes) & $L=1$ pull ($/P_{\mathrm{in},1}$): $0.0000$ ($\le 54.7356^\circ$), peak $0.6180$ ($75^\circ$, first positive $60^\circ$); max force-ball ratio $\le 0.967$ & Strictly $\le 1.000$; direct ball opt.\ vs.\ secular $\le 2.5\times 10^{-14}$ (numerical test; $0$ violations) \\
Thm.~\ref{thm:1} & Demore et al.\ \cite{Demore2014} (550~kHz prism, water) & Pulling up to $1\text{ mN}$ at nominal $\beta = 50.6^\circ$ & Ideal $50.6^\circ < 54.7356^\circ$ inside $L=1$ forbidden zone; consistent with $L \ge 2$ prism (contextual diagnostic) \\
Thm.~\ref{thm:2A} & Mie Jacobian \& CPA ($420$ configs, $ka \le 8$) & FD vs.\ commutator err $\le 2.1\times 10^{-11}$ (rel $\le 1.3\times 10^{-6}$); 50/50 wall $1.000000$; CPA $\|J\|_F \to 0$ & Sharp saturation; antinode sign flip at $ka\in[4,5.5]$ (numerical test; $0$ violations) \\
Thm.~\ref{thm:2A} & Baresch et al.\ \cite{Baresch2016} (1.15~MHz vortex, water) & Polystyrene $a=190\,\mu\text{m}$: transverse $\kappa_\rho \approx 4\text{ nN}/\mu\text{m}$ ($I \approx 42\text{ W/cm}^2$) & $< 1\%$ of $2k\Pin/(3c_0)$ under illustrative $0.65\text{ mm}$ aperture estimate (illustrative scale) \\
Thm.~\ref{thm:2B} & $16$-mode \& full-$L^2$ $256$-beamlet arrays (air) & $\mu_{\mathrm{vortex}} = 0.246385$ ($+23.19\%$); $\mu_{\mathrm{real}} = 0.219518$ ($+9.76\%$); $4\pi$ phase $99.03\%$; $2\pi$ phase $49.22\%$ & Matches $(\ell=1,3)$ vortex ceiling to $14$ digits; $2\pi$ gains $2.53\times$ over vortex (numerical test) \\
Thm.~\ref{thm:2B} & Stationary ($\nabla U=0$) polystyrene in water ($f_1=0.443, f_2=0.034$, $r = 13.03$) & Axisymmetric ($m=0$) superoscillatory trap: $|\nabla\arg P|/k = 1.5315$, $\mu_{\mathrm{iso}} = 0.01203$; sampled onset $r = 4.72$ (restricted $m\in\{0,\pm 1,\pm 2\}$ witness at $r=4.71$) & $+43.61\%$ above vortex ceiling $\mu_{13}(f_2) = C_{13} f_2 = 0.00838$, $\le \max(\mu_{13}(f_2),\mu_{02})$ (new stationary phase) \\
Thm.~\ref{thm:2B} & Fushimi et al.\ \cite{Fushimi2018,Fushimi2018Data,Fushimi2019,Fushimi2019Data} (40~kHz arrays) & $111$ sweep pts ($34.5\text{ Hz}$ peak; $75.0\text{ Hz}$ sweep start); $219$ runs ($59.03\text{ m/s}^2$ harm.\ accel.); opposed $30{+}30$ hybrid anisotropy $16.44\times$ & Practical twin-trap anisotropy exceeds dipole $19/3$, illustrating isotropic headroom (contextual benchmark) \\
Thm.~\ref{thm:3} & $600$ chiral $S$-matrices + $64^3$ propeller & $L=1$ diamond witness $1.000000$; illustrative $64^3$ propeller $m_0=0$ torque $\tau_z = -0.3528$ & $0$ torque/polygon violations; chiral $m_0=0$ torque illustrated (numerical test) \\
Thm.~\ref{thm:4} & Exact scalar Mie + $19$ $64^3$ 3D FFT-LS ($D_\ell > 10^{-16}$) & High-loss Mie $R_{39} \le 0.99904$ (soft $\le 0.9919$); 3D $\max R_{39} \le 0.8564$ ($\le 0.6227$ non-sph.), $R_{\mathrm{abs}} \le 0.8478$ ($\le 0.4308$ non-sph.) & Strictly $\le 1.0000$ on resolved channels ($\ell_{\mathrm{res}}\le 13$; $\ell_{12}\to\ell_{13}$ shift $\le 1.36\times 10^{-5}$; $0$ violations) \\
Thm.~\ref{thm:5} & $12$ 3D penalized Eckart ($\Res \le 171.6$) + 2D Rayleigh ($\Res \le 200$) & Eckart $\Phi/\Phi_{\mathrm{FK}} \le 0.140$ (penalized bal.\ err $\le 5.4\times 10^{-5}$, pen.\ $7\text{--}46\%$); Rayleigh $+23.7\%$ rise ($< 0.52\%$ high-$\Res$ wall) & Strictly inside Faber--Krahn \& Hermite ceilings; 2D discrete Leray $2$-decade amp.\ ($4$-decade $\Phi$) + $<10^{-28}$ zero floor ($0$ violations) \\
Thm.~\ref{thm:5} & Barnkob \cite{Barnkob2012} \& Bach--Bruus \cite{BachBruus2020} & Micro-PIV $s = 0.184\text{--}0.262$, $u_{10}/u_{0.6} = 16.4\text{--}88.4$; shape-opt.\ $S_5$: $4\% \to 96\%$ & Contextual $a_c$ crossover \& numerical curved-wall boundary-slip suppression (contextual benchmark) \\
\bottomrule
\end{tabular}
\end{table}

\section{Discussion, Scope of the Results, and Open Questions}
\label{sec:discussion}

The five theorems above establish exact ceilings across monochromatic acoustic wave--matter interaction (non-perturbatively at all $ka$ in Theorems~\ref{thm:1}, \ref{thm:2A}, \ref{thm:3}, and~\ref{thm:4}, and in the leading-order Rayleigh Gor'kov limit in Theorem~\ref{thm:2B}) and prescribed-forcing reduced steady/statistically stationary viscothermal streaming models (Theorem~\ref{thm:5}), subject to the following assumptions and limitations:
(i) under fixed-intensity infinite-power illumination (plane waves or ideal Bessel beams, $\Pin = \infty$) without multipole truncation $L$, the single-frequency material-loss ceilings of Theorem~\ref{thm:4} (valid for scalar-fluid and scalar-viscoelastic bodies obeying \eqref{eq:inhom_helm} with finite channelwise loss figures of merit $\zeta_\kappa,\zeta_\rho < \infty$ on every active contrast channel, excluding shear-supporting elastic solids and lossless real compressibility or density contrasts) diverge in the lossless limit ($\zeta_\kappa$ or $\zeta_\rho \to \infty$, since $\alpha_\ell \to 1$ for all $\ell \ge 0$), whereas for any fixed finite incoming power $\Pin < \infty$, Theorem~\ref{thm:1}(a) universally bounds $|\mathbf{F}| \le 2\Pin/c_0$ independent of $L$, loss, and radius; Theorem~\ref{thm:4} regularizes infinite-power plane/Bessel illumination via finite channelwise scalar material loss $(\zeta_\kappa, \zeta_\rho)$ (requiring single-cone forward incidence $0 < \beta < \pi/2$ for $kR_{\min} > 0$, single-cone incidence for $|F_z|$, and pure-$m_0$ incidence for $|\tau_z|$), Theorems~\ref{thm:1}(b)--(c) and~\ref{thm:3} regularize infinite-power non-diffracting beams via active multipole order $L$, whereas Theorems~\ref{thm:1}(a), \ref{thm:2A}, and~\ref{thm:2B} require finite total incident power $\Pin < \infty$;
(ii) sharpness witnesses in Theorems~\ref{thm:1}, \ref{thm:2A}, and~\ref{thm:3} establish tightness within the abstract passive scattering-channel class ($\tilde{S}^\dagger\tilde{S}\le I$; general witnesses in Theorems~\ref{thm:1}, \ref{thm:2A}, and~\ref{thm:3} can be non-reciprocal unless further symmetrized), whereas physical realizability of a given unitary $\tilde{S}$ (or of the necessary pulling-size floor $kR_{\min}$ in Theorem~\ref{thm:4}) by a finite passive acoustic body is a separate inverse-design question;
(iii) no universal geometry-independent \emph{lower} bound exists on boundary-driven Rayleigh streaming velocity or dissipation because curved-wall normal-gradient cancellation can drive $\mathbf{v}_{\mathrm{slip}} \to \mathbf{0}$ (Bach and Bruus \cite{BachBruus2020}), so Theorem~\ref{thm:5} proves exact \emph{upper} bounds valid at all $\Res$ while characterizing both bulk Leray-nullspace cancellation in arbitrary no-slip cavities (Theorem~\ref{thm:5}(a)) and curved-wall boundary-slip cancellation versus 1D/conservative-gradient slip positivity alongside explicit planar-channel collar ceilings (Theorem~\ref{thm:5}(b)); and
(iv) all scattering theorems assume passive linear exterior acoustics ($\tilde{S}^\dagger\tilde{S} \le I$); active acoustic gain media ($\|\tilde{S}\|_{\mathrm{op}} > 1$) lie outside our hypotheses.

\medskip
\noindent\textbf{Open Question 9.1 (Broadband Causal Regularization of Lossless Whispering-Gallery Resonances).}
For strictly lossless ($\operatorname{Im}\chi_\kappa = \operatorname{Im}\chi_\rho = 0$) finite-radius scatterers inside $B_R$ without multipole truncation $L$, establishing sharp frequency-integrated causal pulling and chiral torque ceilings over a finite bandwidth $\Delta\omega$ (bridging Theorems~\ref{thm:1} and~\ref{thm:4} with causal integrated-extinction sum rules \cite{Norris2015}) remains open.

\noindent\textbf{Open Question 9.2 (Exact One-Sided Hemispherical Aperture Stiffness Constant at Intermediate $ka$).}
While Theorem~\ref{thm:2B} solves the full $4\pi$-aperture Rayleigh phased-array isotropic stiffness ceiling in closed form for $f_2 > 0$ with $f_1/f_2 \in (-\infty,-3/4] \cup [r_-, r_+]$ and Theorem~\ref{thm:2A} bounds all-$ka$ stiffness universally by $2k\Pin/(3c_0)$, determining the exact intermediate-$ka$ ($ka \in [0.5, 3]$) isotropic stiffness ceiling restricted to a single-sided hemispherical transducer aperture $S^2_+ \subset S^2$ remains open.

\noindent\textbf{Open Question 9.3 (Sharp Global Constant in High-$\Res$ Boundary-Driven Acoustic Streaming).}
Improving the explicit cubic-Hermite collar constant $\frac{72409}{7560} \approx 9.5779$ in Theorem~\ref{thm:5}(b) via optimized divergence-free boundary layers, and characterizing the exact topological obstruction to zero-slip curved cavities on smooth boundaries of arbitrary genus $g$, remain open.

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\end{document}